\documentclass[10pt]{article}
\usepackage[a4paper,margin=1in,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[skip=0.45\baselineskip plus 2pt,indent=0pt]{parskip}
\usepackage{booktabs,graphicx,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=6pt]{caption}
\AddToHook{env/tabular/begin}{}
\usepackage{enumitem,aliascnt,needspace}
\setlist{topsep=3pt,itemsep=2pt,parsep=1pt}
\definecolor{accent}{HTML}{154F64}
\definecolor{ink}{HTML}{162633}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfencoding=auto]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}
\hypersetup{pdftitle={On the Turán densities of 3-uniform stars},pdfauthor={Wanfang Chen, Xizhi Liu},pdfkeywords={Turán density, projective plane, generalized daisy, vertex link, flag algebra}}
\numberwithin{equation}{section}
\newtheoremstyle{statement}{4pt}{4pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{subsection}{Section}{Sections}
\crefname{section}{Section}{Sections}
\newcommand{\field}[1]{\texttt{#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\ex}{ex}
\newcommand{\pl}{\pi_{\mathrm{link}}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Score}{\mathcal S}
\newcommand{\JJ}{J_{q+2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\calR}{\mathcal R}
\newcommand{\bw}{\boldsymbol w}

\AddToHook{begindocument/end}{%
  \setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\allowdisplaybreaks[1]
\AddToHook{env/proof/before}{\Needspace{4\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{3\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{3\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{3\baselineskip}}

\makeatletter
\renewcommand{\@oddhead}{%
  \IfMarksEqualT{2e-right}{top}{first}{{\small\itshape\rightmark}}%
  \hfil\thepage}

\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\section}{\Needspace{6\baselineskip}%
  \@startsection{section}{1}{\z@}%
  {-3.7ex plus -1ex minus -.3ex}{1.8ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.9ex plus -.6ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {2ex plus .3ex minus .2ex}{-.6em}{\normalfont\normalsize\itshape}}

\newcommand{\paperinfo}{%
  \begingroup
  \renewcommand{\thefootnote}{}%
  \renewcommand{\@makefntext}[1]{\noindent ##1}%
  \footnotetext{\textit{Keywords:} Tur\'an density, projective plane, generalized daisy, vertex link, flag algebra.\\[.2em]
    \textit{MSC 2020:} 05D05, 05C65, 05B25.}%
  \endgroup}
\makeatother

\title{\Large\bfseries On the Tur\'an densities of 3-uniform stars}
\author{Wanfang~Chen \and Xizhi~Liu}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
\setlength{\parindent}{0pt}
\setlength{\parskip}{2pt}
\noindent
Let $J_s$ be the $3$-graph obtained by adjoining a common vertex to every edge of $K_s$. We prove that $\pi(J_{q+2})\le \frac{q^2}{q^2+q+2}$ for every integer $q\ge2$, with equality if and only if a projective plane of order $q$ exists. 
When such a plane exists, the recursive construction from its noncollinear triples has $(q+1)$-colorable links and attains the bound, as conjectured by Goldwasser. In fact, every nearly extremal $\JJ$-free $3$-graph on $n$ vertices differs from a balanced recursive construction in $o(n^3)$ triples.

We characterize equality in a finite weighted version of the bound. Near equality forces an induced copy of the noncollinear triples of a plane. For $J_4$ we obtain $\pi(J_4)=1/2$ and $\ex(n,J_4)\le(n^3-n)/12$, settling two conjectures of Bollob\'as, Leader and Malvenuto. For $n>1$ the finite bound is tight precisely when $n$ is a power of seven. We also prove $\pi(J_5)=9/14$ and $\pi(J_8)\le9/11-10^{-6}$.
The proof uses a four-vertex count for $q\ge7$ and computer-assisted flag algebra bounds for $2\le q\le7$.
All proofs in this paper were obtained by GPT 6.3.
\end{abstract}
\paperinfo

\section{Introduction}

How many triples on $n$ vertices can we choose if every vertex link is $K_s$-free? We identify a $3$-uniform hypergraph $H$, or \emph{$3$-graph}, with its edge set and write $xyz$ for $\{x,y,z\}$. The \emph{link} of $x$ is the graph $L_H(x)\coloneqq\{yz\colon xyz\in H\}$ on $V(H)\setminus\{x\}$. Tur\'an's theorem~\cite{turan} bounds each link separately, but the links must agree on every triple. Indeed, $yz\in L_H(x)$, $xz\in L_H(y)$ and $xy\in L_H(z)$ are equivalent.

The \emph{$3$-uniform star} $J_s$ has center $v$, leaves $1,\ldots,s$ and edges $vij$ for $1\le i<j\le s$. It is also called the \emph{generalized daisy} $D_{3,s}$. Thus all links are $K_s$-free exactly when $H$ is $J_s$-free. Write $\ex(n,J_s)$ for the maximum size of such a $3$-graph on $n$ vertices and $\pi(J_s)\coloneqq\lim_{n\to\infty}\ex(n,J_s)/\binom n3$ for its \emph{Tur\'an density}.

F\"uredi~\cite[Problem~14]{mps} asked for the limiting maximum density $\pl(t)$ when every link admits a proper $t$-coloring. The coloring may depend on the vertex. Both limits exist by the averaging argument of Katona, Nemetz and Simonovits~\cite{kns}. Since a $t$-colorable graph is $K_{t+1}$-free and each triple contributes to three links, Tur\'an's theorem gives
\begin{equation}\label{eq:elementary}
 \pl(t)\le \pi(J_{t+1})\le 1-\frac1t.
\end{equation}
Hou, Liu and Zhang~\cite[Theorem~1.2]{hlz} showed that $1-1/t-\pi(J_{t+1})\ge1/(30t^8)$ for $t\ge2$. Hou, Hou, Liu, Zeng and Zhang~\cite[Theorem~1.3]{hou} raised this lower bound on the gap to $1/(12t^2)$. For $t\ge3$, Teschke~\cite[Theorem~D]{teschke} proved that the gap exceeds $2/(t(t+17))$.

For $t=2$, Yang~\cite[Theorem~1.2]{yang} disproved the Erd\H{o}s--S\'os bipartite-link conjecture by showing that $\pl(2)>1/4$. We consider $t\ge3$ and write $q=t-1$.

On the points of a projective plane of order $q$, taking all noncollinear triples attains Tur\'an's bound in every link. The parts of the link at $x$ are the $q+1$ lines through $x$ with $x$ removed. To obtain larger examples, replace each point by a class of equal size, take all triples across classes indexed by noncollinear points and repeat inside each class. Goldwasser~\cite[Section~3, item~12]{mps} conjectured that this construction is asymptotically optimal among all $\JJ$-free $3$-graphs.

\subsection{The main results}

For each integer $q\ge2$, put
\begin{equation}\label{eq:parameters}
 m\coloneqq q^2+q+1,\qquad p_0\coloneqq\frac{q^2}{m+1}.
\end{equation}
A plane of order $q$ has $m$ points, and the resulting construction has limiting density $p_0$ by \cref{sec:plane}.

\begin{theorem}\label{thm:main}
For every integer $q\ge2$,
\begin{equation}\label{eq:main}
 \pl(q+1)\le \pi(\JJ)\le \frac{q^2}{q^2+q+2}.
\end{equation}
Equality on the right holds exactly when a plane of order $q$ exists, in which case both bounds are tight.
\end{theorem}

While preparing the draft, we learned that Teschke~\cite[Theorems~A and~C]{teschke} had proved \cref{thm:main} for $q\ge31$. We settle the remaining cases $2\le q\le30$. Thus $\pl(q+1)=\pi(\JJ)=p_0$ for every prime power $q$. By the Bruck--Ryser theorem~\cite{br}, six is the first order for which no plane exists.

For the \emph{$3$-uniform daisy} $J_4$, the equality $\pi(J_4)=1/2$ settles the density conjecture of Bollob\'as, Leader and Malvenuto~\cite[Conjectures~2 and~3]{blm} and answers Luo's question~\cite[Question~3]{luo} for $r=3$. Falgas-Ravry and Vaughan~\cite{fv} proved $\pi(J_4)\le0.504081$, improved to $0.502135$ by Lidick\'y and Volec~\cite[Table~2]{lv}. Both uniform Tur\'an densities of $J_4$ equal $1/3$ by Teschke~\cite{teschkeuniform}.

For $J_5$, Balogh, Clemen and Lidick\'y~\cite[Section~3.16]{bcl} proved $\pi(J_5)\le0.64474184$. We obtain $\pi(J_5)=9/14$, matching the lower bound of Lidick\'y and Volec~\cite[Section~5.3]{lv} from $\mathrm{PG}(2,3)$.

In a recursive blowup with class weights $w_i$ summing to one, three independent draws fall in the same class with probability $\sum_i w_i^3$. Thus $1-\sum_i w_i^3$ is the probability that the first step decides whether the triple is an edge.

\begin{theorem}\label{thm:weighted}
Let $q\ge2$ be an integer and let $H$ be a finite $\JJ$-free $3$-graph. For any nonnegative vertex weights $\bw=(w_i)_{i\in V(H)}$, we have
\begin{equation}\label{eq:weighted}
 6\sum_{\{i,j,k\}\in H}w_iw_jw_k
 \le p_0\left[\left(\sum_i w_i\right)^3-\sum_i w_i^3\right].
\end{equation}
If at least two weights are positive, equality holds precisely for the following construction on the positive-weight vertices. Partition them into $m$ classes of equal total weight indexed by the points of a plane of order $q$. A triple meeting several classes is an edge exactly when it meets three classes indexed by noncollinear points. Repeat inside each nonsingleton class, choosing the plane separately at each step.

For $q=6$, the coefficient $p_0$ in \eqref{eq:weighted} can be replaced by $9/11-10^{-6}$.
\end{theorem}

Setting all weights equal to one gives
\begin{equation}\label{eq:finite}
 \ex(n,\JJ)\le \frac{p_0}{6}(n^3-n).
\end{equation}
For $n>1$, equality requires a plane and $n=m^d$ for some integer $d\ge1$, since each leaf at depth $d$ has normalized weight $m^{-d}=1/n$. Conversely, the construction attains \eqref{eq:finite} for every such $n$.

For $q=2$ this proves the conjecture of Bollob\'as, Leader and Malvenuto~\cite{blm} that $\ex(n,J_4)\le(n^3-n)/12$. At powers of seven, uniqueness follows from that of the Fano plane~\cite{cameron}.

Near equality in \eqref{eq:finite} forces a copy of the $3$-graph $B(\mathcal P)$ of noncollinear triples of a plane $\mathcal P$.

\begin{theorem}\label{thm:induced}
Let $q\ge2$ be an integer. If a $\JJ$-free $3$-graph $H$ on $n>1$ vertices satisfies
\[
 \frac{6|H|}{n^3-n}\ge p_0-\frac{1}{10^7m^4},
\]
then $H$ contains an induced copy of $B(\mathcal P)$ for some plane $\mathcal P$ of order $q$. In particular, if no such plane exists, then
\begin{equation}\label{eq:strict}
 \pi(\JJ)\le p_0-\frac{1}{10^7m^4}.
\end{equation}
\end{theorem}

\Cref{thm:induced} recovers a plane on a single set of $m$ vertices. As the density tends to $p_0$, the recursive construction describes almost all triples.

For a finite set $V$, let $\calR_q(V)$ consist of the following $3$-graphs. Split $V$ into $m$ classes of sizes differing by at most one, allowing empty classes. Index them by a plane of order $q$ and take all triples from three classes with noncollinear indices. Repeat inside each nonsingleton class, choosing the plane separately at each step.

\begin{theorem}\label{thm:stability}
Suppose a projective plane of order $q\ge2$ exists. If $H_n$ is a $\JJ$-free $3$-graph on $n$ vertices with $6|H_n|/n^3\to p_0$, then
\[
 \min_{R\in\calR_q(V(H_n))}\frac{6|H_n\triangle R|}{n^3}\longrightarrow0 .
\]
\end{theorem}

The freedom to choose a plane at each step also occurs in the mixing constructions of Liu and Pikhurko~\cite[Definition~1.1]{lp}. Teschke~\cite[Corollary~2]{teschke} proved \cref{thm:stability} for $q\ge31$. He stops the recursion at classes smaller than $m$. Continuing inside them changes only $O_q(n)$ triples in total.

The two bounds in \cref{thm:main} also determine the density of certain suspensions. Let $F$ be a graph with $\chi(F)=q+2$ and form its \emph{suspension} $S^3F$ by adjoining a common vertex to every edge. A $(q+1)$-colorable link cannot contain $F$, so $\pl(q+1)\le\pi(S^3F)$. Cheng, Gerbner, Hama Karim and Zhou~\cite[Theorem~1.2]{cghz} proved $\pi(S^3F)\le\pi(\JJ)$. Thus $\pi(S^3F)\le p_0$, with equality precisely when a plane of order $q$ exists.

\subsection{Proof outline}

How can we recognize the first partition of the recursive construction? Consider the \emph{codegree} of a pair, the number of its completions to an edge. When $m\mid n$, pairs in one class have codegree at most $n/m$ and pairs in distinct classes have codegree $q^2n/m$. We would like to put each pair of small codegree in a common class, but the relation of having small codegree need not be transitive.

In \cref{sec:pre} we choose vertex weights maximizing the density of the iterated blowup. Varying the weights gives a common degree on the support and relates the three codegrees of a triple.

For $q\ge7$ we use these relations in a four-vertex count. Teschke~\cite[Section~3.1]{teschke} counts quadruples using multipartite approximations to the links. We choose a configuration for which failures of transitivity exclude some of the quadruples counted in a single link. Comparing upper and lower bounds on its frequency leaves an inequality for an ordinary graph.

For $q=4,5,6$ we form classes directly from the codegrees. We control the errors in this partition well enough to find $m$ representatives inducing the noncollinear triples of a plane. At order six this gives a contradiction.

At orders three and two we use the geometry of the plane to identify the classes. In $\mathrm{PG}(2,3)$ the six lines determined by four points in general position distinguish all thirteen points. Following an idea of Balogh, Lidick\'y, Pfender and Volec~\cite{blpv} for $K_4^-$, we use the corresponding edge tests to color most vertices and then use links to determine the final classes. At order two we start with a copy of the Fano complement. The vertices that can replace its $i$th point form class $i$. Since a replacement can change the other classes, we average over copies.

Once we have the classes, we choose one representative from each. Changing a single representative preserves the plane if both choices attain the maximum number of edges. We use this fact for equality in \cref{sec:equality} and stability in \cref{sec:stability}.

\begin{center}
\begin{minipage}{\linewidth}
The \href{https://github.com/xliu2022/xliu2022.github.io/tree/a1e3fce51e2136e81eb68c292db7f41ca5c3e2b6/FlagAlgebra_Certificate/JqTuranDensity}{computational supplement on GitHub} contains the verification note, programs and certificates. The checks use exact arithmetic and require no optimization solver.
\par\smallskip\centering
\small
\begin{tabular}{@{}clcc@{}}
\toprule
Order & Main step & Sections & Supplement\\
\midrule
$q\ge8$ & Four vertices and induction in a link & \ref{sec:four}, \ref{sec:large} & S1\\
$q=7$ & Four vertices and flags in a link & \ref{sec:four}, \ref{sec:q7} & S2\\
$q=4,5,6$ & Choosing centers and rounding class weights & \ref{sec:centers}--\ref{q6:round} & S3\\
$q=3$ & Recovering thirteen classes from four points & \ref{sec:q3} & S4\\
$q=2$ & Replacing points in a Fano frame & \ref{sec:q2} & S5\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\section{Projective planes and weighted graphs}\label{sec:pre}

\subsection{The construction and its converse}\label{sec:plane}

A \emph{projective plane of order $q$} has $m=q^2+q+1$ points and as many lines. Each point lies on $q+1$ lines, each line contains $q+1$ points, and two distinct points lie on a unique common line. Any two distinct lines meet in one point. For a prime power $q$, the one- and two-dimensional subspaces of $\mathbb F_q^3$, with incidence given by containment, form the plane $\mathrm{PG}(2,q)$. The construction below works for any projective plane of order $q$.

In $B(\mathcal P)$ each pair has $q^2$ completions, the points off its line. The link of $x$ is complete $(q+1)$-partite with parts of size $q$, one for each line through $x$.

For example, \cref{fig:fano} shows the Fano plane and one link in its complement $\mathcal F$. The points are the nonzero vectors of $\mathbb F_2^3$, written as integers in binary, and the lines are the triples $\{i,j,i+j\}$. Thus $\mathcal F$ has $\binom73-7=28$ edges.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,point/.style={circle,draw=accent,fill=white,inner sep=1.1pt,minimum size=4.6mm,font=\small},line cap=round]
\begin{scope}
\coordinate (a1) at (90:2);
\coordinate (a2) at (210:2);
\coordinate (a4) at (330:2);
\coordinate (a3) at (150:1);
\coordinate (a5) at (30:1);
\coordinate (a6) at (270:1);
\coordinate (a7) at (0,0);
\draw[accent,thick] (a1)--(a2)--(a4)--cycle (a1)--(a6);
\draw[black!60] (a2)--(a5) (a4)--(a3) (0,0) circle (1);
\foreach \i in {1,...,7}{\node[point] at (a\i) {\i};}
\node at (0,-1.72) {\small The Fano plane};
\end{scope}
\begin{scope}[xshift=7.5cm,yshift=.4cm]
\foreach \i/\ang in {2/190,3/230,4/310,5/350,6/70,7/110}{\coordinate (b\i) at (\ang:1.65);}
\foreach \i in {2,3}{\foreach \j in {4,5,6,7}{\draw[accent!80] (b\i)--(b\j);}}
\foreach \i in {4,5}{\foreach \j in {6,7}{\draw[accent!80] (b\i)--(b\j);}}
\foreach \i in {2,...,7}{\node[point] at (b\i) {\i};}
\node at (0,-2.12) {\small The link of $1$ in $\mathcal F$};
\end{scope}
\end{tikzpicture}
\caption{The three lines through $1$ give the pairs $\{2,3\}$, $\{4,5\}$ and $\{6,7\}$. These are exactly the missing pairs in the link on the right.}\label{fig:fano}
\end{figure}

We now iterate the blowup of $B(\mathcal P)$. At depth zero take a singleton. At depth $d>0$, split $m^d$ vertices into $m$ equal classes indexed by the points of $\mathcal P$. Take all triples from three classes with noncollinear indices and repeat inside each class to depth $d-1$. The plane may vary from class to class.

Fix a vertex $x$. Group the other vertices by the first level at which they separate from $x$. Two vertices in different groups cannot form an edge of the link, since at the earlier separation the triple meets exactly two classes. Within a group, the lines through the point representing $x$ give a proper $(q+1)$-coloring. We can reuse the same colors for all groups, regardless of the class sizes.

There are $m(m-1)q^2$ ordered noncollinear triples in the plane. Thus, if $e_d$ is the number of edges at depth $d$, then $e_0=0$ and
\[
 6e_d=m(m-1)q^2m^{3(d-1)}+6me_{d-1}.
\]
Since $p_0(m^3-m)=m(m-1)q^2$, induction gives $6e_d=p_0(m^{3d}-m^d)$. Dividing by $6\binom{m^d}3$ and letting $d\to\infty$ proves $\pl(q+1)\ge p_0$.

Two related extremal problems involve just the first step. For $\mathcal P=\mathrm{PG}(2,q)$, replacing each point by the $q-1$ nonzero vectors in its subspace gives the triples that form bases of $\mathbb F_q^3$. This is the three-dimensional case of the construction of Ellis, Ivan and Leader~\cite[proof of Theorem~5]{eil}. By van der Pol, Walsh and Wigal~\cite[Theorem~1.2]{vww}, it has the most edges among $\JJ$-free $3$-graphs on $q^3-1$ vertices whose edges are the bases of a matroid.

A single blowup also gives a lower bound on the \emph{positive codegree density} of $\JJ$, the limiting maximum of the minimum positive codegree divided by $n$ over nonempty $\JJ$-free $3$-graphs on $n$ vertices. When $m\mid n$, replacing each point of a plane by an independent class of size $n/m$ gives every pair in an edge exactly $q^2n/m$ completions. Balogh, Halfpap, Lidick\'y and Palmer~\cite[Theorem~2.4]{bhlp} proved that the positive codegree density of $J_4$ is $4/7$. Luo~\cite[Theorem~2 and Main Theorem]{luo} proved the upper bound $q^2/m$ for $\JJ$, with equality for prime powers. Teschke~\cite[Theorem~C]{teschke} showed that equality holds precisely when a plane of order $q$ exists. In particular, the positive codegree density of $J_8$ is strictly below $36/43$.

For the upper bound on the ordinary Tur\'an density we will need to reverse the construction. The parts of the link at a point $i$ suggest which sets should be the lines through $i$. The next lemma shows that these choices agree at all points.

\begin{lemma}\label{lem:plane}
Let $t\ge3$ and let $J$ be a $3$-graph with at least one edge on $m=t(t-1)+1$ vertices. Suppose every link is complete multipartite with at most $t$ parts. Then $J=B(\mathcal P)$ for a projective plane $\mathcal P$ of~order~$t-1$.
\end{lemma}
\begin{proof}
For distinct points $i,j$ define
\[
    L(i,j)\coloneqq\{i,j\}\cup\{k\ne i,j\colon ijk\notin J\}.
\]
In $L_J(i)$, the set $L(i,j)\setminus\{i\}$ is the part containing $j$. Hence $L(i,k)=L(i,j)$ for every $k\in L(i,j)\setminus\{i\}$. Since $L(i,k)=L(k,i)$, applying the same observation at $k$ shows that any two distinct points of $L(i,j)$ determine that same set. Call the distinct sets $L(i,j)$ \emph{lines}. At most $t$ lines pass through any point.

No line contains every point, since this would preclude all edges. For a line $L$ and a point $x$ outside it, the lines joining $x$ to the points of $L$ are distinct. Hence $|L|\le t$. For any point $i$ the lines through it partition the remaining points after $i$ is removed. Hence
\[
 t(t-1)=m-1=\sum_{L\ni i}(|L|-1)
              \le (t-1)|\{L\colon i\in L\}|\le t(t-1).
\]
Equality forces $t$ lines through every point, each of size $t$. For $x\notin L$, the $t$ lines from $x$ to the points of $L$ exhaust the lines through $x$. Thus every two lines meet. Counting incidences gives $m$ lines in total. The three sides of a noncollinear triple cover $3t-3<m$ points, so a fourth point off all three sides exists. These are the axioms of a projective plane of order $t-1$, and its noncollinear triples are precisely~the~edges~of~$J$.
\end{proof}

We record a consequence for choosing representatives. Partition the vertices of a $\JJ$-free $3$-graph into $m$ nonempty classes. Draw one representative independently from each class according to any prescribed distribution on that class, and let $J$ be the induced $3$-graph on the class labels. Since every link has $m-1=q(q+1)$ vertices, Tur\'an's theorem gives
\begin{equation}\label{eq:representatives}
 |J|\le M_q\coloneqq \frac{m(m-1)q^2}{6} .
\end{equation}
Equality forces every link to be complete balanced $(q+1)$-partite. By \cref{lem:plane}, $J$ is then the $3$-graph of noncollinear triples of a plane.

Put $\delta\coloneqq M_q-\E[|J|]$. If $(m+1)\delta<1$, there is a single plane $\mathcal P$ on the labels such that
\begin{equation}\label{eq:fixedplane}
                 \Pr[J=B(\mathcal P)]\ge1-(m+1)\delta .
\end{equation}
To see this, take two independent samples and pass from one to the other by replacing the representatives one at a time. Each of the $m+1$ samples has the original law. Since $M_q$ is an integer, the probability that any sample falls short of $M_q$ is at most $(m+1)\delta$. If two consecutive samples both attain the bound, they give the same labeled graph. Indeed, when we change representative $i$, every pair $j,k$ avoiding $i$ has exactly $q^2$ completions in both graphs. The completions other than $i$ are unchanged, so the status of $ijk$ is unchanged as well. Thus the two independent graphs agree and attain the bound with probability at least $1-(m+1)\delta$. This probability is the sum of the squared probabilities of the distinct labeled graphs attaining the bound, which is at most the largest of those probabilities.

\subsection{Weighted graph inequalities}

Fix $q\ge2$ and retain $m,p_0$ from \eqref{eq:parameters}. We will use the notation
\[
 t\coloneqq q+1,\qquad c\coloneqq 1-\frac1t,\qquad
 \rho\coloneqq\frac1m,\qquad p_0=c\,\frac{1-\rho}{1+\rho}.
\]
Here $c$ is the graph Tur\'an bound in a link of total weight one, and $\rho$ is the weight of one class in the first partition of the construction. In particular $(c-p_0)/(c+p_0)=\rho$. We write $[k]\coloneqq\{1,\ldots,k\}$ and denote the positive part of a real number $x$ by $x_+\coloneqq \max\{0,x\}$. All terminating decimals in the proof stand for exact rational numbers.

On a finite vertex set with nonnegative weights $w_i$, we integrate with respect to the product of the weights, allowing repetitions and counting ordered tuples. For instance, if $G$ also denotes the adjacency matrix of a graph, then $\int G\coloneqq \sum_{i,j}w_iw_jG(i,j)$. We write $w(S)\coloneqq\sum_{i\in S}w_i$. Restriction to a subset leaves the weights unchanged unless we explicitly normalize them. All graphs are loopless, so $1-G$ includes the diagonal. A vertex in place of a measure denotes the unit mass at that vertex.

We will approximate a link by a complete multipartite graph. We need to control both the weight of the pairs we change and the sizes of the resulting parts, using the same partition. The next lemma gives these bounds together with the weighted Tur\'an inequality of Motzkin and Straus~\cite{ms}. Its proof adapts F\"uredi's argument~\cite{furedi} for graph stability.

\begin{lemma}\label{lem:turan}
Let $G$ be a $K_{k+1}$-free graph of total weight $M$, where $k\ge1$, and put $d\coloneqq(1-1/k)M^2-\int G$. There is a partition into $k$ possibly empty sets of weights $s_1,\ldots,s_k$, such that the total ordered weight of edges within sets and nonedges between sets is at most $3d$ and $\sum_i(s_i-M/k)^2\le d$. In particular, $d\ge0$. For positive vertex weights, equality holds if and only if $G$ is complete $k$-partite with all parts of~weight~$M/k$.
\end{lemma}
\begin{proof}
Choose a vertex of maximum weighted degree in the remaining graph and remove its nonneighbors, including the vertex itself, as one part. Continue until no vertices remain. The chosen vertices form a clique. Pad the partition by empty parts and denote the part masses by $s_i$.

Let $S$ be the part just removed and $R$ the remaining set. The vertex we chose has degree $w(R)$ in $S\cup R$. Every $x\in S$ therefore satisfies
\[
 \int_S G(x,y)\dd w(y)\le w(R)-\int_R G(x,y)\dd w(y)=\int_R(1-G(x,y))\dd w(y).
\]
Integrate over $S$ and sum over the steps. Each missing cross-pair is counted in just one direction. Thus~if~$I$~and~$F$ are the ordered masses of internal edges and missing cross-pairs, then $I\le F/2$. Since $\int G=M^2-\sum_i s_i^2-F+I$, we obtain
\[
 d=\sum_i\left(s_i-\frac Mk\right)^2+F-I\ge\sum_i\left(s_i-\frac Mk\right)^2+\frac F2.
\]
This gives $F\le2d$, $I\le d$ and the stated bound on the part sizes. If $d=0$, all parts have equal mass and $I=F=0$, as required.
\end{proof}

We will also need to control the second moment of the degrees. Let $k\ge2$ and let $G$ have clique number at most $k$ and total weight $M$. Write $d_i$ for its weighted degrees and $\tau$ for its ordered triangle weight. Then
\begin{equation}\label{eq:graphmoment}
 \tau\le \frac{k-2}{k-1}\int d_i^2\dd i,\qquad
 \int d_i^2\dd i\le \frac{k-1}{k}M\int d_i\dd i .
\end{equation}
The first bound follows from \cref{lem:turan} in each neighborhood. For the second, sum the two endpoint degrees over ordered edges. The union of the two neighborhoods has weight at most $M$ and the intersections count triangles. Thus $2\int d_i^2\dd i\le M\int d_i\dd i+\tau$, giving the claim.

In the four-vertex count we need a pair missing from two links simultaneously. Consider two $K_{q+1}$-free graphs on the same vertex set with weights summing to one. Draw two vertices independently, counting a repetition as a nonedge. Let $f$ be the probability of a nonedge in the first graph and $h$ the probability of a nonedge in both. As Teschke~\cite[Lemma~3]{teschke} observed, an estimate of Luo~\cite[proof of Theorem~3]{luo} gives $h\ge [1-(q-1)f]/q$. For the same two graphs the next lemma gives $h\ge 2/q^2-f/q$. The difference is $(q-2)(f-1/q)/q\ge0$ by \cref{lem:turan}.

One can also deduce \eqref{eq:pair} from the local Motzkin--Straus inequality of Abiad, Kumar and Pragada~\cite[Theorem~2.2]{akp} after restricting to a minimal support. We give a direct proof that keeps track of the diagonal terms.

\begin{lemma}\label{lem:pair}
Let $G,G'$ be graphs on the same vertex set of total weight $M$. Suppose their clique numbers are at most $a$ and $b$, respectively, where $a,b\ge1$ are integers. Write $F\coloneqq1-G$ and $F'\coloneqq1-G'$, and take products of these functions pointwise. Then
\begin{equation}\label{eq:pair}
                    \int FF'\ge \frac{2M^2}{ab}-\frac1b\int F .
\end{equation}
\end{lemma}
\begin{proof}
We may take $M=1$ by scaling, since $M=0$ is immediate. We need to show that $\int(F+bFF')\ge2/a$. Put $K(i,j)\coloneqq F(i,j)+bF(i,j)F'(i,j)$. Among the probability vectors $\bw$ minimizing $\bw^{\mathsf T}K\bw$, take one with smallest support.

If $i,j$ in the support are nonadjacent in both graphs, then $K(i,i)=K(i,j)=K(j,j)=1+b$. With $w_i+w_j$ fixed the objective is affine in $w_i$, so one of the two weights can be set to zero. This contradicts minimality of the support. Hence every independent set of $G$ on the support is a clique of $G'$ and has size at most $b$.

Write $d_i\coloneqq \sum_j F(i,j)w_j$. On the support, $FF'$ is the diagonal indicator. Transferring weight between any two support points shows that $(K\bw)_i$ is constant, and averaging gives
\[
             d_i+bw_i=(K\bw)_i=\bw^{\mathsf T}K\bw.
\]
Among the cliques of maximum cardinality in the restriction of $G$ to the support, choose one of greatest weight and denote it by $U$. For $i\in U$, let $C_i$ consist of vertices whose only nonneighbor in $U$ is $i$, including $i$ itself. Two adjacent vertices in $C_i$ could replace $i$ to enlarge $U$. Also, a heavier vertex in $C_i$ could replace $i$ to increase its weight. Thus $C_i$ is independent and $w(C_i)\le bw_i$.

Every vertex has a nonneighbor in $U$ by maximality. The sum $\sum_{i\in U}d_i$ counts vertices in $\bigcup_i C_i$ once and all others at least twice. Hence
\[
 a \bw^{\mathsf T}K\bw\ge \sum_{i\in U}(d_i+bw_i)
              \ge \sum_{i\in U}\big(d_i+w(C_i)\big)\ge2 .
\]
This proves the claim at the minimum, hence for all weights.
\end{proof}

\subsection{Choosing the vertex weights}

We return to the three independent draws preceding \cref{thm:weighted}. If they all fall in the same class, the recursion starts afresh. Thus the limiting density of the iterated blowup is the conditional probability of an edge given that the three draws do not all fall in one class, as in Pikhurko~\cite[eq.~(11)]{pik}.

Let $H$ be a finite $\JJ$-free $3$-graph with at least one edge. Write $A$ for its symmetric edge indicator, zero on repeated vertices. We also write $A(\lambda,\mu,\nu)\coloneqq\sum_{i,j,k} A(i,j,k)\lambda_i\mu_j\nu_k$ for the associated trilinear form, and use the same convention for other functions of three variables. Define
\begin{equation}\label{eq:ratio}
 P\coloneqq\max_\mu\frac{A(\mu,\mu,\mu)}{1-\sum_i\mu_i^3},
\end{equation}
where $\mu$ ranges over probability vectors. Set the quotient to zero at point masses. If $\max_i\mu_i=1-s$, an edge needs at least two draws outside the largest class. Thus the numerator is $O(s^2)$ and the denominator is $3s+O(s^2)$. The quotient is continuous on the closed simplex and attains its maximum $P\in(0,1]$.

Fix a maximizer $\mu$ and restrict to its positive support $\Omega$. When all three draws agree, the density contributed by the next copy is again $P$. We account for this by setting $W(i,j,k)\coloneqq A(i,j,k)+P\one_{\{i=j=k\}}$. By \eqref{eq:ratio} and homogeneity,
\begin{equation}\label{eq:opt}
 W(\lambda,\lambda,\lambda)=
 A(\lambda,\lambda,\lambda)+P\sum_i\lambda_i^3
 \le P\Big(\sum_i\lambda_i\Big)^3
 \qquad (\lambda\ge0),
\end{equation}
with equality at $\lambda=\mu$.

The first two variations of \eqref{eq:opt} control the degrees and codegrees at a maximizer.

\begin{lemma}\label{lem:weights}
Put $h_{ij}\coloneqq W(i,j,\mu)$, so $h_{ii}=P\mu_i$. For each $i\in\Omega$,
\[
 W(i,\mu,\mu)=P,\qquad
 A(i,\mu,\mu)=P(1-\mu_i^2),\qquad
 \mu_i\le\frac{c-P}{c+P}.
\]
The matrix $P\one\one^{\mathsf T}-h$ is positive semidefinite, with $\one$ here the all-ones vector. In particular
\begin{equation}\label{eq:hessian}
                        h_{ij}\le2(h_{ik}+h_{jk}).
\end{equation}
\end{lemma}
\begin{proof}
For any real vector $\bw$, put $\lambda=\mu+s\bw$ in~\eqref{eq:opt}. Since $\mu$ is positive on $\Omega$, both signs of small $s$ are allowed. Expanding the difference gives
\[
 0\le 3s\left(P\sum_i w_i-W(\bw,\mu,\mu)\right)
      +3s^2\left(P\Big(\sum_iw_i\Big)^2-\bw^{\mathsf T}h\bw\right)+O(s^3).
\]
The linear coefficient is zero. Taking $\bw=\delta_i$ gives $W(i,\mu,\mu)=P$, of which $P\mu_i^2$ comes from the diagonal. Applying \cref{lem:turan} to the link on $\Omega\setminus\{i\}$ yields
\[
 P(1-\mu_i^2)=A(i,\mu,\mu)\le c(1-\mu_i)^2,
 \qquad (c+P)\mu_i\le c-P.
\]
The quadratic coefficient is nonnegative, proving the matrix assertion. For $\bw=\delta_i+\delta_j-2\delta_k$ this gives
\[
  h_{ii}+h_{jj}+4h_{kk}+2h_{ij}\le4h_{ik}+4h_{jk}.
\]
Dropping the diagonal terms gives~\eqref{eq:hessian}.
\end{proof}

On restricting the weights to a class, we may lose the common degree. We bound the resulting variation in terms of the loss in density. Let $T$ be a symmetric $[0,1]$-valued kernel on triples of a finite set $\Omega$. Suppose $0\le p\le1$ and $T(\nu,\nu,\nu)\le p\,\nu(\Omega)^3$ for every nonnegative measure $\nu$. For a probability measure $\sigma$ put $u_x\coloneqq T(x,\sigma,\sigma)$ and $a_x\coloneqq u_x-p$. Then
\begin{equation}\label{eq:degreeloss}
 \E_\sigma\big[(u_x-p)^2\big]\le \frac85(p-\E_\sigma[u_x]).
\end{equation}
Indeed, take $\dd\nu\coloneqq (1+a_x/2)\dd\sigma$. Expanding the inequality for $\nu$ gives, for independent draws~$x,y,z$~from~$\sigma$,
\begin{align*}
 0&\ge \E[u_x]-p+\frac32\E[a_x^2]+\frac34\E[(T(x,y,z)-p)a_xa_y]
              +\frac18\E[(T(x,y,z)-p)a_xa_ya_z]\\
 &\ge \E[u_x]-p+\frac58\E[a_x^2] .
\end{align*}
Here $|a_z|,|T-p|\le1$ and $\E[|a_xa_y|]=(\E[|a_x|])^2\le\E[a_x^2]$.

\subsection{Sampling from the iterated blowup}\label{sec:words}
To sample actual edges, we must decide what happens when the three draws agree. We draw again inside the common class, repeating until the first disagreement. On $\Omega^{\mathbb N}$ use the product law $\nu\coloneqq \mu^{\otimes\mathbb N}$. For three words let $U$ be the indicator that their letters form an edge at the first coordinate where the letters are not all equal. Set $U=0$ if the three words coincide. At any fixed word the link splits into layers according to first disagreement with the root. Different layers have no edges between them and each layer is a blowup of a link in the original graph. In particular each link~is~$K_{q+2}$-free.

The certificates will require a prescribed density $p$, usually $p_0$. Whenever $0<p\le P$, set $G\coloneqq(p/P)U$. The choice of $\mu$ gives two useful properties of $G$,
\begin{align}
  \int G(x,y,z)\dd\nu(y)\dd\nu(z)&=p\qquad\text{for each word }x,\label{eq:reg}\\
  \int G\dd\xi^{\otimes 3}&\le p\,\xi(\Omega^{\mathbb N})^3
                    \qquad\text{for every finite nonnegative measure }\xi.\label{eq:set}
\end{align}
To prove~\eqref{eq:reg}, sum over the first coordinate at which the three words split. By \cref{lem:weights}, the contribution of the first $r$ coordinates is
\[
 p\sum_{k\in[r]}(1-\mu_{x_k}^2)\prod_{j<k}\mu_{x_j}^2
    =p\left(1-\prod_{j\in[r]}\mu_{x_j}^2\right)\longrightarrow p
\]
since $\max_i\mu_i<1$.

To prove \eqref{eq:set}, let $m_a$ be the $\xi$-mass of words with prefix $a$. Apply~\eqref{eq:opt} to the vector $(m_{ai})_i$. Triples first splitting just after $a$ contribute at most $p(m_a^3-\sum_i m_{ai}^3)$. Summing up to depth $r$ gives
\[
 p\sum_{|a|<r}\left(m_a^3-\sum_i m_{ai}^3\right)
   =p\left(\xi(\Omega^{\mathbb N})^3-\sum_{|a|=r}m_a^3\right)
   \le p\,\xi(\Omega^{\mathbb N})^3.
\]
The contributions from triples that split by depth $r$ increase to the full integral, since a triple that never splits contributes zero. Monotone convergence proves the inequality even when $\xi$ has atoms. The same calculation applies to any distribution on words of finite length. For the product law and $p=P$, equality holds in the bound for each prefix. Restoring the final diagonal term $P\sum_{|a|=r}m_a^3$ gives equality in~\eqref{eq:opt} for the finite word graph.

For $p=P$ the expected number of edges on $n$ independent words is $P\binom n3$. The sample is $\JJ$-free since every pair in $\JJ$ lies in an edge, so any copy would use distinct words. Hence $P\le\pi(\JJ)$. For $q\ge31$ this also gives the inequality in \eqref{eq:weighted} from Teschke~\cite[Theorem~A]{teschke}.

\paragraph{Conditional sampling.} The flag calculations use two consequences of \eqref{eq:reg} and \eqref{eq:set}.
Sample independent words $X_0,X_1,\ldots$ of law $\nu$. Given the words, take independent Bernoulli trials on the unordered triples of positions, with means $G(X_i,X_j,X_k)$ and results $E_{ijk}$. Use the same outcome on every occurrence of a given unordered triple. The sample is exchangeable. It remains $\JJ$-free because the trials only delete edges from the sample defined by $U$. Condition on the words at designated roots and on all trials internal to those roots. A \emph{flag} records edge information on the roots and a group of fresh positions.

For a root $i$ and two fresh positions $a,b$, the conditional expectation of $E_{iab}-p$ vanishes by~\eqref{eq:reg}. Two disjoint groups of fresh positions give conditionally independent, identically distributed codes $U_1,U_2$ if each code uses only its own group and the roots, according to the same rule. If their conditional law is $z$ and $M$ is a positive semidefinite matrix, then
\[
           \E[M_{U_1,U_2}\mid\text{root data}]=z^{\mathsf T}Mz\ge0 .
\]

This is the conditional square argument in Razborov's flag algebra method~\cite{raz}. If both codes use the same random ordering of the roots, include that ordering in the conditioning data.

For the second application, keep the root data fixed. Select a fresh position $a$ by a rule using $X_a$ and the trials on $a$ and two roots. Let $I_a$ be the indicator of selection and apply the same rule at $b,c$. Put $f(x)\coloneqq\Pr[I_a=1\mid X_a=x,\text{ root data}]$ and $\dd\xi\coloneqq f\dd\nu$. The selections are independent given the words and root data and use no trial on $abc$. Thus~\eqref{eq:set} gives
\begin{equation}\label{eq:sel}
 \E[I_aI_bI_c(p-E_{abc})\mid\text{root data}]
   =p\,\xi(\Omega^{\mathbb N})^3-\int G\dd\xi^{\otimes3}\ge0 .
\end{equation}
The same arguments apply on a finite probability space. Independence is between groups of positions, even when their sampled values may coincide.

\paragraph{Checking a flag inequality.} Expand products of conditional probabilities using disjoint fresh positions at the same roots. Summing over unspecified incidences gives a linear combination of labeled event probabilities. Exchangeability lets us average the coefficients over labelings.

We also apply \cref{lem:turan,lem:pair} inside one or two links. With the roots fixed, give each of $N$ fresh positions a bounded nonnegative weight depending on its incidences with the roots. On a common neighborhood of an $r$-clique the clique bound in that link drops by $r$. Apply the graph inequality to each realization, take conditional expectations and divide by $N^2$. The $N$ diagonal terms contribute $O(1/N)$, and the other terms all have the same expectation. Letting $N\to\infty$ gives the inequality for two~fresh~positions.

To prove a lower bound, we subtract nonnegative combinations of these inequalities and conditional squares from the target and add identities of mean zero. The verifier checks the matrix signs and the remaining event coefficients. The supplement explains how to bound the contribution of any negative coefficients.

\section{A four-vertex count for \texorpdfstring{$q\ge7$}{q at least 7}}\label{sec:four}

Suppose $x,y$ lie in distinct first-level classes of the recursive construction and both $xyz$ and $xyw$ are edges. Then $xzw$ and $yzw$ are both nonedges precisely when $z,w$ lie in the same class. Indeed, their indices lie off the line through the indices of $x,y$. If they were distinct, the two nonedges would force their line to contain the indices of both $x$ and $y$.

For $q\ge7$ we count this configuration in an arbitrary $\JJ$-free $3$-graph. Fixing $x,y$ gives a lower bound by \cref{lem:pair}. Fixing $z,w$ gives an upper bound that accounts for failures of transitivity. Comparing the bounds reduces $P\le p_0$ to an inequality in a single link, stated in \cref{prop:link}.

Fix $q\ge7$ and a maximizing distribution $\mu$ on a $\JJ$-free $3$-graph $\mathcal H$ with at least one edge, as in \cref{sec:pre}. Put
\begin{equation}\label{eq:notation}
 u\coloneqq \frac1t,\qquad \eta\coloneqq \frac{2}{1+\rho},\qquad
 \eps\coloneqq c-p_0+\begin{cases}10^{-7} & q=7,\\ 10^{-4}\rho & q\ge8.\end{cases}
\end{equation}
For the upper bound it suffices to consider
\begin{equation}\label{eq:window}
                       P\ge c-\eps .
\end{equation}
We allow $P$ to fall slightly below $p_0$ so that the estimates also apply in \cref{thm:induced} and \cref{sec:stability}.

In \cref{sec:four,sec:links} we use the finite kernel $W$ of \eqref{eq:opt}, including its diagonal value $P$. For the link at $x$ we write
\[
 G_x(y,z)\coloneqq W(x,y,z),\qquad\text{so that}\qquad h_{xy}=\int G_x(y,z)\dd z,
\]
where $\dd z=\dd\mu(z)$.

We call $x,y$ \emph{close} if their codegree is at most $\ell\coloneqq 0.32$. Write
\[
 R_x\coloneqq\{y\colon h_{xy}\le\ell\},\qquad S_x\coloneqq\Omega\setminus R_x,\qquad
 r_x\coloneqq\mu(R_x),\qquad a_x\coloneqq1-r_x .
\]
Let $R_{xy},S_{xy}$ be the corresponding indicators. Both are symmetric. By \cref{lem:weights} and~\eqref{eq:window}, $h_{xx}=P\mu_x\le P(c-P)/(c+P)\le\eps<\ell$. Thus $x\in R_x$ and the \emph{exterior link} $G_x[S_x]$ is a simple $K_{t+1}$-free graph. Let $D_x$ be its Tur\'an deficit. We separate the rest of the degree of $x$ into the contribution $2H_x$ from pairs crossing between $R_x$ and $S_x$ and the contribution $I_x$ from pairs in $R_x$, including the diagonal term. Thus
\begin{equation}\label{eq:decomp}
 D_x\coloneqq ca_x^2-\int_{S_x^2}G_x,\qquad
 H_x\coloneqq \int_{R_x\times S_x}G_x,\qquad I_x\coloneqq \int_{R_x^2}G_x .
\end{equation}
We drop the root subscript when averaging, so $H\coloneqq\E[H_x]$ and $r\coloneqq\E[r_x]$. We need to control pairs just above the threshold $\ell$ as well as close pairs. For every $x$, \cref{tab:parameters} gives upper bounds $R$ on $\mu(R_x)$ and $Z_0$ on $\mu\{y\colon h_{xy}\le h_*\}$. The last two columns enter \eqref{eq:link}.
\begin{table}[htbp]\centering
\begin{tabular}{@{}lccccc@{}}
\toprule
 & $R$ & $h_*$ & $Z_0$ & $L$ & $\omega$\\
\midrule
$q=7$ & $0.0278$ & $0.5$ & $0.043$ & $0.5086$ & $0.104$\\
$q=8$ & $0.0216$ & $0.49$ & $0.032$ & $0.5068$ & $0.016$\\
$q\ge9$ & $1.6\rho$ & $\ell$ & $R$ & $(1+\rho)/2-0.0002$ & $0$\\
\bottomrule
\end{tabular}
\caption{Codegree thresholds and constants for the exterior link.}\label{tab:parameters}
\end{table}

The following bounds hold at every root. In particular, after normalizing the weight of $S_x$ to one, its link has deficit at most $\eps$.

\begin{lemma}\label{lem:cap}
For each $x$,
\begin{align}
           r_x<R,\qquad &\mu\{y\colon h_{xy}\le h_*\}<Z_0, \label{q7:mass}\\
           P&=ca_x^2-D_x+2H_x+I_x,\label{q7:decomp}\\
           0\le D_x&\le\eps-r_x\big(2(c-\ell)-cr_x\big)\le\eps a_x^2 .\label{eq:cap}
\end{align}
\end{lemma}
\begin{proof}
For $\tau\in\{\ell,h_*\}$ let $z\coloneqq \mu\{y\colon h_{xy}\le\tau\}$. Since the mean of $h_{xy}$ is $P$, we have $z\le(1-P)/(1-\tau)\le(1-c+\eps)/(1-\tau)$. The contribution to $\int G_x$ of pairs with at least one entry in this set is at most $2\tau z$. On its complement \cref{lem:turan} gives
\[
           P\le c(1-z)^2+2\tau z,\qquad z\big(2(c-\tau)-cz\big)\le\eps .
\]
For $\tau=\ell$ the initial bound gives $z<b$, where $b=0.24$ for $q=7$ and $b=0.2$ otherwise. The concave function $z(2(c-\tau)-cz)$ exceeds $\eps$ at both ends of $[R,b]$, so $z<R$. For $\tau=h_*>\ell$ the same test excludes $[0.043,0.32]$ for $q=7$ and $[0.032,0.27]$ for $q=8$. The endpoint inequalities follow by substitution for $q=7,8$ and by the calculation below for $q\ge9$. This proves~\eqref{q7:mass}.

Splitting the degree of $x$ according to~\eqref{eq:decomp} gives~\eqref{q7:decomp}. Since $I_x+H_x=\int_{R_x}h_{xy}\dd y\le\ell r_x$, we get
\[
 0\le D_x=ca_x^2-P+2H_x+I_x
 \le c(1-r_x)^2-(c-\eps)+2\ell r_x
 =\eps-r_x\big(2(c-\ell)-cr_x\big).
\]
Here $2(c-\ell)-cR>2\eps$ since $c\ge7/8$, $R<0.028$ and $\eps<0.031$. Thus $D_x\le\eps(1-2r_x)\le\eps a_x^2$, as claimed~in~\eqref{eq:cap}.
\end{proof}

For $q\ge9$ we check the endpoint inequalities in \cref{lem:cap} together with the coefficient bounds in \cref{sec:cancellation} and the derivative estimates in \cref{sec:large}. Section~S1 lists the sixteen expressions $E(q)$ whose positivity we need. Since $h_*-4R=(8/25)(m-20)/m$, the positive factor $q^3t^5m^2(m+1)(m-20)$ clears the denominators. Each $E(q)$ is bounded as $q\to\infty$, so the resulting polynomial $P_E$ has degree at most $16$. Write
\[
 P_E(q)=\sum_{j=0}^{16}a_j\binom{q-9}{j},\qquad
 a_j=\sum_{i=0}^j(-1)^{j-i}\binom ji P_E(9+i).
\]
Exact evaluation gives $a_0>0$ and $a_j\ge0$ for all $j$ in each case (Table~S1). Thus $P_E(q)>0$ for every integer $q\ge9$.

For $v\in S_x$ write $F_x\coloneqq1-G_x$ on $S_x^2$ and call $b_x(v)\coloneqq\int_{S_x}F_x(v,w)\dd w$ the \emph{nondegree} of $v$. It includes the weight of $v$ itself. We will use two measures of the deviation of the exterior link from the balanced complete $t$-partite graph,
\begin{align}
 T_x&\coloneqq \int_{S_x^3}G_x(y,z)F_x(v,y)F_x(v,z)\dd v\dd y\dd z,\label{eq:T}\\
 V_x&\coloneqq \int_{S_x}(b_x(v)-u a_x)^2\dd v .\label{eq:V}
\end{align}
Here $T_x$ counts ordered triples in which $yz$ is an edge and $v$ is isolated, while $V_x$ measures the squared deviation of the nondegrees from $ua_x$. Both vanish in the balanced graph. To keep track of pairs just above the first threshold, put
\[
 \xi_x\coloneqq \begin{cases}
   \int_{S_x}(h_*-h_{xv})_+\dd v & q=7,\\
   \mu\{v\colon \ell<h_{xv}\le h_*\} & q\ge8,
 \end{cases}
 \qquad
 \zeta\coloneqq \begin{cases}
      \xi & q=7,\\
      (h_*-\ell)\xi & q\ge8 .
 \end{cases}
\]
In both cases $\zeta$ bounds the average shortfall $\E_x\big[\int_{S_x}(h_*-h_{xv})_+\dd v\big]$. For $q\ge9$ we have $h_*=\ell$, so $\xi=\zeta=0$.

\subsection{Counting from the two opposite pairs}
We start with the common pair $x,y$. For $y\in S_x$ let
\[
 A_{xy}\coloneqq\{z\in S_x\cap S_y\colon W(x,y,z)=1\},\qquad m_{xy}\coloneqq\mu(A_{xy}).
\]
For fixed $x,y$, the two remaining positions must form a nonedge of both links on $A_{xy}$. We therefore estimate the quantity
\begin{equation}\label{eq:Q}
 Q\coloneqq \int_{S_{xy}=1}\left(\int_{A_{xy}^2}
              F_x(z,w)F_y(z,w)\dd z\dd w\right)\dd x\dd y .
\end{equation}
Thus $Q$ counts the prescribed configuration subject to the further condition that none of $xy,xz,xw,yz,yw$ is close. We allow $z=w$.

In the recursive construction with uniform weights, pairs in one class have codegree at most $\rho$ and pairs in distinct classes have codegree $q^2\rho$. Thus closeness is exactly membership in the same class. For $x,y$ in different classes, $A_{xy}$ consists of the $q^2$ classes off their line. By the observation at the start of this section, once we choose one of these classes, both $z$ and $w$ must lie in it. Hence
\[
 Q=(1-\rho)q^2\rho^2=u^2(1-\rho)^3=c\rho(1-\rho)^2 .
\]
The last two forms are the leading terms of the lower and upper bounds below. Introduce the constants
\begin{equation}\label{eq:ABC}
                   A\coloneqq\frac{1+2u}{q},\qquad
                   B\coloneqq \frac{q+2}{q^2},\qquad C\coloneqq 1-\frac1q .
\end{equation}

A lower bound comes from applying the two-graph inequality to the links of $x$ and $y$ on their common set of completions.

\begin{lemma}\label{lem:lower}
We have
\begin{equation}\label{eq:lower}
 Q\ge u^2\E[a_x^3]-A\E[a_xD_x]+B V+\frac{T}{q}-\frac{4H}{q^2}.
\end{equation}
\end{lemma}
\begin{proof}
Both $G_x$ and $G_y$ induce $K_{q+1}$-free graphs on $A_{xy}$. For instance, a $(q+1)$-clique in $G_x[A_{xy}]$ extends to a $(q+2)$-clique by adding $y$. By~\eqref{eq:pair} the inner integral in~\eqref{eq:Q} is at least
\[
               \frac{2m_{xy}^2}{q^2}-\frac1q\int_{A_{xy}^2}F_x .
\]

Write $k_x(y)\coloneqq a_x-b_x(y)$ for the degree of $y$ in $G_x[S_x]$. To obtain $A_{xy}$ from this neighborhood we remove its intersection with $R_y$. For fixed $y$, every removed point $z$ gives an edge $xz$ of $G_y$ with $x\in S_y$ and $z\in R_y$. Integrating the loss over $x$ therefore gives at most $H_y$, so
\[
  \int_{S_{xy}=1}(k_x(y)-m_{xy})\dd x\dd y\le H .
\]
Since $0\le m_{xy}\le k_x(y)\le1$, the loss in the square is at most $2(k_x(y)-m_{xy})$. Also,
\[
 \int_{S_x}(b_x-ua_x)=a_x^2-\int_{S_x^2}G_x-ua_x^2=D_x,\qquad
 k_x(y)=ca_x-(b_x(y)-ua_x).
\]
Squaring the expression for $k_x(y)$ and integrating over $y\in S_x$ gives the three terms below. Replacing $k_x(y)$ by $m_{xy}$ costs at most $2H$ after averaging over $x$, so
\begin{equation}\label{eq:msq}
 \int_{S_{xy}=1}m_{xy}^2\dd x\dd y
       \ge\E\big[c^2a_x^3-2ca_xD_x+V_x\big]-2H .
\end{equation}
For the negative term, enlarge $A_{xy}$ to the full neighborhood of $y$ in $G_x[S_x]$. Write $M=a_x$ and restrict all variables to $S_x$. Expanding $G_x=1-F_x$ gives
\begin{align*}
 \int G_x(y,z)G_x(y,w)F_x(z,w)
 &=M\int F_x-2\int b_x^2+\int F_x(y,z)F_x(y,w)F_x(z,w)\\
 &=M\int F_x-\int b_x^2-T_x\\
 &=ucM^3+(1-2u)MD_x-V_x-T_x.
\end{align*}
The second line uses~\eqref{eq:T}. In the last line we used $\int F_x=uM^2+D_x$ and $\int b_x^2=u^2M^3+2uMD_x+V_x$ from~\eqref{eq:V}. Combining this with~\eqref{eq:msq} gives~\eqref{eq:lower}, since $c=qu$ and
\[
 \frac{2c^2}{q^2}-\frac{uc}{q}=u^2,\qquad
 \frac{4c}{q^2}+\frac{1-2u}{q}=A,\qquad \frac2{q^2}+\frac1q=B.\qedhere
\]
\end{proof}

For the upper bound on $Q$ we fix the opposite pair $z,w$. If $w\in R_z$, then $x,y\in S_z$ form an edge in $G_z$ and avoid the neighborhood of $w$ there. Put
\[
 \ell_{zw}\coloneqq \int_{S_z}G_z(w,i)\dd i\le h_{zw}\le\ell .
\]
For $z=w$ this is zero. By \cref{lem:turan} the available ordered mass is at most $c(a_z-\ell_{zw})^2$. Since $\int_{R_z}\ell_{zw}\dd w=H_z$,
\[
 \int_{R_z} c(a_z-\ell_{zw})^2\dd w
 =cr_za_z^2-c\int_{R_z}(2a_z-\ell_{zw})\ell_{zw}\dd w
 \le cr_za_z^2-c(2-2R-\ell)H_z.
\]
If $w\in S_z$, then $x,y$ form an edge and $w$ is isolated in $G_z$ on these three positions. This contributes to $T_z$, with the additional restriction $x,y\in S_w$. We conclude that
\begin{equation}\label{eq:upper}
 Q\le c\E[r_xa_x^2]-c(2-2R-\ell)H+T-Y,
\end{equation}
where we may take $Y$ to be the weight of any collection of configurations counted by $T$ but excluded by the restriction $x,y\in S_w$.

We can exclude configurations arising from a failure of transitivity. Such a failure is a triple $z,x,y$ with $x,y$ both close to $z$ but not to each other. Let $N$ be the total weight of these triples, and let $U$ be the corresponding count with each triple weighted further by $h_{xy}$. Write
\begin{align*}
 N&\coloneqq \int R_{zx}R_{zy}S_{xy},& U&\coloneqq \int R_{zx}R_{zy}S_{xy}h_{xy},\\
 f_{zx}&\coloneqq \mu(R_z\setminus R_x),& J&\coloneqq \int R_{zx} f_{zx}^2\dd z\dd x .
\end{align*}
In particular $\int R_{zx}f_{zx}\dd z\dd x=N$. We have
\begin{equation}\label{q7:trans}
 h_*N-R\zeta\le U\le4RN+4\int R_{zx} f_{zx}\ell_{zx}\dd z\dd x .
\end{equation}
For the lower bound, replacing $h_{xy}$ by $h_*$ costs at most $\zeta$ on average over $x,y$ with $S_{xy}=1$. For each such pair the possible choices of $z$ lie in $R_x\cap R_y$ and have total weight at most $R$. For the upper bound, \eqref{eq:hessian} and symmetry give
\[
 U\le2\int R_{zx}R_{zy}S_{xy}(h_{zx}+h_{zy})
   =4\int R_{zx}f_{zx}h_{zx}\dd z\dd x.
\]
Now $h_{zx}\le r_z+\ell_{zx}\le R+\ell_{zx}$ when $R_{zx}=1$, which proves~\eqref{q7:trans}.

To turn a triple $z,x,y$ counted by $N$ into a configuration counted by $T$ but excluded from $Q$, take $v\in S_x\cap S_y\cap S_z$ with $W(v,x,y)=1$. Such choices have mass at least $h_{xy}-3R$. Discard those with $W(v,z,x)=1$ or $W(v,z,y)=1$. The first loss is at most $RH$ after integration, by summing first over $y\in R_z$ and using $x\in R_z$, $v\in S_z$. The second is bounded in the same way. Each remaining quadruple contributes to $T_v$ with isolated vertex $z$ and ordered edge $(x,y)$. In the count leading to \eqref{eq:upper}, the opposite pair is now $(v,z)$, so we would need $x,y\in S_z$. In fact both lie in $R_z$. We can therefore take their mass as $Y$ in~\eqref{eq:upper}, giving
\begin{equation}\label{q7:Y}
                            Y\ge U-3RN-2RH .
\end{equation}

We also need to bound $I$. If closeness were transitive, the sets $R_x$ would form a partition and \eqref{eq:opt} would give $I\le P\E[r_x^2]$ by summing over the classes. Comparing $R_x$ and $R_z$ for each close pair gives the following error bound without assuming transitivity,
\begin{equation}\label{q7:inside}
                         I\le P\,\E[r_x^2]+(2+c)N-\frac JR.
\end{equation}
To prove it, write $I=\int R_{xz} I_x/r_x\dd x\dd z$. For $z\in R_x$, let $a\coloneqq r_x$, $b\coloneqq r_z$, $s\coloneqq \mu(R_x\cap R_z)$. Both $a$ and $b$ are positive. On $(R_x\cap R_z)^2$ the integral of $G_x$ is at most $cs^2$, by applying \cref{lem:turan} off $x$ and adding the lone diagonal term $P\mu_x^2$, with $P\le c$. Thus
\[
 \frac{I_x}{a}-\frac1b\int_{R_z^2}G_x
 \le\frac{a^2-s^2}{a}+cs^2\left(\frac1a-\frac1b\right)_+
 \le2(a-s)-\frac{(a-s)^2}R+c(b-s).
\]
Indeed, $(a^2-s^2)/a=2(a-s)-(a-s)^2/a$, and $s^2(1/a-1/b)_+\le(b-a)_+\le b-s$ since $s^2\le ab$. Integrating over $R_{xz}=1$ gives $N$ for each of $a-s$ and $b-s$, and $J$ for $(a-s)^2$ by symmetry. For the comparison term apply~\eqref{eq:opt} to the restriction of $\mu$ to $R_z$. This gives
\[
 \int R_{xz}\frac{1}{r_z}\int_{R_z^2}G_x\dd x\dd z
 =\int \frac1{r_z}\int_{R_z^3}W\dd\mu^3\dd z
 \le \int\frac{Pr_z^3}{r_z}\dd z=P\E[r_z^2],
\]
which proves~\eqref{q7:inside}.

\subsection{Reduction to one link}\label{sec:cancellation}
The lower and upper bounds on $Q$ involve the deviations of the exterior links from the balanced complete $t$-partite graph. On subtraction, the contribution from the exterior link at $x$ is $CT_x-BV_x$. To absorb this term we need the following estimate, proved in \cref{sec:large} for $q\ge8$ and in \cref{sec:q7} for $q=7$.

\begin{proposition}\label{prop:link}
Under~\eqref{eq:window}, with the constants of \cref{tab:parameters} and~\eqref{eq:ABC}, every exterior link satisfies
\begin{equation}\label{eq:link}
                CT_x-BV_x+\omega\xi_x\le (L-A)D_x .
\end{equation}
\end{proposition}

Assume \cref{prop:link}. We will combine the comparison of the two counts with the degree identity \eqref{q7:decomp} so that the terms linear in $r-\rho$ cancel. Set $Z\coloneqq \E\big[(r_x-\rho)^2\big]$ and $\Lambda\coloneqq c(2-2R-\ell)-4/q^2$. Subtracting the lower bound of \cref{lem:lower} from \eqref{eq:upper} and using $a_xD_x\le D_x$ gives
\[
 0\le\E[cr_xa_x^2-u^2a_x^3]+AD+CT-BV-\Lambda H-Y .
\]
By~\eqref{eq:link}, $AD+CT-BV\le LD-\omega\xi$. Expanding the first term around $\rho$ now gives
\begin{equation}\label{q7:combine}
 0\le c(1-\rho)(r-\rho)-c(2-R)Z+LD-\Lambda H-Y-\omega\xi .
\end{equation}
Indeed $u^2=(c+u^2)\rho$ and
\[
 cz(1-z)^2-u^2(1-z)^3
 =c(1-\rho)(z-\rho)-(c+u^2)(2-z-\rho)(z-\rho)^2 .
\]
For $z\le R$ we have $(c+u^2)(2-z-\rho)\ge c(2-R)$. On the other hand, averaging~\eqref{q7:decomp} and using~\eqref{q7:inside}~gives
\begin{align*}
 (1-\E[r_x^2])(P-p_0)
 &\le \E\big[c(1-r_x)^2-p_0(1-r_x^2)\big]-D+2H+(2+c)N-\frac JR\\
 &=-2p_0(r-\rho)+(c+p_0)Z-D+2H+(2+c)N-\frac JR .
\end{align*}
Here the constant term vanishes by~\eqref{eq:parameters}. The right side of \eqref{q7:combine} is nonnegative, so we may add $\eta$ times this quantity to the upper bound above. Since $\eta c(1-\rho)=2p_0$ and $\eta c=c+p_0$, the linear terms in $r-\rho$ cancel. Thus
\begin{equation}\label{eq:before}
\begin{aligned}
 (1-\E[r_x^2])(P-p_0)
 &\le -\eta c(1-R)Z-(1-\eta L)D-(\eta\Lambda-2)H-\eta\omega\xi\\
 &\qquad{}+(2+c)N-\eta Y-\frac JR .
\end{aligned}
\end{equation}

The term $(2+c)N$ is the cost of treating the sets $R_x$ as classes in \eqref{q7:inside}. The same failures of transitivity gave the saving $Y$ in \eqref{eq:upper}. To use this saving together with $J/R$, put
\[
 K\coloneqq\frac{2+c-\eta(h_*-3R)}{h_*-4R}.
\]
Since $h_*\le1/2$, $c\ge7/8$ and $\eta<2$, we have $K>15/4$. By \eqref{q7:Y} and the two bounds on $U$ in \eqref{q7:trans},
\begin{align*}
 (2+c)N-\eta Y-J/R
 &\le K(h_*-4R)N+2\eta RH+\eta R\zeta-J/R\\
 &\le 2\eta RH+(K+\eta)R\zeta
   +\int R_{zx}\left(4Kf_{zx}\ell_{zx}-\frac{f_{zx}^2}{R}\right)\dd z\dd x .
\end{align*}
For $0\le f\le R$ and $0\le v\le\ell$ we have
\[
 4Kfv-\frac{f^2}R\le v\left(4Kf-\frac{f^2}{R\ell}\right)\le vR(4K-1/\ell),
\]
since $4K>2/\ell$. As $\int R_{zx}\ell_{zx}\dd z\dd x=H$, we obtain
\begin{equation}\label{eq:transcost}
 (2+c)N-\eta Y-J/R\le(2\eta+4K-1/\ell)RH+(K+\eta)R\zeta .
\end{equation}
Substituting \eqref{eq:transcost} in \eqref{eq:before} gives
\begin{equation}\label{eq:master}
 (1-\E[r_x^2])(P-p_0)\le -\eta c(1-R)Z-d_*D-p_*H-x_*\xi ,
\end{equation}
where $d_*\coloneqq1-\eta L$. We specify the other two coefficients for each range of $q$.

For $q=7$ we need the saving of $RH/\ell$ in \eqref{eq:transcost}. Here $\zeta=\xi$, $\eta=57/29$ and $d_*=49/145000>0.00033$. The program \field{verify\_q7.py} checks $\eta c(1-R)>1$ and
\[
 p_*\coloneqq\eta\Lambda-2-(2\eta+4K-1/\ell)R>0.022,\qquad
 x_*\coloneqq\eta\omega-(K+\eta)R>0.0027 .
\]
For $q\ge8$ put $h\coloneqq h_*$. Here $\zeta=(h-\ell)\xi$. Dropping the saving $RH/\ell$ and replacing $2+c$ by $3$ in $K$, we may take
\begin{align}
 x_*&\coloneqq\eta\omega-(3-\eta R)\frac{(h-\ell)R}{h-4R},\label{eq:coeffa}\\
 p_*&\coloneqq\eta\Lambda-2-\big(3-\eta(h-3R)\big)\frac{4R}{h-4R}-2\eta R .
 \label{eq:coeffb}
\end{align}
Section~S1 gives $\eta c(1-R)>1$, $d_*>0.00009$ and, in \eqref{eq:coeffa}--\eqref{eq:coeffb}, $p_*>0$ and $x_*\ge0$, with $x_*>0$ for $q=8$.

Thus \eqref{eq:master} gives $P\le p_0$ subject to \cref{prop:link}, since $r_x<R<1$. Equality forces $Z=D=H=0$ and also $\zeta=0$, since $x_*>0$ for $q=7,8$ and $\zeta$ vanishes identically for $q\ge9$.

For every $q\ge7$ put $\Delta\coloneqq p_0-P$. The bounds on the coefficients of $Z$ and $D$ give $Z+D/12000\le(1-\E[r_x^2])\Delta\le\Delta$. In particular,
\begin{equation}\label{eq:near}
                         Z\le\Delta,\qquad D\le12000\Delta .
\end{equation}

\section{The inequality in the exterior link}\label{sec:links}

In \cref{prop:link} the Tur\'an deficit $D_x$ controls the average nondegree, but a vertex of small weight can still have many nonneighbors. We first show that any counterexample can be reduced, by decreasing vertex weights, to one in which all nondegrees are small. We then use induction on the clique number for $q\ge8$ and flags in common neighborhoods for $q=7$.

\subsection{Induction on the clique number for \texorpdfstring{$q\ge8$}{q at least 8}}\label{sec:large}

We first prove the estimate needed at the end of the weight reduction. Passing to a neighborhood lowers the clique bound but also changes the total weight. To compare successive steps of the induction, we measure nondegrees against a fixed reference value $a$. Write $h\coloneqq h_*$ and set
\[
                  K\coloneqq 1.84 \quad(q=8),\qquad K\coloneqq 1.85 \quad(q\ge9).
\]
Section~S1 gives the numerical estimates for $q\ge8$.
Let $G$ be a weighted graph of clique number at most $k$, where $0\le k\le t$. We allow arbitrary total weight $M$. Write $F\coloneqq 1-G$, $b_v\coloneqq \int F(v,i)\dd i$, $X_v\coloneqq N_G(v)$ and $Y_v\coloneqq V(G)\setminus X_v$. In particular $v\in Y_v$. For a fixed $a>0$ define
\begin{align*}
 \cD_a(G,k)&\coloneqq \int F-2aM+ka^2,\qquad V_a(G)\coloneqq \int(b_v-a)^2\dd v,\\
 T(G)&\coloneqq \int G(i,j)F(z,i)F(z,j)\dd i\dd j\dd z .
\end{align*}
To see the role of $a$, note that for $k>0$,
\[
 \cD_a(G,k)=\underbrace{\left(1-\frac1k\right)M^2-\int G}_{\text{Tur\'an deficit}}
              +\frac{(M-ka)^2}{k}.
\]
The second term allows us to pass to neighborhoods without changing $a$. To record the three possible roles of a vertex $v$ in a triple counted by $T(G)$, put
\begin{equation}\label{eq:CE}
 C_v\coloneqq \int_{Y_v^2}G,\qquad E_v\coloneqq \int_{Y_v\times X_v}F,\qquad
 \mathcal H_v\coloneqq C_v+2E_v .
\end{equation}
Both $C_v$ and $E_v$ integrate to $T(G)$. They count the same triples with $v$ in the role of the isolated vertex or a specified endpoint, respectively.

The next lemma reduces the bound on $T(G)$ to an inequality in one variable. We need to check it only on the interval containing the nondegrees of the remaining vertices.

\begin{lemma}\label{lem:fixed}
Let $\lambda>0$, $0\le\beta\le1$, $\beta\le(2-\beta)u$, and put $\alpha\coloneqq 3-2\beta-(2-\beta)u$. Suppose $b_v\le b_*$ and $\mathcal H_v\le H_*$ at every vertex of positive weight, where $H_*>0$. If
\begin{equation}\label{eq:criterion}
 \lambda-2\beta a-\alpha b+
            \frac{3(\lambda+\beta b)(b-a)^2}{H_*}\ge0
             \qquad (0\le b\le b_*),
\end{equation}
then
\begin{equation}\label{eq:fixed}
                 T(G)-\beta V_a(G)\le\lambda\cD_a(G,k).
\end{equation}
\end{lemma}

\begin{proof}
We induct on $k$. The assertion is immediate for $k=0$, since the support is empty. For $k\ge1$ let $G'_v\coloneqq G[X_v]$, retaining the weights and the reference value $a$. A clique in $G'_v$ extends to a larger clique by adding $v$, so its size is at most $k-1$. Since the integrands defining $b_i,C_i,E_i$ are nonnegative, these quantities can only decrease under restriction. We may therefore apply the induction hypothesis to~each~$G'_v$.

To pass back to $G$, we compare the two sides of \eqref{eq:fixed} with their averages over the neighborhoods. For each of the three parameters $J$ in that inequality, write
\[
       \partial J\coloneqq \int\big(J(G)-J(G'_v)\big)\dd v ,
\]
where the clique bound in $\cD_a$ drops by one. All quantities without a graph argument refer to $G$. Using $\int_{Y_v^2}F=b_v^2-C_v$ we obtain
\[
 \cD_a(G,k)-\cD_a(G'_v,k-1)
          =(b_v-a)^2-C_v+2E_v,\qquad
 \partial\cD_a=V_a+T .
\]

For the other two differences, the same intersections of nonneighbor sets occur in both calculations. Write $m_{ij}$ for the mass of $Y_i\cap Y_j$ and $m_{ijz}$ for that of $Y_i\cap Y_j\cap Y_z$. With $W_0(i,j,z)\coloneqq G(i,j)F(z,i)F(z,j)$ put
\[
 S\coloneqq \int W_0m_{iz},\qquad
 O\coloneqq \int W_0m_{ij}=\int G(i,j)m_{ij}^2\dd i\dd j,\qquad
 U_0\coloneqq \int W_0m_{ijz}.
\]
A triple contributing to $T$ disappears precisely when $v\in Y_i\cup Y_j\cup Y_z$. The singleton terms in inclusion-exclusion give $\int W_0(b_i+b_j+b_z)=\int b_v(2E_v+C_v)\dd v$. The pair intersections subtract $2S+O$, and the triple intersection restores $U_0$. Hence
\begin{equation}\label{eq:dT}
             \partial T=\int b_v\mathcal H_v\dd v-2S-O+U_0 .
\end{equation}
For $V_a$ a vertex $i$ disappears when $i\in Y_v$, and otherwise its nondegree decreases by $m_{iv}$. Since $\int_{X_i}m_{iv}\dd v=E_i$, this yields
\begin{align}
 \partial V_a
 &=\int b_i(b_i-a)^2\dd i+
      \int G(i,v)\big(2(b_i-a)m_{iv}-m_{iv}^2\big)\dd i\dd v\notag\\
 &=\int b_i(b_i-a)^2\dd i+2\int(b_i-a)E_i\dd i-O .
 \label{eq:dV}
\end{align}
The term $O$ in \eqref{eq:dV} is the same as in \eqref{eq:dT}. Since $U_0\le\min\{S,O\}$ and $0\le\beta\le1$, their combination satisfies $U_0-(1-\beta)O\le\beta S$.

To bound $S$, we need the overlap of the nonneighbor sets of an endpoint and the isolated vertex. Apply \eqref{eq:graphmoment} to $G[Y_z]$ with clique bound $t$, total mass $b_z$ and degrees $d_i\coloneqq b_z-m_{iz}$. Since $\int_{Y_z}d_i\dd i=C_z$, we obtain
\begin{equation}\label{eq:S}
 S=\int\left(\int_{Y_z}d_i(b_z-d_i)\dd i\right)\dd z
                 \ge u\int b_z C_z\dd z .
\end{equation}
To compare $C_v$ and $E_v$, split the integral of $b_i$ over $Y_v$ according to whether the second vertex belongs to $Y_v$ or $X_v$. This gives $\int_{Y_v}b_i\dd i=b_v^2-C_v+E_v$, and hence $E_v-C_v=\int_{Y_v}(b_i-b_v)\dd i$. Interchanging $i$ and $v$ and averaging gives
\[
 \int b_v(C_v-E_v)\dd v
       =\frac12\int F(i,v)(b_i-b_v)^2\dd i\dd v\ge0 .
\]
In particular $\int b_v C_v\dd v\ge\frac13\int b_v \mathcal H_v\dd v$.

Subtract $\beta$ times~\eqref{eq:dV} from~\eqref{eq:dT}. Use $U_0-(1-\beta)O\le\beta S$ and then~\eqref{eq:S}. Suppressing $\dd v$, we obtain
\begin{align*}
 \partial(T-\beta V_a)
 &\le (1-\beta)\int b_v\mathcal H_v+
      \big(\beta-(2-\beta)u\big)\int b_vC_v\\
 &\hspace{20mm}{}+2\beta aT-\beta\int b_v(b_v-a)^2\\
 &\le \frac{\alpha}{3}\int b_v\mathcal H_v+
                      2\beta aT-\beta\int b_v(b_v-a)^2 .
\end{align*}
The last step uses $\beta-(2-\beta)u\le0$ and $\int b_vC_v\ge\frac13\int b_v\mathcal H_v$. Now multiply~\eqref{eq:criterion} at $b=b_v$ by $\mathcal H_v/3$ and integrate. Since $\int\mathcal H_v=3T$ and $\mathcal H_v/H_*\le1$, this gives
\[
 \frac{\alpha}{3}\int b_v\mathcal H_v+2\beta aT
 \le\lambda T+\int(\lambda+\beta b_v)(b_v-a)^2\frac{\mathcal H_v}{H_*}
 \le\lambda(T+V_a)+\beta\int b_v(b_v-a)^2 .
\]
Thus $\partial(T-\beta V_a)\le\lambda(T+V_a)=\lambda\partial\cD_a$. Adding the induction inequalities for $G'_v$, integrated over $v$, gives $M(T-\beta V_a)\le M\lambda\cD_a$. This proves the assertion when $M>0$. It is immediate when $M=0$.
\end{proof}

\begin{proof}[Proof of \cref{prop:link} for $q\ge8$]
Fix $x$ and let $G\coloneqq G_x[S_x]$. We now reduce the weights to meet the hypotheses of \cref{lem:fixed}. Keep $G$ fixed and allow each weight $w_v$ to decrease from $\mu_v$. As above, $M=\sum_v w_v$ and all integrals use the current~weights.~Put
\begin{equation}\label{eq:potential}
 d\coloneqq \int F-uM^2,\quad V\coloneqq V_{uM},\quad D_0\coloneqq L-A,\qquad
 \cL\coloneqq CT-BV-D_0d .
\end{equation}
Initially $M=a_x$, $d=D_x\le\eps$ and $b_v\le1-h_{xv}<1-\ell$ for every $v\in S_x$. Here the neighbors of $v$ in $G$ have weight at least $h_{xv}-r_x$. As we decrease weights, $b_v$ can only decrease, so the bound $b_v\le1-h_{xv}$ continues to hold with the original codegree. To prove \cref{prop:link} we must show that the initial $\cL$ is at most $-\omega\xi_x$.

To see when decreasing one weight increases $\cL$, we estimate its derivative. Fix a positive-weight vertex $v$ and denote differentiation with respect to $w_v$ by a prime. Put $b\coloneqq b_v$ and $J_v\coloneqq \int_{Y_v^2}F$. Then $d'=2(b-uM)$ and $T'=\mathcal H_v$. By~\eqref{eq:CE} and \cref{lem:turan} applied on $Y_v$ and $X_v$, respectively,
\begin{align}
 \mathcal H_v&=b^2-2J_v+uM^2+d-\int_{X_v^2}F\notag\\
    &\le (1-2u)b^2+uM^2+d-\frac{(M-b)^2}{q} .
 \label{eq:Hv}
\end{align}
Indeed $J_v\ge ub^2$ and $G[X_v]$ has clique number at most $q$. Define
\[
              f(b,d)\coloneqq (1-2u)b^2+u+d-\frac{(1-b)^2}q .
\]
For $M\le1$ we obtain
\begin{equation}\label{eq:Hcap}
 \mathcal H_v\le
 \begin{cases}
 f(Ku,d)&\text{if } b\le Ku,\\
 f(b,d)&\text{if } b\ge Ku .
 \end{cases}
\end{equation}
In fact the right side of~\eqref{eq:Hv} is increasing in $b\ge0$, with derivative $2(1-2u-1/q)b+2M/q$. First replace $b$ by $\max\{b,Ku\}$. The derivative in $M$ is then $2(\max\{b,Ku\}-uM)/q\ge0$, so we may increase $M$ to one.

The center $uM$ also varies with the weights. Using $\int (b_i-uM)\dd i=d$ and $\int_{Y_v} b_i\dd i=J_v+E_v$, we obtain
\begin{align*}
 V'&=(b-uM)^2+2\int_{Y_v}b_i\dd i-2uMb-2ud\\
   &=\mathcal H_v+3J_v+u^2M^2-4uMb-2ud .
\end{align*}
For $b\ge Ku$, $4uMb-u^2M^2$ increases on $[0,1]$ as a function of $M$. Substituting $T'=\mathcal H_v$ and $d'=2(b-uM)$ in~\eqref{eq:potential} gives
\[
 \cL'=(C-B)\mathcal H_v-B(3J_v+u^2M^2-4uMb-2ud)-2D_0(b-uM).
\]
Since $C>B>0$ and $D_0>0$, we may use~\eqref{eq:Hcap}, $J_v\ge ub^2$ and $M\le1$ to get
\begin{align}
 \cL'&\le\Phi(b,d),\label{eq:phi}\\
 \Phi(b,d)&\coloneqq (C-B)f(b,d)
           -B(3ub^2+u^2-4ub-2ud)-2D_0(b-u).\notag
\end{align}
The coefficient of $d$ is $C-B+2uB>0$. The quadratic coefficient in $b$ is $(C-B)(1-2u-1/q)-3uB>0$. Thus a bound on $\Phi$ at the two ends of an interval controls the whole interval.

\paragraph{The case $q\ge9$.} Here $\xi_x=0$. The first two inequalities in Group~III of Section~S1 give
\[
                      \Phi(Ku,\eps)<0,\qquad \Phi(1-\ell,\eps)<0 .
\]
Minimize the total weight over vectors satisfying $0\le w_v\le\mu_v$ for all $v$, $d\le\eps$, and $\cL$ at least as large as its initial value. The feasible set is nonempty and compact. If a positive-weight vertex has $b>Ku$, then $d'>0$ and $\cL'<0$ by~\eqref{eq:phi}. A small decrease of its weight preserves feasibility, a contradiction.

Thus every vertex of positive weight has $b_v\le Ku$. If $M=0$, the value of $\cL$ at the minimum is zero. Otherwise we can apply \cref{lem:fixed} with
\[
 k=t,\quad a=uM,\quad \beta=0,\quad \lambda=0.415,\qquad
 b_*=Ku,\quad H_*=f(Ku,\eps).
\]
The bound on $\mathcal H_v$ follows from~\eqref{eq:Hcap}. For $\beta=0$ we have $\alpha=3-2u$. Completing the square in~\eqref{eq:criterion} gives
\[
 \lambda-\alpha b+\frac{3\lambda}{H_*}(b-a)^2
 =\frac{3\lambda}{H_*}\left(b-a-\frac{\alpha H_*}{6\lambda}\right)^2
   +\lambda-\alpha a-\frac{\alpha^2H_*}{12\lambda}
 \ge\lambda-\alpha u-\frac{\alpha^2H_*}{12\lambda}>0 .
\]
Since $\cD_{uM}(G,t)=d$ and $C\lambda<D_0$, we obtain $CT-BV\le C\lambda d\le D_0d$. This proves $\cL\le0$ at the minimum and hence at the original weights.

\paragraph{The case $q=8$.} Here we must also account for the term $\omega\xi_x$ in \eqref{eq:link}. We do this in two steps. Removing all vertices of intermediate codegree increases $\cL$ by at least $\omega\xi_x$. We then show that $\cL$ is nonpositive on the remaining graph by reducing the weights again, this time controlling the normalized deficit.

Put $z_0\coloneqq 0.032$. By \cref{lem:cap}, removing every vertex with $\ell<h_{xv}\le h$ leaves mass at least $1-z_0$. Decrease these weights to zero one at a time. During this operation the vertex being removed satisfies
\[
              1-\ell\ge b_v\ge M-h_{xv}\ge1-z_0-h>Ku .
\]
Since $d'=2(b_v-uM)>0$, the deficit $d$ decreases. By convexity in $b$, the two endpoint bounds on $\Phi(b,\eps)$ at $1-z_0-h$ and $1-\ell$ give $\cL'\le-\omega$ throughout the removal. The total weight removed is $\xi_x$. Denoting the values before and after this operation by $\cL_{\rm in}$ and $\cL_{\rm mid}$, we get
\begin{equation}\label{eq:mid}
                     \cL_{\rm mid}\ge\cL_{\rm in}+\omega\xi_x .
\end{equation}

We now reduce the weights further to bound the nondegrees after normalization. To use the same calculation in \cref{sec:q7}, we allow a quadratic term in the deficit. Write $\cL=CT-BV-\lambda d-\kappa d^2$, taking $\lambda=D_0$ and $\kappa=0$ here. For $M>0$ a bar denotes evaluation at $\bar w\coloneqq w/M$. Since $\bar b_v\coloneqq b_v/M$, $\bar d\coloneqq d/M^2$ and $d'=2(b_v-uM)$, we have
\begin{equation}\label{eq:bard}
 \frac{\partial\bar d}{\partial w_v}=\frac2M(\bar b_v-u-\bar d).
\end{equation}
Initially $\bar d\le\eps$ by \eqref{eq:cap}. During removal $\bar b_v\ge b_v>Ku>u+\eps$, so the derivative is positive whenever $\bar d\le\eps$. Thus $\bar d$ stays at most $\eps$ as the weights decrease.

Suppose $\cL_{\rm mid}>0$. The normalized value is also positive. Indeed, $T,V$ are cubic and $d$ is quadratic in the weights, so
\[
 M^3\overline{\cL}-\cL=M^2(1-M)\bar d(\lambda-\kappa M\bar d)\ge0
\]
whenever $M\le1$, $0\le\bar d\le\eps$ and $\lambda\ge\kappa\eps\ge0$. Let $w^{\rm mid}$ be the vector left after removal and $M_0$ its total weight. Choose $\gamma>0$ with $M_0>\eps/\gamma$. Among the nonzero vectors $0\le w\le w^{\rm mid}$ satisfying
\begin{equation}\label{eq:feasible}
 \overline{\cL}\ge\overline{\cL}_{\rm mid},\qquad
 \bar d\le\eps-\gamma(M_0-M),
\end{equation}
choose one of minimum total weight. The vector $w^{\rm mid}$ is feasible. Since $\bar d\ge0$ forces $M\ge M_0-\eps/\gamma>0$, the feasible set is compact.

To test whether we can decrease a positive weight $w_v$, use homogeneity to differentiate $\overline{\cL}$. We get
\begin{equation}\label{eq:normder}
 M\frac{\partial\overline{\cL}}{\partial w_v}
 =\cL'(\bar w)-3\overline{\cL}-\lambda\bar d+\kappa\bar d^2 .
\end{equation}
At a minimum this expression must be nonnegative whenever $\partial\bar d/\partial w_v>\gamma$. Otherwise a small decrease of $w_v$ increases $\overline{\cL}$ and decreases $\bar d$ faster than its upper bound in \eqref{eq:feasible}.

For $q=8$ take $\gamma=0.136$. Then $M\ge M_0-\eps/\gamma\ge1-z_0-\eps/\gamma>(1-\ell)/0.88$, so $\bar b_v<0.88$. If $\bar b_v>Ku$ at a vertex of positive weight, then \eqref{eq:bard} gives $\partial\bar d/\partial w_v\ge2(Ku-u-\eps)>\gamma$. Yet by \eqref{eq:phi} the right side of \eqref{eq:normder} is at most
\[
 \Phi(\bar b_v,\bar d)-D_0\bar d-3\overline{\cL}<0 .
\]
Indeed, $\Phi(b,d)-D_0d$ increases with $d$ and is convex in $b$. At $d=\eps$ it is negative for both $b=Ku$ and $b=0.88$. This contradiction rules out $\bar b_v>Ku$ on the support. Discard the vertices of weight zero, normalize the remaining weights and drop the bars. We now have
\begin{equation}\label{eq:smallb}
                 M=1,\quad b_v\le Ku,\quad d\le\eps,\quad \cL>0 .
\end{equation}

To rule out~\eqref{eq:smallb} we choose the reference value $a$ according to the remaining deficit. Put $\beta=B/C$, $\alpha=3-2\beta-(2-\beta)u$. Here $\beta<(2-\beta)u$. Use a row of \cref{tab:scale} with $d\in[d_1,d_2]$. In \cref{lem:fixed} take
\[
              k=t,\quad a=su,\quad \lambda=\ell_0 u,\qquad
              b_*=Ku,\quad H_*=f(Ku,d_2).
\]
\begin{table}[htbp]\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
$d_1$ & $d_2$ & $s$ & $\ell_0$ & $x_0$\\
\midrule
$0$ & $0.017$ & $1$ & $3.64$ & $1.67$\\
$0.017$ & $0.021$ & $0.95$ & $3.562$ & $1.668$\\
$0.021$ & $0.023$ & $0.95$ & $3.573$ & $1.682$\\
$0.023$ & $\eps$ & $0.95$ & $3.578$ & $1.6892$\\
\bottomrule
\end{tabular}
\caption{Scales and points of tangency for $q=8$.}\label{tab:scale}
\end{table}

The bound on $\mathcal H_v$ follows from~\eqref{eq:Hcap}. Write $y\coloneqq b/u$. Dividing the left side of~\eqref{eq:criterion} by $u$ gives
\begin{equation}\label{eq:cubic}
    \mathcal P_*(y)\coloneqq \ell_0-2\beta s-\alpha y+\frac{3u^2(\ell_0+\beta y)(y-s)^2}{H_*}.
\end{equation}
The second derivative is $6u^2(\ell_0-2\beta s+3\beta y)/H_*$, which is positive on $[0,K]$. Table~S2 shows that the tangent to the cubic in~\eqref{eq:cubic} at $x_0$ is positive at both endpoints. Hence the cubic lies above a positive affine function throughout the interval, proving~\eqref{eq:criterion}.

Finally, put $\delta\coloneqq u-a$. As $\int(b_v-u)\dd v=d$, we have $V_a=V+2\delta d+\delta^2$ and $\cD_a(G,t)=d+t\delta^2$. By~\cref{lem:fixed},
\begin{equation}\label{eq:conversion}
           T-\beta V\le \ell_0 u(d+t\delta^2)+\beta(2\delta d+\delta^2)
                         \le \frac{D_0}C d .
\end{equation}
For the second inequality, subtract the middle expression from the right side. The difference is
\[
     \left(\frac{D_0}{C}-\ell_0 u-2\beta\delta\right)d-(\ell_0 ut+\beta)\delta^2 .
\]
Its slope is positive and its value at $d_1$ is nonnegative by the last two columns of Table~S2. As $\beta=B/C$, multiplying~\eqref{eq:conversion} by $C$ gives $\cL\le0$, contradicting~\eqref{eq:smallb}. Therefore $\cL_{\rm mid}\le0$ and~\eqref{eq:mid} gives $\cL_{\rm in}\le-\omega\xi_x$. This proves \cref{prop:link} for $q=8$.
\end{proof}

\subsection{Flags in common neighborhoods for \texorpdfstring{$q=7$}{q = 7}}\label{sec:q7}

The proof for $q=7$ requires particular care when the deficit $D_x$ is small. Any fixed additive error in the bound on $CT_x-BV_x$ could then exceed the entire allowance in \eqref{eq:link}. We compare the flag calculation with its value on the balanced complete eight-partite graph. The constant terms cancel, and we will show that the remaining error is proportional to the deficit.

Fix $x$ and consider the exterior link $G=G_x[S_x]$. We first remove the vertices with $\ell<h_{xv}\le h_*$ to account for the term $\omega\xi_x$ in \eqref{eq:link}. We then reduce the weights until every vertex of positive weight has nondegree at most $0.28$ after normalization. The flag calculation applies to this smaller graph.

We use the constants in \cref{tab:parameters}, \eqref{eq:notation} and \eqref{eq:ABC}. In particular,
\[
 u=\frac18,\enspace c=\frac78,\enspace \eps=\frac7{232}+10^{-7},\enspace R=0.0278,\enspace
 h_*=0.5,\quad Z_0=0.043,\quad L=0.5086,\quad \omega=0.104 .
\]
Allow each weight $w_i$ to decrease from its initial value $\mu_i$. Keep $h_{xv}$ fixed at its original value, but use the current weights for all integrals on $G$. Put $M\coloneqq \sum_i w_i$, $F\coloneqq 1-G$ and $b_i\coloneqq \int F(i,j)\dd j$. Write
\[
 d\coloneqq \int F-uM^2,\qquad
 V\coloneqq \int(b_i-uM)^2\dd i,\qquad
 T\coloneqq \int G(i,j)F(v,i)F(v,j)\dd i\dd j\dd v .
\]
At the initial weights, \eqref{eq:decomp}, \eqref{eq:T} and \eqref{eq:V} give $(d,T,V)=(D_x,T_x,V_x)$. By \eqref{eq:cap}, $0\le D_x\le\eps M^2\le\eps$.~Set
\[
 \mathcal L\coloneqq CT-BV-\lambda d-\kappa d^2,\qquad
 \lambda\coloneqq 0.32,\quad \kappa\coloneqq 0.33 .
\]
It suffices to show that $\mathcal L_{\rm in}+\omega\xi_x\le0$ at the initial weights. Indeed, this gives
\[
 CT_x-BV_x+\omega\xi_x
 \le(\lambda+\kappa D_x)D_x\le(\lambda+\kappa\eps)D_x\le(L-A)D_x .
\]
The advantage of keeping the quadratic term is that the coefficient of $d'$ in the derivative is now $-(\lambda+2\kappa d)$, which depends on the current deficit.

We can reuse the derivative estimate \eqref{eq:phi}. At the current weights put $D_0\coloneqq \lambda+2\kappa d$ and hold $D_0$ fixed when differentiating $CT-BV-D_0d$. Its derivative with respect to $w_v$ is then exactly $\mathcal L'$. Here $D_0>0$ since $d\ge0$ by \cref{lem:turan}. For $b=b_v\ge0.28>u$, the right side of \eqref{eq:Hv} increases with $M\le1$, giving $T'\le f(b,d)=(1-2u)b^2+u+d-(1-b)^2/7$. Since $C>B>0$, the same substitution as in \eqref{eq:phi} gives $\mathcal L'\le-S(b,d)$, where
\begin{equation}\label{q7:S}
 S(b,d)\coloneqq 2(\lambda+2\kappa d)(b-u)-(C-B)f(b,d)
                    +B(3ub^2+u^2-4ub-2ud).
\end{equation}

We now reduce the weights of the vertices with $\ell<h_{xv}\le h_*$ to zero, one at a time. By \eqref{q7:mass}, the vertices left after these removals have total weight $M_0\ge1-Z_0$. In particular, $M\ge1-Z_0$ throughout. The current degree and nonneighbor mass of $v$ are at most $h_{xv}$ and $1-h_{xv}$, respectively. Thus during~its~removal
\[
 0.457=1-Z_0-h_*\le M-h_{xv}\le b_v\le1-h_{xv}\le0.68 .
\]
In particular $d'=2(b_v-uM)>0$, so decreasing the weights keeps $0\le d\le\eps$. Also $h_*-h_{xv}\le\min\{0.18,b_v-0.457\}$.

By \eqref{q7:S}, $S$ is affine in $d$ and concave in $b$, since the coefficient of $b^2$ is $-(C-B)(1-2u-1/7)+3Bu<0$. The two expressions in $\min\{0.18,b-0.457\}$ agree at $b=0.637$. Hence on each of the intervals $[0.457,0.637]$ and $[0.637,0.68]$ it suffices to check the endpoints for $d=0,\eps$.

\Needspace{7\baselineskip}
At these endpoints the values of $\lfloor10^6(S(b,d)-\omega\min\{0.18,b-0.457\})\rfloor$ are as follows.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$d$ & $b=0.457$ & $b=0.637$ & $b=0.68$\\
\midrule
$0$ & $26\,459$ & $4\,817$ & $858$\\
$\varepsilon$ & $17\,976$ & $3\,503$ & $1\,257$\\
\bottomrule
\end{tabular}
\end{center}
Thus $\mathcal L'\le-\omega(h_*-h_{xv})$. Reducing $w_v$ from $\mu_v$ to zero increases $\mathcal L$ by at least $\omega\mu_v(h_*-h_{xv})$. Summing these gains gives
\begin{equation}\label{q7:mid}
 \mathcal L_{\rm mid}\ge\mathcal L_{\rm in}
       +\omega\sum_{\ell<h_{xv}\le h_*}\mu_v(h_*-h_{xv})
       =\mathcal L_{\rm in}+\omega\xi_x .
\end{equation}

As in \cref{sec:large}, a bar denotes evaluation at $w/M$. Initially $\bar d\le\eps$ by \eqref{eq:cap}. During removal $\bar b_v\ge0.457>u+\eps$, so \eqref{eq:bard} keeps $\bar d\le\eps$. Since $\lambda>\kappa\eps$, we again have $M^3\overline{\cL}\ge\cL$ after removal.

The next lemma handles probability weights with all nondegrees at most $0.28$. We first use it to finish the reduction and then prove it by counting flags.

\begin{lemma}\label{q7:flaglemma}
Let $G$ be a finite $K_9$-free graph with probability weights, and define $d,T,V$ as above with $M=1$. If $d\le0.030173$ and $b_v\le0.28$ for each vertex $v$ of positive weight, then
\begin{equation}\label{q7:flag}
 CT-BV\le0.319\,d .
\end{equation}
\end{lemma}

\begin{proof}[Proof of \cref{prop:link} for $q=7$ assuming \cref{q7:flaglemma}]
Suppose $\cL_{\rm mid}>0$. Minimize the total weight subject to \eqref{eq:feasible} and $0\le w\le w^{\rm mid}$ as in \cref{sec:large}, now taking $\gamma=0.24$. The same compactness argument applies since
\[
 M\ge M_0-\frac{\eps}{\gamma}\ge1-Z_0-\frac{\eps}{\gamma}>\frac{0.5}{0.61} .
\]
Every vertex $v$ of positive weight has $h_{xv}>h_*$, so $b_v\le1-h_{xv}<0.5$ and $\bar b_v<0.61$.

Suppose $\bar b_v>0.28$ for some such $v$. By \eqref{eq:bard}, $\partial\bar d/\partial w_v\ge2(0.28-u-\eps)>\gamma$. The minimality condition following \eqref{eq:normder} and the derivative estimate \eqref{q7:S} at $\bar w$ give
\[
 0\le M\frac{\partial\overline{\cL}}{\partial w_v}
 \le -S(\bar b_v,\bar d)-3\overline{\cL}-\lambda\bar d+\kappa\bar d^2 .
\]
\Needspace{7\baselineskip}
The function $S(b,d)+\lambda d-\kappa d^2$ is concave in each variable. It is positive on $[0.28,0.61]\times[0,\eps]$, as the following floors of $10^6$ times its corner values show.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
$d$ & $b=0.28$ & $b=0.61$\\
\midrule
$0$ & $7\,847$ & $25\,380$\\
$\varepsilon$ & $1\,669$ & $32\,345$\\
\bottomrule
\end{tabular}
\end{center}
Since $\overline{\cL}>0$, this makes the upper bound on the derivative strictly negative, a contradiction.

We have proved $\bar b_v\le0.28$ on the support. Since $\bar d\le\eps<0.030173$, \cref{q7:flaglemma} now gives
\[
 0<\overline{\mathcal L}
   = C\bar T-B\bar V-\lambda\bar d-\kappa\bar d^2
   \le(0.319-\lambda)\bar d-\kappa\bar d^2\le0 .
\]
This contradiction proves $\mathcal L_{\rm mid}\le0$. By \eqref{q7:mid}, $\mathcal L_{\rm in}+\omega\xi_x\le0$, as required.
\end{proof}

\begin{proof}[Proof of \cref{q7:flaglemma}]
We need an error bound proportional to $d$. For a labeled graph $\zeta$ on $s$ positions let $t_\zeta$ be its induced probability under independent sampling from $w$, and let $t_\zeta^*$ be the corresponding probability in the balanced complete eight-partite graph. We first show that
\begin{equation}\label{q7:error}
 |t_{\zeta}-t_{\zeta}^*|\le11\binom{s}{2}d .
\end{equation}

By \cref{lem:turan}, changing pairs of total ordered mass at most $3d$ gives a complete eight-partite graph with part masses $w^*+h$, where $w^*\coloneqq (1/8,\ldots,1/8)$ and $\|h\|_2^2\le d$. A union bound over the $\binom{s}{2}$ pairs changes the pattern probability by at most $3\binom{s}{2}d$. Let $p(\tau)$ be the pattern probability at part masses $w^*+\tau h$, $0\le\tau\le1$. It is a polynomial, with $p'(0)=0$ by symmetry of the eight parts and $\sum_i h_i=0$. In $p''(\tau)$ each ordered pair of distinct positions uses the signed weights $h$ there and probability weights elsewhere. Hence
\[
 |p''(\tau)|\le s(s-1)\|h\|_1^2\le8s(s-1)d,\qquad
 |p(1)-p(0)|\le\frac12\max_{\tau\in[0,1]}|p''(\tau)|\le8\binom{s}{2}d .
\]
Adding the cost of changing the graph to the cost of balancing its parts gives $(3+8)\binom{s}{2}d$, as~claimed~in~\eqref{q7:error}.

Now fix a clique and take flags in its common neighborhood $U$, including the requirement of membership in $U$ in each flag probability. Multiply the conditional squares of \cref{sec:words} by $1$, $1-w(U)$, $0.28-\int_U F(v,y)\dd w(y)$ at a root $v$, or $0.155173-\int F$. These factors are nonnegative by the hypotheses, since $\int F=1/8+d$.

With $\lambda_*\coloneqq632837697721/(2\cdot10^{12})$, the certificate in Section~S2 gives a sum $\mathcal P$ of these nonnegative terms such that
\begin{equation}\label{q7:residual}
 \lambda_*d+BV-CT-\mathcal P=\sum_\zeta c_\zeta t_\zeta,\quad
 \sum_\zeta c_\zeta t_\zeta^*=0,\quad
 11\sum_\zeta\binom{|\zeta|}{2}|c_\zeta|<10^{-5}.
\end{equation}
Here $|\zeta|$ counts all positions, including the clique. The program \field{verify\_q7.py} checks the expansion and both scalar comparisons. For the middle identity, $t_\zeta^*$ is the fraction of assignments of the positions to eight parts giving $\zeta$. Subtracting this identity in \eqref{q7:residual} and using \eqref{q7:error} gives
\[
 CT-BV\le\lambda_* d-\sum_\zeta c_\zeta(t_\zeta-t_\zeta^*)\le(\lambda_*+10^{-5})d\le0.319d .
\]
This proves \eqref{q7:flag}.
\end{proof}

\section{Codegree partitions for \texorpdfstring{$q=4,5,6$}{q = 4, 5, 6}}\label{sec:q45}

For $q\ge7$ we used a four-vertex count to control failures of transitivity. For $q=4,5,6$ we construct a partition directly. Choose a center, take all vertices of small codegree with the center as one class and repeat on the remaining vertices. The choice of centers lets us control both the pairs of small codegree that we separate and the pairs of large codegree that we keep together.

A flag inequality then bounds the deviations of the class weights from $1/m$ and the weight of edges meeting exactly two classes. When the density is close to $p_0$, rounding gives $m$ representatives that induce the noncollinear triples of a plane.

Fix $q\in\{4,5,6\}$. We use \eqref{eq:parameters} and write $p=p_0$, so
\[
 m=q^2+q+1,\qquad c=\frac{q}{q+1},\qquad
 p=\frac{q^2}{m+1},\qquad \rho=\frac{c-p}{c+p}=\frac1m,\qquad
 h_0\coloneqq \frac{q^2}{m}.
\]
When a plane exists, the first classes in the balanced construction have weight $\rho$ and pairs in distinct classes have codegree $h_0$.

\subsection{Choosing the centers}\label{sec:centers}

Let $H$ be a $\JJ$-free $3$-graph with at least one edge, and let $P$ be the maximum in \eqref{eq:ratio}. For $q=4,5$ assume $P\ge p-1/(10^7m^4)$, as will be needed for \cref{thm:induced}. For $q=6$ assume $P\ge p-10^{-6}$. Put
\[
 s\coloneqq \min\{P,p\},\qquad \Delta\coloneqq p-s,\qquad \theta\coloneqq \frac sP .
\]
Thus $0\le\Delta\le10^{-6}$, with $\Delta=0$ whenever $P\ge p$. Let $\mu$ attain $P$ and write $\Omega$ for its positive support. We integrate with respect to $\mu$ unless otherwise specified. Multiplying the kernel in \eqref{eq:opt} by $\theta$ gives
\[
 U(x,y,z)\coloneqq \theta\one_{\{\{x,y,z\}\in H\}}+s\one_{\{x=y=z\}} .
\]
By \eqref{eq:opt}, for every nonnegative vector $\nu$,
\begin{equation}\label{q45:optimal}
 \int U\,\dd\nu^{\otimes3}\le s\Big(\sum_x\nu_x\Big)^3,
\end{equation}
with equality at $\mu$. Put $h_{xy}\coloneqq \int U(x,y,z)\dd z$. By \cref{lem:weights},
\begin{equation}\label{q45:sphere}
 \int h_{xy}\dd y=s,\qquad s\one\one^{\mathsf T}-(h_{xy})_{x,y\in\Omega}\succeq0 .
\end{equation}
The same lemma gives $\mu_x\le(c-P)/(c+P)\le(c-s)/(c+s)$.

For the codegree threshold $\tau$ and the other constants in the choice of centers, set
\[
 \tau\coloneqq \frac{61}{200},\quad \ell\coloneqq \frac2{25},\quad b\coloneqq \frac{73}{200},
 \quad\lambda\coloneqq \frac3{20},\qquad
 R\coloneqq \begin{cases}0.079 & q=4,\\0.052 & q=5,\\0.037 & q=6.\end{cases}
\]
Write $f(u)\coloneqq(u-\ell)(h_0-u)^2$. The function $f$ vanishes at the codegree $h_0$ of a pair in distinct classes of the plane construction. It is negative below $\ell$, so the next inequality also penalizes separating pairs of very small codegree.

\begin{lemma}\label{q45:group}
There is a partition of $\Omega$ into classes of mass less than $R$ such that, writing $x\sim y$ for membership in the same class,
\begin{equation}\label{q45:groupineq}
 \int_{x\not\sim y} f(h_{xy})\dd x\dd y
 \ \ge\ \lambda\int_{x\sim y}(h_{xy}-b)_+\dd x\dd y .
\end{equation}
\end{lemma}

\begin{proof}
Start with $S=\Omega$. At each step choose a center $z\in S$ and remove the class $C_z\coloneqq \{x\in S\colon h_{zx}\le \tau\}$. It contains $z$ since $h_{zz}=s\mu_z\le s(c-s)/(c+s)<\tau$. Write $r\coloneqq \mu(C_z)$. In the link at $z$, \cref{lem:turan} applies on $\Omega\setminus C_z$. Counting pairs with an entry in $C_z$ by that entry, \eqref{q45:sphere} gives
\[
 s\le c(1-r)^2+2\int_{C_z}h_{zx}\dd x\le c(1-r)^2+2\tau r .
\]
The last quadratic is convex, and its values $c(1-R)^2+2\tau R$ and $2\tau$ at the ends of $[R,1]$ are both less than $p-10^{-6}$ for each of the three orders. Hence $r<R$.

The size bound holds for every choice of $z$. To obtain \eqref{q45:groupineq}, we choose $z$ so that the contribution of the pairs decided at this step is nonnegative, that is,
\[
 A_z\coloneqq \int_{C_z\times(S\setminus C_z)}f(h_{xy})\dd x\dd y
      -\frac{\lambda}{2}\int_{C_z^2}(h_{xy}-b)_+\dd x\dd y\ge0 .
\]
We average over $z\in S$ by symmetrizing the integrand of $\int_S A_z\dd z$ over the six permutations of $z,x,y$. Call a pair \emph{short} if its codegree is at most $\tau$. List the three codegrees as $a,d,w$, with short pairs first. The six contributions sum to the following values.
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
Number of short pairs & Short values & Sum of contributions\\
\midrule
0 & none & $0$\\
1 & $a$ & $f(d)+f(w)$\\
2 & $a,d$ & $f(a)+f(d)-\lambda(w-b)_+$\\
3 & $a,d,w$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
With one short pair, $d,w>\tau>\ell$, so both terms are nonnegative. With three short pairs the loss is zero because $\tau<b$. With two short pairs, their common endpoint puts both other vertices in its class. The two orders of these vertices each contribute $-\lambda(w-b)_+/2$. Each other choice of center separates one short pair, giving $f(a)$ or $f(d)$.

Suppose now that exactly two pairs are short. The vertices are distinct, since coincident vertices form a short pair and have equal codegrees with the third. Put $a\coloneqq h_{zx}$, $d\coloneqq h_{zy}$ and $w\coloneqq h_{xy}>\tau$. Apply \eqref{q45:sphere} to $\alpha\delta_x+\beta\delta_y-\gamma\delta_z$. Discarding the nonnegative diagonal terms of the codegree form and using $s\le~p$,~we~obtain
\begin{equation}\label{eq:tripleform}
 p(\alpha+\beta-\gamma)^2-2\alpha\beta w+2\gamma(\alpha a+\beta d)\ge0
 \qquad(\alpha,\beta,\gamma\ge0).
\end{equation}
The minimum over $\gamma$ occurs at $\alpha(1-a/p)+\beta(1-d/p)\ge0$. Thus
\[
 \frac{a(2p-a)}p\alpha^2+\frac{d(2p-d)}p\beta^2
       +2\alpha\beta\left(a+d-\frac{ad}p-w\right)\ge0.
\]
Dividing by $2\alpha\beta$ and taking the infimum over $\alpha/\beta>0$ gives
\[
 w\le W(a,d)\coloneqq a+d-\frac{ad}{p}+\frac{\sqrt{a(2p-a)d(2p-d)}}p .
\]
Both $a+d-ad/p$ and the square root are nondecreasing in each variable on $[0,\tau]^2$, since $\tau<p$. Consequently $w>\tau$ implies $W(a,d)>\tau$, and the row with two short pairs will be nonnegative if
\begin{equation}\label{q45:boxes}
 W(a,d)>\tau\quad\Longrightarrow\quad
 f(a)+f(d)\ge\lambda(W(a,d)-b)_+ \qquad(0\le a,d\le \tau).
\end{equation}

For \eqref{q45:boxes} we subdivide $[0,\tau]^2$ into closed squares. On each square $W$ is largest at the upper right corner, and each of $f(a),f(d)$ is smallest at an endpoint of its interval, since $f'(u)=(h_0-u)(h_0+2\ell-3u)$ and $\tau<h_0$. These bounds settle every square after at most eleven bisections of each side. Section~S3.1 gives the rational comparisons.

All rows of the table are therefore nonnegative. By symmetry, $\int_S A_z\dd z\ge0$, so we may choose $z\in S$ with $A_z\ge0$, remove $C_z$ and repeat. Each pair in distinct classes contributes when the first of its two classes is removed. The factor $2$ in $2\sum_z A_z$ restores both orders of such pairs and cancels the factor $1/2$ on pairs within classes. Hence this sum over the chosen centers is the left side of \eqref{q45:groupineq} minus its right side.
\end{proof}

\subsection{The partition inequality}\label{sec:partition}

We first check that the codegree inequality for the partition from \cref{q45:group} survives deletion of the triples inside classes. The degree estimates that follow will also apply to the coloring at order three.

Write $C(x)$ for the class of $x$, $r_x\coloneqq\mu(C(x))$, $I_{xy}\coloneqq\one_{\{x\sim y\}}$ and $S_{xy}\coloneqq 1-I_{xy}$. After deletion the kernel $G$, its codegrees $\widehat h_{xy}$, degrees $d_x$ and density $e$ are given by
\[
 G(x,y,z)\coloneqq U(x,y,z)(1-I_{xy}I_{xz}),\quad
 \widehat h_{xy}\coloneqq \int G(x,y,z)\dd z,\quad
 d_x\coloneqq \int\widehat h_{xy}\dd y,\quad e\coloneqq \E_x[d_x] .
\]
The kernel $G$ vanishes on repeated vertices and its positive support lies in $H$. Since $\widehat h_{xy}=h_{xy}$ for $x\not\sim y$ and $\widehat h_{xy}\le h_{xy}$ for $x\sim y$, \eqref{q45:groupineq} gives
\begin{equation}\label{q45:soft}
 r_x\le R,\qquad
 \int S_{xy} f(\widehat h_{xy})\dd x\dd y
 \ \ge\ \lambda\int I_{xy}(\widehat h_{xy}-b)_+\dd x\dd y .
\end{equation}

For the estimates through \eqref{q45:variance}, let $3\le q\le6$ and assume only the class size bound $r_x\le R<1$ on the partition. As before, $U$ is a symmetric $[0,1]$-valued kernel satisfying \eqref{q45:optimal} with constant degree $s=p-\Delta$, where $\Delta\ge0$. Except when $x=y=z$, it is $\theta$ times the edge indicator of a $\JJ$-free $3$-graph, with $0<\theta\le1$.

In an ordered edge meeting two classes, the vertex alone in its class is equally likely to occupy any of the three positions. We use $P_{\rm col}$ for the weight with this vertex in the last position, so the total weight of these edges is $3P_{\rm col}$. We also keep track of the exterior link deficit $D$ and the mean squared deviation $Z$ of the class weights. More precisely, put
\begin{align*}
 P_x&\coloneqq \int I_{xy}S_{xz}G(x,y,z)\dd y\dd z,&
 P_{\rm col}&\coloneqq \E_x[P_x],\\
 D_x&\coloneqq c(1-r_x)^2-\int S_{xy}S_{xz}G(x,y,z)\dd y\dd z,&
 D&\coloneqq \E_x[D_x],\qquad Z\coloneqq \E_x\big[(r_x-\rho)^2\big] .
\end{align*}
Outside $C(x)$ the link at $x$ has clique number at most $q+1$ and all its positive entries equal $\theta$.~By~\cref{lem:turan},
\begin{equation}\label{q45:linkdef}
 D_x\ge c(1-r_x)^2-\theta c(1-r_x)^2=(1-\theta)c(1-r_x)^2 .
\end{equation}
For a class $C$ of weight $r>0$ let $\sigma\coloneqq \mu|_C/r$ and $u_x\coloneqq U(x,\sigma,\sigma)$. Put $\Delta_C\coloneqq p-\E_\sigma[u_x]$ and $L_C\coloneqq r^2\Delta_C$. By \eqref{q45:optimal}, $\Delta_C\ge\Delta$. The weight removed from $C$ is $r^3(p-\Delta_C)$. Summing over classes gives $s-e$, so with $r_C\coloneqq \mu(C)$ we have
\begin{equation}\label{q45:excess}
 O\coloneqq e+p\E_x[r_x^2]-p,\qquad O+\Delta=\sum_C r_C L_C\ge0 .
\end{equation}
Use bars for conditional means over $x\in C$. Splitting the degree $s$ according to the classes of the other two vertices gives $p-\Delta=c(1-r)^2-\overline D_C+2\overline P_C+pr^2-L_C$ on average over $C$. Since $c(1-r)^2+pr^2-p=(c+p)(1-r)(\rho-r)$, we obtain
\[
 \overline D_C+L_C=(c+p)(1-r)(\rho-r)+\Delta+2\overline P_C .
\]
In particular $r(r-\rho)\le r(\Delta+2\overline P_C)/((1-r)(c+p))$. Averaging with weights $r_C$ yields
\begin{equation}\label{q45:balance}
 B\coloneqq \rho\E_x[r_x]-\E_x[r_x^2]+\beta P_{\rm col}\ge-\frac{\beta \Delta}{2},
 \qquad \beta\coloneqq \frac{2R}{(1-R)(c+p)}.
\end{equation}

At orders three and four we also need to control the degrees after deletion. The reference degree in the plane construction is $e_0\coloneqq p(1-\rho^2)=(1-\rho)h_0$. Set
\[
 V\coloneqq \E_x\big[(d_x-e_0)^2\big],\qquad
 \alpha\coloneqq p^2(R+\rho)^2,\qquad
 \eta\coloneqq 2p\rho^2+\left(\frac85-p\right)R^2 .
\]
For $q=3,4$ we claim that
\begin{equation}\label{q45:variance}
 V\le\alpha Z+\eta(O+\Delta)+2\Delta .
\end{equation}
Fix a class $C$ of weight $r>0$. By \eqref{q45:optimal} and \eqref{eq:degreeloss}, $\E_\sigma[(p-u_x)^2]\le\tfrac85\Delta_C$. After deletion, $d_x+\Delta=p-r^2u_x$. Subtracting $e_0$, squaring and averaging gives
\begin{align*}
 \E_\sigma\big[(d_x+\Delta-e_0)^2\big]
 &=p^2(\rho^2-r^2)^2+2p(\rho^2-r^2)r^2\Delta_C
                 +r^4\E_\sigma\big[(p-u_x)^2\big]\\
 &\le\alpha(r-\rho)^2+
        \left[2p\rho^2+\left(\frac85-2p\right)r^2\right]r^2\Delta_C .
\end{align*}
The bracket is at most $\eta$. Averaging over classes gives $\E[(d_x+\Delta-e_0)^2]\le\alpha Z+\eta(O+\Delta)$ by \eqref{q45:excess}. Since $d_x,d_x+\Delta,e_0\in[0,1]$, removing $\Delta$ changes the square by at most $2\Delta$.

We now return to $q=4,5,6$ and use the second inequality in \eqref{q45:soft}. To distinguish pairs within a class from pairs in different classes, we mark the vertices in each link that belong to the class of its root. We retain the term $B$ from \eqref{q45:balance} since it may be negative when $P<p$.

\begin{lemma}\label{q45:cert}
Let $G$ be a symmetric $[0,1]$-valued kernel on triples of a finite probability space partitioned into classes. Suppose $G$ vanishes on triples within one class and on triples with repeated vertices. Suppose every link of its positive support has clique number at most $q+1$. With the notation above, assume~\eqref{q45:soft}.~Then
\begin{equation}\label{q45:result}
 O-\kappa V+\kappa\alpha Z+\delta(D+Z+P_{\rm col})+\gamma B\le0 ,
\end{equation}
where $\gamma\ge0$ is the ratio of \field{variance} to \field{scale} in the certificate for $q$, with $\gamma<0.052$ for $q=6$. The table gives $\kappa$ and $\delta$ for each $q$.
\begin{center}
\begin{tabular}{@{}ccr@{}}
\toprule
$q$ & $\kappa$ & $10^{14}\delta$\\
\midrule
$4$ & $12$ & $53\,839\,835\,258$\\
$5$ & $0$ & $392\,395\,742\,928$\\
$6$ & $0$ & $2\,365\,341\,834\,841$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
Sample from $G$ as in \cref{sec:words}, recording the class relation as well as the edge trials. In a link at $x$ mark $y$ by $I_{xy}$. For example, $P_{\rm col}$ is the probability of an edge $xyz$ with $y$ marked and $z$ unmarked. Requiring $j$ fresh positions to complete $xy$ gives the conditional probability $\widehat h_{xy}^{\,j}$, so we can expand the cubic $f(\widehat h_{xy})$ in these events.

The positive part in \eqref{q45:soft} requires some care. Split $I_{xy}=1$ into disjoint events $J_j$ according to the marks and adjacencies of $y$ and two further positions in the link of $x$. For $u\ge0$ and $0\le z_j\le\lambda u$ we have
\[
 u\E[S_{xy} f(\widehat h_{xy})]+\sum_j z_j\E[\one_{J_j}(b-\widehat h_{xy})]
 \ge u\E[S_{xy}f(\widehat h_{xy})-\lambda I_{xy}(\widehat h_{xy}-b)_+]\ge0 .
\]
Only the sum over the events $J_j$, together with the term for pairs in distinct classes, is used as a nonnegative quantity.

The certificates express the negative of the left side of \eqref{q45:result} as a nonnegative combination of this inequality, the bounds $r_x\le R$, conditional squares, clique inequalities and event probabilities. The expansion uses transitivity and the absence of internal edges. Section~S3.2 gives the identities and verifies the coefficients for marked links and for samples of four and six positions.
\end{proof}

Put $L\coloneqq O+\Delta=\sum_C r_C L_C\ge0$. Combining \eqref{q45:balance} with \cref{q45:cert}, using \eqref{q45:variance} when $q=4$, gives
\begin{equation}\label{q6:defects}
 (1-\kappa\eta)L+\delta(D+Z+P_{\rm col})
 \le \left(1+2\kappa+\frac{\gamma\beta}2\right)\Delta .
\end{equation}
Here $\kappa\eta$ is taken to be zero when $\kappa=0$. For $q=4,5$ we have $1-\kappa\eta>\delta>1/2000$ and $\gamma<0.01$ by Section~S3.2. If $P\ge p$, then $\Delta=0$, so $L=D=Z=P_{\rm col}=0$. By \eqref{q45:linkdef} we have $\theta=1$, whence $P=p$. Moreover, every class has weight $\rho$ and no edge meets exactly two classes.

\subsection{Rounding the class weights and the bound for \texorpdfstring{$J_8$}{J8}}\label{q6:round}

It remains to pass from approximate class weights to an exact copy of $B(\mathcal P)$. By \eqref{eq:representatives}, it suffices to choose $m$ representatives whose expected number of edges exceeds $M_q-1$. We first round the class weights to multiples of $\rho$. The degree identity in \eqref{q45:sphere} cancels the linear term in the change of density, keeping the loss below the contribution of one edge.

Write $\eps\coloneqq10^{-6}$. For $q=4,5$, \eqref{q6:defects} gives $L+D+Z+P_{\rm col}\le52000\Delta<4\cdot10^{-8}$, since $\beta<1$ and $\Delta\le1/(10^7m^4)$. For $q=6$ we have $\kappa=0$, $\beta/2<0.023$ and $\gamma<0.052$, so the sum is at most $(1+\gamma\beta/2)\Delta/\delta\le43\eps$. Thus the class degree identity preceding \eqref{q45:balance} gives in all three cases
\[
 \sum_C r_C|r_C-\rho|
 \le\frac{D+L+\Delta+2P_{\rm col}}{(c+p)(1-R)}<54\eps .
\]
Indeed, the numerator is at most $87\eps$ at order six and less than $\eps$ at orders four and five.

Round $r_C$ to the nearer value $a_C\in\{0,\rho\}$, breaking ties arbitrarily, and put $\tau_1\coloneqq\sum_C|r_C-a_C|$.
Of the two factors in $r_C|r_C-\rho|$, the smaller is $|r_C-a_C|$ and the larger is at least $\rho/2$. Since $\rho\ge1/43$,
\[
 \left|1-\sum_C a_C\right|\le\tau_1<\frac{108\eps}{\rho}<0.0047<\rho .
\]
As $\sum_C a_C$ is a multiple of $\rho$, it equals one. Thus exactly $m$ classes retain positive weight. The signed changes sum to zero, so $|r_C-a_C|\le\tau_1/2<0.00235$ for every $C$. The larger factor is now at least $\rho-0.00235$, giving $\tau_1<54\eps/(\rho-0.00235)<0.0026$. We also have
\[
 \E[r_x]-\rho=\sum_C(r_C^2-a_C^2)
 =-2\rho\sum_{a_C=0}r_C+\sum_C(r_C-a_C)^2\le\frac{\tau_1^2}2 .
\]
Average the class degree identity once more and use $(c+p)(1-\rho)=2p$ to get
\[
 2P_{\rm col}=D+L-\Delta+(c+p)\big[(1-\rho)(\E[r_x]-\rho)-Z\big]
 \le D+L+p\tau_1^2 .
\]
Adding $P_{\rm col}$ and using $L+D+Z+P_{\rm col}\le43\eps$ yields $3P_{\rm col}\le43\eps+p\tau_1^2<49\eps$.

Give each class weight $a_C$, keeping its conditional distribution. Write $\nu$ for the new probability measure and $\sigma\coloneqq \nu-\mu$, so $\|\sigma\|_1=\tau_1$. Viewing $U$ as a trilinear form, we have $U(\sigma,\mu,\mu)=s\sigma(\Omega)=0$ by \eqref{q45:sphere}. The signed measures $\sigma^{\otimes2}\otimes\mu$ and $\sigma^{\otimes3}$ have total weight zero, so their negative parts have weights $\tau_1^2/2$ and $\tau_1^3/2$. As $0\le U\le1$,
\[
 U(\nu,\nu,\nu)=s+3U(\sigma,\sigma,\mu)+U(\sigma,\sigma,\sigma)
 \ge p-\eps-\frac{3\tau_1^2+\tau_1^3}2 .
\]
Under $\nu$, triples within one class contribute at most $mp\rho^3=p\rho^2$ by \eqref{q45:optimal}. On each surviving class the ratio of the new weight to the old one is at most $\rho/(\rho-\tau_1/2)$. Thus triples meeting exactly two classes contribute at most
\[
 3P_{\rm col}\left(\frac{2\rho}{2\rho-\tau_1}\right)^3<1.19\cdot49\eps .
\]
Choose the representatives independently according to the conditional laws and let $F$ be the $3$-graph they induce in $H$. Each ordered choice of three distinct surviving classes has weight $\rho^3$ under $\nu^{\otimes3}$. The contribution of such triples is therefore $6\theta\rho^3\E[|F|]$. Since $\theta\le1$,
\[
 6\rho^3\E[|F|]\ge p(1-\rho^2)-\eps-\frac{3\tau_1^2+\tau_1^3}2-1.19\cdot49\eps
 >p(1-\rho^2)-70\eps .
\]
Now $p(1-\rho^2)=6\rho^3M_q$ and $70\eps<6/43^3\le6\rho^3$. Thus $\E[|F|]>M_q-1$. By \eqref{eq:representatives} some choice attains $M_q$ and induces $B(\mathcal P)$ for a plane of order $q$.

For $q=6$ this contradicts the Bruck--Ryser theorem~\cite{br}, since $6\equiv2\pmod4$ and $6$ is not a sum of two squares. Hence $P<9/11-10^{-6}$.

\section{A partition into thirteen classes for \texorpdfstring{$q=3$}{q = 3}}\label{sec:q3}

At order three we need a different way to find the classes. In $\mathrm{PG}(2,3)$ the six lines determined by four points in general position distinguish all thirteen points. We use the six corresponding edge tests to give most vertices a preliminary color. The links on these preliminary classes then determine a final color for every vertex.

Here $p=p_0=9/14$, $\rho=1/13$ and $c=3/4$. Let $Q$ be the point set of $\mathrm{PG}(2,3)$. We call three distinct noncollinear points a \emph{template triple} and write $B(i,j,k)$ for the indicator of this event. Each pair has nine completions, so there are $\binom{13}{2}\cdot 9/3=234$ template triples. The link of a point is $K_{3,3,3,3}$, with the point itself isolated if we include it. At depth $k$ the construction in \cref{sec:plane} has $\frac3{28}(13^{3k}-13^k)$ edges. We prove the matching weighted bound \eqref{eq:weighted}.

Suppose a finite $J_5$-free $3$-graph has maximum quotient $P\ge p$ in \eqref{eq:ratio}. Take the optimal letter distribution of \cref{sec:words} and put $\theta\coloneqq p/P$. On infinite words $G=\theta U$ has constant degree $p$ and satisfies \eqref{eq:set}. On words of length $k$ the simple $3$-graph $H_k$ has maximum quotient $P$, attained by the product law $\mu$. Thus $z$ has ordered degree $P(1-\mu_z^2)$ by \cref{lem:weights}. Take $k$ large enough that $\max_z\mu_z\le10^{-4}$.

The two flag inequalities proved in \cref{q3:flag} apply at different stages. The first gives a partial coloring of infinite words, which we transfer to $H_k$. From this coloring we construct thirteen classes in $H_k$ so that a pair in one class has few completions outside it. The second inequality uses this property to force $P=p$.

\subsection{A partial coloring from four roots}\label{q3:start}

In a \emph{partial coloring} of $H_k$, a vertex is either uncolored or assigned a color $i\in Q$. Each colored vertex is further designated \emph{active} or \emph{inactive}. Write $Y_i$ for the entire class of color $i$, $a_i\coloneqq\mu(Y_i)$, and $s,b$ for the weights of the uncolored and inactive vertices, respectively. Put
\[
 w\coloneqq 1-s=\sum_i a_i,\qquad v\coloneqq \sum_i\left(a_i-\frac{w}{13}\right)^2.
\]
Let $M$ be the probability that three independent draws from $\mu$ are active, their colors form a template triple and they fail to form an edge of $H_k$. The next lemma bounds the mass of these missing triples, the imbalance of the classes and the mass left out of the active set.

\begin{lemma}\label{q3:color}
For all sufficiently large $k$, the $3$-graph $H_k$ has a partial coloring such that
\begin{equation}\label{q3:first}
 M+0.0315b+14v+0.0248s<0.000052.
\end{equation}
\end{lemma}

\begin{proof}
We first color random positions in the infinite word model. At the end of the proof we will choose a single mark for each prefix, allowing a prefix to remain uncolored. As in \cref{sec:words}, sample independent words. Given the words, use one independent Bernoulli trial of mean $G$ for each unordered triple of positions. Denote the outcome by $E_{ijk}$, reusing it each time the same triple occurs. Let $F$ be the event that positions $0,1,2,3$ span all four edges. \cref{q3:flag} proves $\Pr[F]>0$.

On $F$, identify the roots in order with a \emph{projective frame} $A=(A_0,A_1,A_2,A_3)$ of $Q$, that is, four points with no three collinear. A fresh position $x$ has \emph{natural color} $u$ if
\[
 (E_{ijx})_{0\le i<j<4}=(B(A_i,A_j,u))_{0\le i<j<4}.
\]
Leave $x$ uncolored if there is no such $u$.

To see why the code identifies $u$, call the six lines through pairs of frame points the \emph{sides} of the frame. The zeros in the code record the sides containing $u$. Let $J_A(u)$ consist of the slots $j$ in which $u$ can replace $A_j$ to give a frame, and let $h_A(u)\coloneqq |J_A(u)|$. A slot is allowed precisely when it is an endpoint of every side containing $u$. The points off the frame lie either on one side (\emph{side points}) or on two opposite sides (\emph{diagonal points}), as shown in \cref{fig:plane}.

\begin{figure}[htbp]
\centering
\begin{minipage}{.45\linewidth}
\centering
\begin{tikzpicture}[scale=.90,font=\small]
\coordinate (A) at (0,2.7);
\coordinate (B) at (-3,-1.5);
\coordinate (C) at (3,-1.5);
\coordinate (D) at (0,-.1);
\draw[ink!68,line width=.78pt] (A)--(B)--(C)--cycle (A)--(0,-1.5) (B)--(1.5,.6) (C)--(-1.5,.6);
\foreach \i in {A,B,C,D} {\fill[ink] (\i) circle (3pt);}
\node[above] at (A) {$A_0$};
\node[below] at (B) {$A_1$};
\node[below] at (C) {$A_2$};
\node[inner sep=1pt] at (.31,.42) {$A_3$};
\foreach \x/\y in {-2.22/-.408,2.22/-.408,1.58/-1.5,0/1.38,-1.56/-.828,1.56/-.828}{
 \draw[draw=accent,fill=white,line width=1.15pt] (\x,\y) circle (3.1pt);}
\foreach \x/\y in {0/-1.5,1.5/.6,-1.5/.6}{
 \fill[red!55!black] (\x,\y) ++(-3.1pt,-3.1pt) rectangle ++(6.2pt,6.2pt);}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.54\linewidth}
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Point $u$ & Count & Zeros & $h_A(u)$\\
\midrule
\textcolor{ink}{$\bullet$} Frame & 4 & 3 & 1\\
\textcolor{accent}{$\circ$} Side & 6 & 1 & 2\\
\textcolor{red!55!black}{$\blacksquare$} Diagonal & 3 & 2 & 0\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The thirteen points of $\mathrm{PG}(2,3)$ relative to a frame. Only the six lines through pairs of frame points are drawn. A side point lies on one such line and can replace either endpoint. A diagonal point lies on two opposite sides, which have no common endpoint.}\label{fig:plane}
\end{figure}

The three sides at a frame point, the single side at a side point and the two opposite sides at a diagonal point give thirteen distinct codes. The three diagonal points are noncollinear and determine the unordered frame, a fact we use to reverse a change of frame. The routine \texttt{check\_geometry} verifies both assertions by determinants modulo three for all $234$ unordered frames.

Any two ordered frames are related by a unique projectivity. Indeed, the first three points give a basis, and we can rescale its vectors so that the fourth point is $(1,1,1)$. This lets us use the same projective coordinates when we replace a root.

A pair of colored positions predicts four further edge bits, one at each root. We record the slots at which these predictions fail. For positions $x,y$ of natural colors $u,u'$, let
\[
 I(x,y)\coloneqq \{j\colon E_{jxy}\ne B(A_j,u,u')\}\setminus\{j\colon A_j=u=u'\}.
\]
Thus we skip a comparison if the three colors agree. Set $I(x,y)=\varnothing$ if either position is uncolored. With the root words and their internal trials fixed, put
\[
 d\coloneqq \Pr[I(x,y)\ne\varnothing],\qquad
 d_x\coloneqq \Pr[I(x,y)\ne\varnothing\mid x],
\]
where conditioning on $x$ includes both the word and its six code bits. Declare a colored position inactive if $d_x>0.09$. Then $0.09b\le\E[d_x]=d$. In this model the masses are conditional probabilities. Write $M^{\rm rand}$ for the missing probability when we use the Bernoulli trial on the three fresh positions. A bar denotes the average over the root data given $F$.

A missing triple uses three fresh positions, but the certificates allow only two besides the four roots. We try to replace a root with one of the three positions. If a comparison fails at a retained root, we count the offending pair in the original frame. Otherwise the other two positions keep their colors and fail a comparison at the new root. We count this case in reverse from the new frame. The only template triple for which no replacement is possible consists of the three diagonal points. In this case we first insert a side point.

For the forward count, fix a pair with $I=I(x,y)\ne\varnothing$. Write $h=h_A$ and let $H_t\coloneqq h(u)+h(u')+h(t)$ be the number of possible replacements when the third color is $t$. Put
\[
 U_0\coloneqq \sum_{\substack{t\in Q,\ B(u,u',t)=1\\ H_t>0}}
 \frac3{H_t}\sum_{\xi\in(u,u')}\sum_{j\in J_A(\xi)}
          \one_{\{I\setminus\{j\}\ne\varnothing\}}.
\]
The sum over $\xi$ allows either position to replace a root and the factor $3$ counts the choices of the pair. In reverse, the new root occupies a slot $j\in I$ with $B(A_j,u,u')=1$. For each such $j$, let $t$ range over the colors with $j\in J_A(t)$. Restoring the displaced root of color $t$ gives the frame $A^{j,t}$. We weight this reversal by the reciprocal $c_{jt}$ of the number of forward choices in $A^{j,t}$. Set
\[
 c_{jt}\coloneqq \frac1{h_{A^{j,t}}(A_j)+h_{A^{j,t}}(u)+h_{A^{j,t}}(u')},
 \qquad
 V_1\coloneqq 3\sum_j\sum_t c_{jt},\qquad V_2\coloneqq 3\sum_j\max_t c_{jt}.
\]
The denominator is positive since $A_j$ can go back into slot $j$. To count failures in the preliminary exchange needed for the diagonal triple, let $L_0$ indicate that one color is a side point and the other a diagonal point. Set all four quantities to zero when $I=\varnothing$. Taking the conditional expectation over $x,y$, put
\[
 K\coloneqq \E\left[0.0947U_0+0.080V_1+0.235V_2+
                \frac{6(0.080)^2}{0.425}L_0\right].
\]
The three certificates in \cref{q3:flag} bound this expression together with the comparison error, the imbalance and the uncolored weight. They give
\begin{equation}\label{q3:weighted}
 \overline{K+0.35d+14v+0.025s(1-s)+0.0001s}<0.000052.
\end{equation}

Call a frame usable if $s\le0.005$, $v\le0.000009$ and $d\le0.000425$, and let $J$ indicate this event. On a usable frame $a_i\le w/13+\sqrt v\le1/13+0.003<0.080$. To pass from the two-position estimate \eqref{q3:weighted} to missing triples, we show that
\begin{equation}\label{q3:random}
 \overline{J M^{\rm rand}}\le\bar K.
\end{equation}
\emph{Effect of a replacement.} Suppose that $x$ replaces a root in an allowed slot of a usable frame and that $d_x\le\delta$. Write $a'_t$ for the new masses in the same projective coordinates. Then
\begin{equation}\label{q3:mass}
 \sum_t(a'_t-0.080)_+\le s+\delta.
\end{equation}
Indeed, use the same trials to compute both codes of a fresh position $y$. If $y$ had a color and $I(x,y)=\varnothing$, its three bits on the retained roots stay fixed and the three new bits agree with its old color. No comparison at a retained root is skipped, since the color of $x$ differs from each retained color. Thus only previously uncolored positions and failed comparisons can add mass to a class. Their total mass is at most $s+d_x$, proving \eqref{q3:mass}.

\emph{Triples admitting a replacement.} Consider an ordered missing template triple of active positions in a usable frame. Suppose at least one of its colors is not a diagonal point. Choose uniformly a pair consisting of a position of the triple and an allowed slot for its color. For colors $u,u',t$ there are $H_t$ choices.

If a comparison of the replacing position with another position fails at a retained root, count the error on this pair. There are three pairs, either member can replace a root, and $I\setminus\{j\}$ must be nonempty when slot $j$ is replaced. For each third color $t$ the mass is at most $0.080$ and the choice has weight $1/H_t$. Summing gives an upper bound of $0.080\overline{\E[U_0]}$.

Otherwise the two remaining positions keep their colors. Now the missing triple gives a failed comparison at the new root $j$, with $B(A_j,u,u')=1$ in the new frame. We count these choices in reverse. Before conditioning, exchanging the replacing position with the displaced root preserves the law of all words and trials. The new roots also span all four edges since the slot was allowed. Thus both counts are normalized by the same factor $\Pr[F]$.

Fix the new roots and the two remaining positions. The displaced root has a natural color $t$ since its six bits come from the old roots and the replacing position. Putting it back gives the old frame $A^{j,t}$, so the forward choice had weight $c_{jt}$.

Every new frame reached this way satisfies \eqref{q3:mass} with $\delta\coloneqq 0.09$. We may therefore drop the other restrictions on the displaced root and bound its contribution at slot $j$ by
\[
 \sum_t a'_t c_{jt}
 \le0.080\sum_t c_{jt}+\max_t c_{jt}\sum_t(a'_t-0.080)_+
 \le0.080\sum_t c_{jt}+0.095\max_t c_{jt}.
\]
The order of conditioning matters here. We retain the bound \eqref{q3:mass} on the new frame and drop the requirement that the old frame was usable before integrating over the displaced root. There are three choices of replacing position. Together the two cases contribute at most $\overline{\E[0.080U_0+0.080V_1+0.095V_2]}$.

Changing the frame to handle the diagonal triple can make an active position inactive. Let $M_N^+$ be the probability that three fresh positions are colored and form a missing template triple other than the diagonal triple. Set $M_N^+=0$ if any class has mass greater than $0.105$. The forward count uses $0.105$ and the reverse count uses $\sum_t a'_t c_{jt}\le\max_t c_{jt}$. Thus
\[
 \overline{M_N^+}\le\overline{\E[0.105U_0+V_2]}.
\]

\emph{The three diagonal colors.} None of the three positions can replace a root, so we change the frame using a fourth position $x$. We require a side color and $d_x\le0.020$. By Cauchy's and Markov's inequalities, on a usable frame this happens with probability at least
\[
 \frac{6w}{13}-\sqrt{6v}-\frac d{0.020}
 \ge\frac{6(0.995)}{13}-\sqrt{6\cdot0.000009}
           -\frac{0.000425}{0.020}>0.425.
\]
Give each such draw its original mass and choose one of its two allowed slots uniformly.

If a comparison with one of the three positions fails, there are three choices of that position and two orders for the other diagonal colors. The contribution is at most $6(0.080)^2\overline{\E[L_0]}$. Otherwise all three positions keep their colors. They no longer form the diagonal triple, since the diagonal triple determines the unordered frame and the replacement changed that frame. By \eqref{q3:mass} each new mass is at most $0.080+0.005+0.020=0.105$. In reverse, the three colors recover the old unordered frame. Comparing the two frames then fixes the changed slot and the displaced color. This gives at most $0.105\overline{M_N^+}/2$.

Dividing by the lower bound on the eligible mass, we obtain
\[
 \overline{J M^{\rm rand}}
 \le \overline{\E\left[0.080U_0+0.080V_1+0.095V_2+
               \frac{6(0.080)^2}{0.425}L_0\right]}
       +\frac{0.105}{2\cdot0.425}\overline{M_N^+}.
\]
The last coefficient is less than $0.14$. Substituting the bound on $\overline{M_N^+}$ gives \eqref{q3:random}, since $0.080+0.14\cdot0.105=0.0947$ and $0.095+0.14=0.235$.

By \eqref{q3:random} we can replace $K$ in \eqref{q3:weighted} by $JM^{\rm rand}$. An unusable frame already contributes more than $0.000052$ from the remaining terms. Indeed, both $14\cdot0.000009$ and $0.35\cdot0.000425$ exceed this bound, and the concave function $0.025s(1-s)+0.0001s$ exceeds it at both ends of $[0.005,1]$. Thus some usable frame gives a value below $0.000052$. On this frame,
\[
 0.35d\ge0.0315b,\qquad
 0.025s(1-s)+0.0001s\ge(0.025\cdot0.995+0.0001)s\ge0.0248s.
\]
This proves \eqref{q3:first} with $M^{\rm rand}$.

\emph{Passing to finite words.} It remains to replace the random coloring of positions by a deterministic coloring of $H_k$. Fix the root data just found. Each fresh position has a random mark recording its color and activity, with a separate mark for an uncolored position. Given the words, these marks are independent and use no trial on the triple of fresh positions. Increasing the edge probability from $G$ to $U$ can only decrease the missing probability. The edge indicators on the first $k$ letters converge to $U$, so bounded convergence preserves the strict inequality for large $k$.

Give each length-$k$ prefix one mark, independently according to its conditional law. Each term on the left of \eqref{q3:first} is an expectation involving at most three draws. In particular, $v=\sum_i a_i^2-w^2/13$ is the probability of a common color minus $1/13$ times the probability that both draws are colored. The joint law of the marks is unchanged unless two sampled prefixes coincide, an event of probability at most $3\sum_z\mu_z^2\le3\max_z\mu_z=o(1)$. Thus the expected left side still satisfies the strict bound for large $k$, so some deterministic assignment satisfies it as well.
\end{proof}

\subsection{Determining the final coloring}\label{q3:deleting}

Keep the preliminary classes $Y_i$ from \cref{q3:color} fixed while assigning a final color to every vertex $z$, including those already colored. We use the link of $z$ on these classes to identify a point of the plane. We will then show that the active vertices that change color have small total weight.

To compare the thirteen classes on equal terms, we first bound their weights. By \eqref{q3:first}, $0.0248(s+b)<0.000052$ and $14v<0.000052$. Since $|a_i-w/13|\le\sqrt v$, we have
\begin{equation}\label{q3:sizes}
 s+b<0.0021,\qquad \sqrt v<0.00193,\qquad
 0.0748<a_i<0.079.
\end{equation}
Write $\underline{a}\coloneqq0.0748$. We use two measures on the colored vertices, one giving each class weight one and the other preserving the relative weights of the classes. On $Y\coloneqq \bigcup_iY_i$ put $\lambda|_{Y_i}\coloneqq \mu|_{Y_i}/a_i$ and $\nu\coloneqq \mu|_Y/w$. Thus $\lambda(Y)=13$ and $\nu(Y)=1$. Let $A=A_z$ be the graph on $Y$ in which $xy$ is an edge if both vertices are active and $zxy\in H_k$. We allow $z$ itself to be inactive or uncolored. The graph $A$ is $K_5$-free. Write $S\coloneqq \int A\,d\lambda^2$ and $e_\nu\coloneqq \int A\,d\nu^2$.

We need a lower bound on $S$. We start with $\nu$, for which the degree identity for $z$ gives $w^2e_\nu\ge p(1-10^{-8})-2(s+b)$, since we exclude only pairs with an uncolored or inactive endpoint. Using $w>0.9979$ and $s+b<0.0021$ from \eqref{q3:sizes}, we obtain
\[
 p-e_\nu\le\frac{[2(1-p)+ps]s+2b+p\,10^{-8}}{w^2}
 \le0.72s+2.01b+2\cdot10^{-8},
 \qquad e_\nu>0.637.
\]

Let $g$ be the degree function of $A$ under $\nu$ and $m_2\coloneqq \int g^2\,d\nu$. The graph is $K_5$-free, so \eqref{eq:graphmoment} with~$k=4$~gives
\[
 m_2\le\frac34 e_\nu,\qquad
 \int(g-e_\nu)^2\,d\nu\le e_\nu(0.75-e_\nu)
 \le0.637(0.75-0.637)<0.27^2.
\]

The signed measure $\Delta\coloneqq \lambda/13-\nu$ has total mass zero and
\[
 \int\left(\frac{d\Delta}{d\nu}\right)^2d\nu
 =\sum_i\frac{(a_i-w/13)^2}{wa_i}\le\frac{v}{w\underline{a}},
 \qquad \|\Delta\|_1=\frac1w\sum_i\left|a_i-\frac{w}{13}\right|\le\frac{\sqrt{13v}}w.
\]
Expand the density at $\nu+\Delta$. Cauchy's inequality bounds the linear term and $0\le A\le1$ bounds the quadratic term, giving
\[
 \frac S{169}=e_\nu+2\int(g-e_\nu)\,d\Delta+\int A\,d\Delta^2
 \ge e_\nu-2\cdot0.27\sqrt{\frac{v}{w\underline{a}}}-\frac{13v}{w^2}.
\]
Now $2\cdot169\cdot0.27/\sqrt{0.9979\underline{a}}<335$ and $169\cdot13/(0.9979)^2<2220$. Substituting the bound for $e_\nu$ gives
\begin{equation}\label{q3:S}
 S\ge169p-0.000004-122s-340b-335\sqrt v-2220v .
\end{equation}

In the template link at $j$, the nonneighbors of a point $i\ne j$ among the other colors are the three remaining points on the line $ij$, including $j$ itself. This suggests how to recover a color for $z$ from its link. We look for a line of few neighbors through each point and ask whether these lines have a common point.

For $x\in Y_i$, each line through $i$ gives a \emph{direction} consisting of the other three colors on the line. Measure the neighbors of $x$ in $A$ in each of the four directions using $\lambda$. Let $t_x\le u_x$ be the two smallest masses, and choose a line $L(x)$ attaining $t_x$, breaking ties arbitrarily. For active $x$, let $m_x$ be the ordered $\lambda^2$-mass of active pairs forming a missing template triple with $x$ in $H_k$. Set $m_x=0$ for inactive $x$.

If $t_x>0$, draw a neighbor of $x$ in $A$ from each direction, independently and proportionally to $\lambda$. In $L_{H_k}(x)$, all four vertices are adjacent to $z$. Some pair among the four must be absent, since this link is $K_5$-free. Every such pair is a template pair for $x$. Each product of the two sampling masses is at least $t_xu_x$, so the union bound gives $1\le m_x/(2t_xu_x)$. The factor two accounts for the two orders of a pair. Using $d\lambda/d\mu\le1/\underline{a}$ from \eqref{q3:sizes}, we get
\begin{equation}\label{q3:T}
 t_xu_x\le \frac{m_x}2,\qquad
 \int t_xu_x\,d\lambda(x)\le\frac12\int m_x\,d\lambda(x)
 \le T\coloneqq \frac{M}{2\underline{a}^3}<0.063.
\end{equation}

From $A$ delete an edge between classes if either endpoint lies in the direction chosen by the other. Keep every edge within a class and call the resulting graph $A'$. Choose representatives $X_i$ independently with laws $\lambda|_{Y_i}$, and let $R$ be their induced graph in $A'$. Put
\[
 d_i\coloneqq \deg_R(i),\qquad N_6\coloneqq \#\{i\colon d_i\le6\},\qquad D\coloneqq 54-e(R).
\]
Each template link has $54$ edges, so $D$ measures the shortfall in the sample. Write $C$ for the number of unordered pairs of representatives choosing the same line, $r\coloneqq\Pr[C\ne15]$ and $S'\coloneqq\int A'\,d\lambda^2$. The cost of passing from $A$ to $A'$ satisfies
\begin{equation}\label{q3:cost}
 S-S'\le5.51T+0.225\,\E[N_6] .
\end{equation}
Given $X_i=x$, the chance of an $A$-neighbor among the three representatives in the second smallest direction is at most $u_x$. If none occurs then two directions give no $A'$-neighbor, so $d_i\le6$. Thus $\Pr[d_i\le6\mid X_i=x]\ge(1-u_x)_+$.

For $0\le t\le u$ we have $2t\le5.51tu+0.225(1-u)_+$. Indeed, if $5.51u<2$, then $u<1$ and it suffices to take $t=u$. The resulting quadratic $5.51u^2-2.225u+0.225$ is positive since $2.225^2<4\cdot5.51\cdot0.225$. In the other case $2t\le5.51tu$. Each deleted edge is counted from at least one endpoint, so
\[
 S-S'\le2\int t_x\,d\lambda(x)
 \le5.51\int t_xu_x\,d\lambda(x)+0.225\sum_i\Pr[d_i\le6].
\]
This proves \eqref{q3:cost} by \eqref{q3:T}.

We will see that $D\ge0$ and that $C=15$ precisely when the thirteen lines have a common point. Thus $r$ is the probability that they have none. Both bounds below contain the term $0.225\,\E[N_6]$ from \eqref{q3:cost}. The larger coefficient of $r$ in the second helps us identify the color of $z$. The larger coefficient of $\E[D]$ in the first then controls the missing edges in its link.

\begin{lemma}\label{q3:sim}
Let $Y_i$, $i\in Q$, be finite probability spaces, with a line through $i$ chosen at each vertex of $Y_i$. Suppose that $A'$ on their disjoint union is $K_5$-free and no vertex has a neighbor of another color on its chosen line. With independent representatives and the notation above, we have
\begin{equation}\label{q3:simul}
 \begin{aligned}
 S'+0.225\,\E[N_6]+0.422\,\E[D]+0.785\,r&\le108.98,\\
 S'+0.225\,\E[N_6]+0.090\,\E[D]+2.270\,r&\le108.98.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Fix the representatives and put $L_i\coloneqq L(X_i)$. Join $i,j$ in $B_*$ when $i\notin L_j$ and $j\notin L_i$. Then $R\subseteq B_*$. Write $H_*\coloneqq e(B_*)-e(R)$. Each index excludes three others, and a double exclusion occurs exactly when the two lines agree. Thus
\[
 e(B_*)=\binom{13}{2}-13\cdot3+C=39+C,\qquad D=15-C+H_* .
\]
If $k_L$ points choose line $L$, then $C=\sum_L\binom{k_L}{2}$. With all $k_L\le3$, this sum is at most $4\binom32=12$. If four points choose a line, each remaining line meets it and has at most three choosing points. Hence $C\le\binom42+3\binom32=15$. Equality requires three further groups of size three. Off the first line these three lines are disjoint, so all four lines pass through one point. Conversely, if all choices pass through one point then the group sizes are $4,3,3,3$ and $C=15$.

The graph $R$ records only edges between classes. To bound the edges inside $Y_i$, fix the other twelve representatives and vary $X_i$. If $X_i$ chooses the line $L$, its possible neighbors among these~representatives~are
\[
 W_L\coloneqq \{j\ne i\colon i\notin L_j,\ j\notin L\},\qquad
 m_i^*\coloneqq \max_{L\ni i}|W_L|.
\]
Write $s_i\coloneqq m_i^*-d_i$ and $j_i\coloneqq D-s_i=54-e(R-i)-m_i^*$. The latter is independent of $X_i$ and nonnegative, since even the best choice of $L$ gives at most $54$ edges in $B_*$. For $U$ avoiding $i$, let $\tau(U)$ be the fewest vertices whose deletion makes $R[U]$ triangle-free. We will compare two adjacent choices for $X_i$. The quantity below depends only on the other representatives and bounds the sum of their two degree deficits from below,
\begin{equation}\label{q3:tri}
 b_i^*\coloneqq \min\left(3,\min_{L,L'\ni i}
 \{2m_i^*-|W_L|-|W_{L'}|+\tau(W_L\cap W_{L'})\}\right).
\end{equation}
If $x,x'\in Y_i$ are adjacent in $A'$, using each in turn as $X_i$ gives
\begin{equation}\label{q3:two}
 s_i(x)+s_i(x')\ge b_i^*.
\end{equation}
Indeed, their common neighbors contain no triangle, as that would give a $K_5$ with $x,x'$. For their choices $L,L'$ we therefore have
\[
 \tau(W_L\cap W_{L'})\le |W_L|-d_i(x)+|W_{L'}|-d_i(x').
\]
Substitution in \eqref{q3:tri} proves \eqref{q3:two}.

We turn the constraint on the two deficits into an upper bound on the probability of an internal edge. For $a=0,1$, define $f_a(j,b,s)$ by the corresponding table in \texttt{charge.json}, dividing the entries by $10^6$ and using $\min\{j,9\}$ and $\min\{s,3\}$ as indices. Each function is nonnegative, nondecreasing in $s$ and nonincreasing in $b$. For fixed $j,b$, write $f(s)\coloneqq f_a(j,b,s)$. The verifier checks directly that
\[
 \begin{cases}
 f(s)\ge\frac34 & (2s\ge b),\\
 \frac23-f(b-s)+\frac3{16}\big(\frac23+f(b-s)-f(s)\big)^2\le0
     & (2s<b).
 \end{cases}
\]
For an independent copy $X_i'$ of $X_i$, conditional on the twelve fixed representatives, we claim
\begin{equation}\label{q3:internal}
 \Pr[X_i X_i'\in A']\le \E[f_a(j_i,b_i^*,s_i)].
\end{equation}
Take $j=j_i$ and $b=b_i^*$. Maximize the left side minus the right side over probability laws on $Y_i$. The quantities $j_i,b_i^*$ are fixed and $s_i$ is a function of $X_i$ alone. Thus the expectation on the right is linear in the law. The edge probability on the left is affine when weight is transferred between nonadjacent vertices. A maximizer of minimum support must therefore be supported on a clique. The clique has size at most four, so the left side is at most $3/4$.

Let $s$ be the smallest deficit on this support. If $2s\ge b$, the first table inequality and monotonicity give \eqref{q3:internal}. Otherwise \eqref{q3:two} gives deficit at least $b-s$ at every other support point. If the minimum vertex has mass $u$, the remaining mass $1-u$ lies on at most three vertices, so the sum of their squared masses is at least $(1-u)^2/3$. The difference is therefore at most
\[
 1-u^2-\frac13(1-u)^2-uf(s)-(1-u)f(b-s).
\]
The coefficient of $u$ is $\tfrac23+f(b-s)-f(s)$ and that of $u^2$ is $-4/3$. The maximum over real $u$ is exactly the left side of the second table inequality, proving \eqref{q3:internal}.

Put $(\alpha_0,\beta_0)\coloneqq (0.422,0.785)$ and $(\alpha_1,\beta_1)\coloneqq (0.090,2.270)$. For each line assignment and each $R\subseteq B_*$ the table satisfies
\begin{equation}\label{q3:charges}
 \sum_i f_a(j_i,b_i^*,s_i)+0.225N_6
 \le0.98+(2-\alpha_a)D-\beta_a\one_{\{C\ne15\}}.
\end{equation}
To see why this suffices, split the ordered edge mass into edges between classes and internal edges. Averaging \eqref{q3:internal} gives
\[
 S'=2\E[e(R)]+\sum_i\Pr[X_i X_i'\in A']
 \le108-2\E[D]+\E\Big[\sum_i f_a(j_i,b_i^*,s_i)\Big].
\]
Taking expectations in \eqref{q3:charges} now gives \eqref{q3:simul}.

To verify \eqref{q3:charges}, write $s_i$ as the sum of the gain $m_i^*-\deg_{B_*}(i)$ available by changing $L_i$ and the number of deleted edges at $i$. The gains sum to at most $2(15-C)$, as shown in Section~S4.1. Thus $\sum_i s_i\le2(15-C)+2H_*=2D$. For $D\ge9$, the table gives $f_a(j_i,b_i^*,s_i)\le0.75001+0.14s_i$. Since $3N_6\le\sum_i(9-d_i)=9+2D$, the left side of \eqref{q3:charges} is at most
\[
  13\cdot0.75001+0.28D+0.075(9+2D)
  =10.42513+0.43D\le0.98+(2-\alpha_a)D-\beta_a .
\]
For $D\le8$ we have $C\ge7$ and $H_*\le C-7$. Up to projectivities there are $2001$ line assignments with $C\ge7$. For each representative the program \field{check\_charge.py} either tests the deletions directly or bounds the sum for all deletions with prescribed counts at the points. The least verified slack is $4948/10^6$ for each $a$.
\end{proof}

Adding \eqref{q3:cost} to each bound in \eqref{q3:simul} cancels the term in $\E[N_6]$. Section~S4 lists the programs checking the scalar bounds.

In both cases $\alpha_a\E[D]+\beta_a r\le108.98-S+5.51T$ for $a=0,1$. In \eqref{q3:S} and \eqref{q3:T} we have $108.98-169p+0.000004<0.338$ and $5.51/(2\underline{a}^3)<6600$. Consequently
\begin{equation}\label{q3:lin}
\begin{aligned}
 \alpha_a\E[D]+\beta_a r
 &<0.338+122s+340b+335\sqrt v+2220v+6600M\\
 &\le0.338+10830(0.000052-14v)-4230M+335\sqrt v+2220v\\
 &<1.09-4230M.
\end{aligned}
\end{equation}
For the second line, \eqref{q3:first} gives
\[
 122s+340b\le10830(0.0248s+0.0315b)
 <10830(0.000052-14v-M).
\]
For the last line, complete the square in $\sqrt v$ and use $0.338+10830\cdot0.000052+335^2/(4(14\cdot10830-2220))<1.09$.

Taking $a=1$ in \eqref{q3:lin} and using $D\ge0$, we get $r<1.09/2.270<0.485$. It remains to show that most of the probability $1-r$ comes from a single point. Let $p_i$ be the probability that all chosen lines pass through $i$. By the characterization of $C=15$ in the proof of \cref{q3:sim}, these events are disjoint and $\sum_i p_i=1-r$. For $i\ne j$, consider any of the nine points off the line $ij$. The choices through $i$ and through $j$ there are disjoint, so the product of their probabilities is at most $1/4$. Since the representatives are independent, the nine factors give $p_ip_j\le4^{-9}$. Choose $i$ with largest $p_i$. Then
\[
 p_i\ge\frac{1-r}{13}>\frac{0.515}{13},\qquad
 \sum_{j\ne i}p_j\le\frac{12}{4^9p_i}<0.002.
\]
Thus $p_i>1-r-0.002>1/2$, so the maximizing point $i$ is unique. Give $z$ the final color $i=i(z)$. Write $\zeta\coloneqq \sum_{j\ne i}\Pr[i\notin L(X_j)]$. Independence gives $p_i=\prod_{j\ne i}(1-\Pr[i\notin L(X_j)])\le e^{-\zeta}$. Since $p_i>1-r-0.002$, we get
\begin{equation}\label{q3:zeta}
 \zeta\le-\log p_i\le1.38(r+0.002)<0.673,\qquad
 \zeta+\frac{\zeta^2}{2}\le1.85(r+0.002).
\end{equation}
Indeed, for $0<t\le0.487$,
\[
 \frac{-\log(1-t)}t\le\sum_{k=0}^{11}\frac{t^k}{k+1}
       +\frac{t^{12}}{13(1-t)}<1.38,
 \qquad 1.38\left(1+\frac{0.673}2\right)<1.85.
\]

We can now compare the link of $z$ on the preliminary classes with the link of its final color $i$. The expected number of template edges missing among the representatives in $A_z$ is
\[
 L_z\coloneqq \sum_{\substack{j<k\\ B(i,j,k)=1}}\Pr[X_jX_k\notin A_z].
\]
An edge of $R$ incident to $i$ requires the other endpoint to choose a line avoiding $i$. The expected number of such edges is at most $\zeta$. Any other edge outside the template has both endpoints on one line through $i$, so both must choose lines avoiding $i$. By independence the expected number is at most $\zeta^2/2$. Since $A'\subseteq A_z$ and the template has $54$ edges, \eqref{q3:lin} with $a=0$ and \eqref{q3:zeta} give
\begin{equation}\label{q3:miss}
 \begin{aligned}
 L_z&\le54-\E[e(R)]+\zeta+\frac{\zeta^2}{2}
 \le\frac{1.09-4230M-0.785r}{0.422}+1.85(r+0.002)\\
 &\le\frac{1.09-4230M}{0.422}+0.0037<2.70.
 \end{aligned}
\end{equation}
The coefficient of $r$ in this upper bound is negative since $1.85\cdot0.422<0.785$. The estimate holds for every $z$, including the initially uncolored and inactive vertices.

We next bound the weight of active vertices whose final color differs from their preliminary color. For a vertex $z$ of final color $i$, the unordered edge mass in $A_z$ between $Y_i$ and the other classes is at most the expected number of edges of $R$ incident to $i$ plus the mass deleted. By \eqref{q3:T}, \eqref{q3:zeta} and $t_x\le u_x$, this is at most
\[
 \zeta+\int t_x\,d\lambda(x)
 \le\zeta+\sqrt{13\int t_xu_x\,d\lambda(x)}
 <0.673+\sqrt{13\cdot0.063}<1.58.
\]
If an active $z$ changes from $j$ to $i\ne j$, the template link of $j$ has nine class pairs incident to $i$. At least $9-1.58$ in mass are missing. Returning to $\mu$ by \eqref{q3:sizes}, counting both orders and excluding inactive endpoints, we find that the conditional missing probability given $z$ is at least
\[
 2\underline{a}^2(9-1.58)-2b
 >2\underline{a}^2(9-1.58)-2\cdot\frac{0.000052}{0.0315}>0.078.
\]
By \eqref{q3:first}, the mass of active vertices changing color is at most $M/0.078<0.0007$. Counting the uncolored and inactive vertices as exceptional too gives total exceptional mass less than $0.0021+0.0007=0.0028$. Each final class therefore has weight less than $0.079+0.0028$, well below the bound $0.113$ required~in~\cref{q3:flag}.

\paragraph{Completions outside a class.} The comparison with a common template now lets us control completions of a pair in one final class. Let $z,z'$ be distinct vertices with final color $i$. First count common neighbors that are active and have natural color different from $i$. Their set is
\[
 \mathcal S\coloneqq \{y\in Y\setminus Y_i\colon y\text{ is active and }zz'y\in H_k\}.
\]
We claim $\lambda(\mathcal S)<2.6$. Otherwise choose a submeasure $\sigma\le\lambda$ supported on $\mathcal S$ with mass $h=2.6$, splitting atoms if necessary.

For $y\in\mathcal S$, take the three lines through its natural color that avoid $i$. In each direction, of mass three, consider the neighbors of $y$ common to $A_z$ and $A_{z'}$. Let $u(y)$ be the smallest of these three masses. If all are positive, sample one common neighbor from each direction. Each of the three neighbors is adjacent to both $z$ and $z'$ in the link of $y$, and $zz'$ is an edge of this link because $y\in\mathcal S$. Thus the three neighbors cannot span a triangle, since that would give a $K_5$. The common neighbors are active, so the argument for \eqref{q3:T} gives $u(y)^2\le m_y/2$. This also holds when $u(y)=0$.

Choose a minimizing direction for $y$ and draw an arrow from $y$ to each vertex in that direction which is not a common neighbor. Measure sources by $\sigma$ and targets by $\lambda$. By Cauchy's inequality and \eqref{q3:T}, the total directed mass is at least
\[
 \int(3-u(y))\,d\sigma(y)\ge3h-\sqrt{h\int u(y)^2\,d\sigma(y)}
 \ge3h-\sqrt{hT}.
\]

Each arrow gives a template pair for $i$ missing from at least one link. Thus $L_z+L_{z'}$ counts its underlying unordered pair at least once. A pair carrying just one arrow contributes at most its $\lambda$-weight because $\sigma\le\lambda$. We must account for the excess on pairs carrying arrows in both directions. Write $f\coloneqq d\sigma/d\lambda$. Since $0\le f\le1$, $f(x)+f(y)\le1+f(x)f(y)$, so we can measure this excess by $\sigma^2$. For mutual arrows both chosen lines must be the unique line joining the two distinct natural colors. Group the sources by their chosen line. In a group of $\sigma$-mass $h_L$ the mutual arrows give a four-partite graph, with unordered mass at most $3h_L^2/8$ by \cref{lem:turan}. The total excess is at most $\frac38\sum_L h_L^2\le3h^2/8$.

Combining these counts and using \eqref{q3:miss} and $T=M/(2\underline{a}^3)\le1200M$ from \eqref{q3:T} gives
\[
 3h-\frac38h^2\le L_z+L_{z'}+\sqrt{hT}
 \le\frac{2(1.09-4230M)}{0.422}+0.0074+\sqrt{1200hM}.
\]
The negative term in $M$ lets us complete the square in $\sqrt M$. At $h=2.6$ this gives
\[
 5.265\le\frac{2.18}{0.422}+0.0074+
 \frac{1200h\cdot0.422}{4\cdot8460}<5.213,
\]
a contradiction. By \eqref{q3:sizes} we have $\mu(\mathcal S)\le0.079\lambda(\mathcal S)$. Every completion outside the final class of $i$ that is not in $\mathcal S$ was uncolored, was inactive or changed color. Adding their total weight gives
\begin{equation}\label{q3:outside}
 \mu\{y\colon i(y)\ne i(z),\ zz'y\in H_k\}
 <0.079\cdot2.6+0.0028<0.209<0.23.
\end{equation}
For $z=z'$ the left side is zero.

\subsection{Two flag inequalities}\label{q3:flag}

The partial coloring in \cref{q3:start} relied on two estimates, namely $\Pr[F]>0$ and \eqref{q3:weighted}. We prove them first in the infinite word model. The second flag inequality applies to the final partition of $H_k$ and uses the class sizes and external codegrees obtained in \cref{q3:deleting} to show that $P=p$.

For the first inequality we need the joint distribution of the colors of two fresh positions given four roots. We control it by bounding the second moment of a codegree on a selected set.

Let $T$ be a symmetric $[0,1]$-valued kernel on triples, zero on repeated arguments, such that the support of each link is $K_5$-free. For independent samples from a probability law put $d_T\coloneqq \E[T_{123}]$ and $m_T\coloneqq \E[T_{123}T_{124}]$. Thus $m_T$ is the second moment of the conditional probability that a fresh position completes the pair $12$. Use Bernoulli outcomes $E$ with means $T$ as for $G$. Even with repetitions, a sampled link is a subgraph of a blowup of a positive link. Where indicated, we also assume that for every finite nonnegative measure $\xi$ on the underlying space $\Omega$,
\begin{equation}\label{q3:univ}
  \int T\,d\xi^3\le p\,\xi(\Omega)^3.
\end{equation}
For a finitely supported sampling law we need this only on its support. In particular, $G$ satisfies \eqref{q3:univ} by \eqref{eq:set}.

Fix roots $0,1$ and retain the positions $x$ with $E_{01x}=1$ among $N$ fresh draws. On these positions set $R_{xx}\coloneqq 1$ and $R_{xy}\coloneqq (1-E_{0xy})(1-E_{1xy})$ for $x\ne y$. Write $B_t\coloneqq \{x\colon R_{tx}=1\}$ for the neighborhood of a retained position $t$. Given $E_{012}=1$, the indicator of $i\in B_2$ for $i=3,4,5$ is $b_i\coloneqq E_{01i}(1-E_{02i})(1-E_{12i})$. Suppose $d_T-m_T/20\le L$ for the uniform law on each $B_t$. Then
\begin{equation}\label{q3:star}
 \E\left[E_{012}b_3b_4b_5
 \left(L-E_{345}+\frac{E_{345}E_{235}}{20}
                   +\frac3{20}(1-R_{34})\right)\right]\ge0 .
\end{equation}

The product $E_{345}E_{235}$ uses the center $2$ as one of the two completions of $35$. If $R$ were an equivalence relation, this would follow by averaging over the center in each class. In general multiply the bound on $B_t$ by $|B_t|^3$ and sum over $t$. Write $Q_*\coloneqq \sum_{t,x,y,z}R_{tx}R_{ty}R_{tz}(1-R_{xy})$, with the sum over retained positions. In exchanging $t$ with a completion $w\in B_t$, the terms where the pair is not contained in $B_w$ cost at most $2Q_*$. On the remaining terms the difference between the uniform laws on $B_t$ and $B_w$ costs at most $Q_*$. The total correction is at most $3Q_*/20$. Taking expectations, dividing by $N^4$ and letting $N\to\infty$ gives \eqref{q3:star}, since terms with repeated positions contribute only $O(1/N)$ after normalization. Section~S4.2 gives the argument and a related estimate obtained by deleting one $B_t$ at a time.

The program \field{check\_frame.py} verifies three inequalities in succession, using the expansions of \cref{sec:words}. First, \field{local.json} gives $d_T-m_T/20\le L=12419/20000$ whenever $d_T\le0.642858$. In particular this holds on every $B_t$ under \eqref{q3:univ}, since $p=9/14<0.642858$.

Next assume \eqref{q3:univ} and let the sampling law have finite support. By \eqref{eq:degreeloss}, $\tfrac58\E\big[(\E[T_{xyz}\mid x]-p)^2\big]\le p-d_T$. Combining this estimate with \eqref{q3:star} and the subset bounds from \eqref{q3:univ}, \field{inner.json} gives $d_T-m_T/20\le L'=p-27/1220+10^{-6}$. Thus \eqref{q3:star} holds with $L'$ even for the word model, since each empirical law has finite support.

For $T=G$, the certificate \field{frame.json} combines this bound with \eqref{eq:reg} to give
\[
 \E\left[\one_F\big(0.000052-K-0.35d-14v-0.025s(1-s)-0.0001s\big)\right]>0 .
\]
Here $d$ is the comparison error of \cref{q3:start}. Two fresh positions suffice to evaluate the expression given the four roots. For instance, $v$ is the probability that they have the same natural color minus $1/13$ times the probability that both are colored. Each of the three checks gives a strictly positive lower bound for the corresponding residual. In particular $\Pr[F]>0$, and division by $\Pr[F]$ gives \eqref{q3:weighted}.

This completes the proof of the first flag inequality. We now return to $H_k$ with its product law $\mu$. The second inequality will apply after deleting all triples within classes, just as in \cref{sec:partition}. Consider any partition into classes of weight at most $R_0\coloneqq113/1000$. Put
\[
 U_k(x,y,z)\coloneqq\theta\one_{\{\{x,y,z\}\in H_k\}}+p\one_{\{x=y=z\}},
 \qquad G_k(x,y,z)\coloneqq U_k(x,y,z)(1-I_{xy}I_{xz}),
\]
where $I_{xy}$ indicates membership in the same class. Since $\mu$ attains $P$ on $H_k$ and $\theta P=p$, \eqref{eq:opt} and \cref{lem:weights} give \eqref{q45:optimal} and constant degree $s=p$ for $U_k$. The positive links of $G_k$ are $K_5$-free.

Use the notation of \cref{sec:partition} with $U=U_k$, $G=G_k$, $R=R_0$ and $\Delta=0$. In particular, $\widehat h_{xy}$ is the codegree in $G_k$ and $e_0=108/169$. By \eqref{q45:linkdef}--\eqref{q45:variance},
\[
 D\ge(1-\theta)c\E\big[(1-r_x)^2\big],\qquad O,B\ge0,\qquad V\le\alpha Z+\eta O .
\]
Here $B$ is the balance term in \eqref{q45:balance}, and substitution gives $6\eta<0.12$.

To use the external codegree bound in \eqref{q3:outside}, define
\[
 \Phi\coloneqq \E\!\left[I_{xy}
    \left(1+82\widehat h_{xy}^2(0.23-\widehat h_{xy})\right)\right].
\]
If $\widehat h_{xy}\le0.23$, the factor multiplying $I_{xy}$ is at least one. Keeping the balance term as in \eqref{q45:result}, the certificate gives, for some $\delta,\gamma,\gamma_B>0$,
\begin{equation}\label{q3:markedcert}
 O-6V+6\alpha Z+\delta(D+Z+P_{\rm col})
       +\gamma(\Phi-\rho)+\gamma_B B\le0 .
\end{equation}

To verify \eqref{q3:markedcert}, mark each position $y$ in the link of $x$ by $I_{xy}$ as in \cref{sec:q45}. The term $\E[I_{xy}\widehat h_{xy}^j]$ in $\Phi$ uses $j$ independent completions of a marked pair, and the degree square in $V$ uses two disjoint pairs in one link. The program \field{check\_partition.py} expands the negative of the left side using \field{cert3.json}. After subtracting nonnegative multiples of marked events weighted by $R_0-r_x$, conditional squares and clique inequalities, it checks that all remaining event coefficients are nonnegative. Section~S4.3 gives the coefficients $\delta,\gamma,\gamma_B$ and the identities used in this expansion.

By \eqref{q45:variance}, $O-6V+6\alpha Z\ge(1-6\eta)O$. Since $B\ge0$, \eqref{q3:markedcert} gives
\begin{equation}\label{q3:conclusion}
 (1-6\eta)O+\delta(D+Z+P_{\rm col})
               +\gamma(\Phi-\rho)\le0.
\end{equation}
For the final partition in \cref{q3:deleting}, let $r_i$ denote the weight of the class of color $i$, taking $r_i=0$ for an empty class. We have $r_i<R_0$ for all $i$. For a pair of the same color, $\widehat h_{xy}$ counts only external completions, scaled by $\theta\le1$. By \eqref{q3:outside}, $\widehat h_{xy}<0.23$, so the codegree term in $\Phi$ is nonnegative. Cauchy's inequality~gives
\[
 \Phi\ge\E[I_{xy}]=\sum_{i\in Q}r_i^2
 \ge\frac{(\sum_i r_i)^2}{13}=\rho.
\]
Every term in \eqref{q3:conclusion} is now nonnegative. Hence $Z=D=P_{\rm col}=O=0$, and $D\ge(1-\theta)c(1-R_0)^2$ forces $\theta=1$. Thus $P=p$. We use the vanishing of the four terms again in \cref{sec:equality}.

\section{Fano frames for \texorpdfstring{$q=2$}{q = 2}}\label{sec:q2}

At order two we use all seven points of the plane. Call a labeled copy of the Fano complement $\mathcal F$ a \emph{frame}. Given a frame, put a vertex in class $i$ if it can replace the entry at $i$. A copy of $\mathcal F$ is determined by its restriction to any six points, so we can study each class by fixing the other six entries.

To test a triple meeting several classes, we would like to insert two of its vertices at distinct positions and read off the triple from the class of the third vertex in the resulting frame. The difficulty is that the first replacement may already have changed the other classes. We therefore need a frame with few ineligible vertices, both initially and on average after one or two replacements.

Put $p\coloneqq1/2$. Fix a $J_4$-free $3$-graph $H$ with at least one edge and let $\mu$ attain $P$ in \eqref{eq:ratio}. Assume $P\ge p$ and restrict $H$ to the support $V$ of $\mu$.

Write $g$ for the weight of vertices that cannot replace any entry. In \cref{q2:s6} we find frames and show that $\E[g/(1-g)]<3/175$ under the conditional law on frames. To improve this average bound, we weight the sum of the seven degrees by a function of the frame. We estimate its variation under replacements in \cref{q2:s7,q2:s8} and choose the function in \cref{q2:s10}.

We will use \cref{lem:pair} with $a=b=2$. For triangle-free graphs $A,B$ on the same weighted set, \eqref{eq:pair} gives
\begin{equation}\label{double}
  \sum_{i,j}w_iw_j\big[(1-A_{ij})(1-B_{ij})-\frac12 A_{ij}\big]\ge0 .
\end{equation}

\subsection{Sampling Fano frames}\label{q2:s6}
A $J_4$-free $3$-graph on six or seven vertices has at most $e_6\coloneqq16$ or $e_7\coloneqq28$ edges, respectively. Indeed, Tur\'an's theorem bounds each link by $8$ or $12$ edges, giving $6\cdot8/3=16$ and $7\cdot12/3=28$. The Fano complement and any of its one-vertex deletions attain these bounds.

For $G=U/(2P)$ as in \cref{sec:words}, let $f_r(G)$ be the probability that $r$ sampled positions span $e_r$ edges. We need a lower bound on the chance that a seventh draw completes a sample with $e_6$ edges to one with $e_7$ edges. If $F$ is the graph on seven sampled positions, let $j(F)$ count the vertices whose deletion leaves $e_6$ edges. Then $\E[j(F)]=7f_6(G)$. The edge counts after the seven deletions are at most $e_6$ and sum to $4|F|$, since each edge survives four deletions. As $7e_6=4e_7$, we have $j(F)=7$ exactly when $|F|=e_7$.

The score $\Score(F)$ in Section~S5.1 averages four kinds of terms over labelings. Terms $c(E_{iab}-p)$ with $a,b$ fresh and $c$ determined by the roots have mean zero by \eqref{eq:reg}. Conditional squares, selected sets as in \eqref{eq:sel} and link inequalities give nonnegative means. On completions of a fixed pair both links are triangle-free, since the other root would extend a triangle to a $K_4$. Thus \eqref{double} applies there, and $\E[\Score(F)]\ge0$.

For every $J_4$-free $F$, the program \field{verify\_frames.py} verifies
\[
 \Score(F)+\frac3{200}\,\frac{j(F)}7
        -\frac{267}{2500}\one_{\{|F|=28\}}
 \le-\frac{39\,069\,450}{105\cdot10^{12}}<0 .
\]
The program extends the $1\,513$ six-point isomorphism classes by all admissible links. It keeps each extension whose starting class is least among its seven deletions, including ties. Every admissible $F$ occurs by reversing such a deletion. Section~S5.1 details the $4\,761\,764$ tests and rounding bounds.

Taking expectations and using $\E[j(F)]=7f_6(G)$ gives
\begin{equation}\label{eq:seven-score}
 0\le\E[\Score(F)]<\frac{267}{2500}f_7(G)-\frac3{200}f_6(G).
\end{equation}
Thus $f_7(G)>0$ and $f_6(G)/f_7(G)<178/25$. Since every seven-point sample attaining $e_7$ also attains $e_6$ on its first six positions, the reciprocal ratio is the conditional probability that a seventh draw completes such a sample.

To transfer this estimate from words to vertices, write $G=\alpha U$ with $\alpha\coloneqq1/(2P)$. Define $f_r(H)$ using $r$ independent draws from $\mu$ and the simple edge indicator of $H$, zero on repeated vertices.

For $r=6,7$, a sample with $e_r$ edges must attain the link bound at every root. Hence each link is balanced complete tripartite by the equality case of Tur\'an's theorem, and each pair has at least three completions. To retain $e_r$ edges after thinning, all $e_r$ must survive. Thus $f_r(G)=\alpha^{e_r}f_r(U)$.

In a word sample with $e_r$ edges, two positions with the same first letter can only be completed by a third position with that letter. The letter must therefore occur at least five times. If another letter occurs, a pair from these two classes has at most $r-5-1\le1$ completion, a contradiction. Thus either all first letters are distinct or all are equal. In the latter case the tails give a fresh sample. Conditioning on the first letters yields
\[
 f_r(U)=f_r(H)+\Big(\sum_i\mu_i^r\Big)f_r(U).
\]
In particular $f_7(H)>0$. Applying \eqref{eq:seven-score} after substituting the sampling identities gives
\[
 \frac{f_6(H)}{f_7(H)}
 =\alpha^{12}\frac{1-\sum_i\mu_i^6}{1-\sum_i\mu_i^7}
                \frac{f_6(G)}{f_7(G)}
 <\frac{178}{25}\,(2P)^{-12}\le\frac{178}{25}.
\]

We next identify the labeled patterns that attain the two maxima. On six vertices the complement of each link consists of two disjoint edges. Hence every vertex lies in two of the four missing triples, and no two missing triples share a pair. The six vertices give six intersections, one for each pair of missing triples. We may therefore identify the vertices with the edges of $K_4$ and the missing triples with its four stars. All permutations of the four stars act on this pattern, and they determine the action on its vertices. The automorphism group has order $24$.

On seven vertices each pair lies in exactly one missing triple. Deleting one vertex leaves the six-point pattern just described. The three pairs uncovered by its missing triples determine the unique extension through the deleted vertex. These seven missing triples form the Fano plane. Fixing the vertex to delete gives a bijection of the labeled patterns at the two orders, so there are $6!/24=30$ at each order.

We now specify the labeling of the frame. Label the Fano points by $I\coloneqq \mathbb F_2^3\setminus\{0\}$, so the missing triples are $\{i,j,i+j\}$. Let $\sigma$ be the law of $T=(t_i)_{i\in I}$ drawn from $\mu^{\otimes7}$ conditional on this pattern. For each $j$, write $T^{j\gets x}$ for $T$ with entry $j$ replaced by $x$. Put
\[
 X_j(T)\coloneqq \{x\colon T^{j\gets x}\text{ is a frame}\},\qquad
 m_j\coloneqq \mu(X_j),\qquad s\coloneqq \sum_jm_j,\qquad g\coloneqq 1-s .
\]
Each $X_j$ contains $t_j$. For $j\ne k$, choose two indices outside $\{j,k\}$ whose sum is $j$. A replacement at $j$ must form a nonedge with these two entries, whereas a replacement at $k$ must form an edge. Thus the classes are disjoint, and $0<s\le1$.

Before conditioning on a frame, fix the six entries other than $t_j$. If they span the prescribed six-point pattern, the probability that an independent draw completes the frame is $m_j$. Conditioning on a frame therefore weights this six-tuple by $m_j$. In the expectation of $1/m_j$ the two factors cancel, and only six-tuples admitting a completion contribute. By exchangeability the prescribed six- and seven-point patterns have probabilities $f_6(H)/30$ and $f_7(H)/30$. Consequently
\[
 \E\left[\frac{1}{m_j}\right]
 =\frac{30\Pr[\text{prescribed six-point pattern with a possible extension}]}{f_7(H)}
 \le\frac{f_6(H)}{f_7(H)}.
\]
Cauchy's inequality gives $49\le s\sum_j1/m_j$, whence
\[
 1\le\E\left[\frac1s\right]\le\frac1{49}\sum_j\E\left[\frac{1}{m_j}\right]
   \le\frac{f_6(H)}{7f_7(H)}<\frac{178}{175}\,(2P)^{-12}.
\]
It follows that $P<0.50071$ since $(1.00142)^{12}>178/175$.

Since $g/s=1/s-1$, we have proved
\begin{equation}\label{needed}
 \frac12\le P<0.50071,\qquad \E_\sigma\left[\frac{g}{s}\right]<\frac3{175}.
\end{equation}
We return to the kernel $W$ of \eqref{eq:opt}, with value $P$ on the full diagonal. By \cref{lem:weights},
\begin{equation}\label{finite}
 W(\lambda,\lambda,\lambda)\le P\,\lambda(V)^3,\qquad W(i,\mu,\mu)=P
\end{equation}
for every nonnegative measure $\lambda$ on $V$ and every $i\in V$.

\subsection{A degree bound for arbitrary weights}\label{q2:s7}
Fix six entries of a random frame. The seventh has law $\mu$ conditioned on its replacement class. Within this class the degrees under the conditional law may differ from $P$. We bound the excess after weighting by $f^2$ in terms of the variance of $f$ under the same law.

Let $W_0$ be the simple edge indicator of a finite $J_4$-free $3$-graph and let $1/2\le P\le0.50071$. Take $T(i,j,k)\coloneqq W_0(i,j,k)+\lambda\one_{\{i=j=k\}}$ with $\lambda\in\{0,P\}$, assuming in either case that $T(\eta,\eta,\eta)\le P$ for every probability vector $\eta$. Fix a probability vector $\Lambda$, write $\E$ for expectation under $\Lambda$, and set $d_i\coloneqq T(i,\Lambda,\Lambda)$. We claim that every real function $f$ satisfies
\begin{equation}\label{q2:V1}
 \E[f^2(d-P)]\le\frac{147}{500}\operatorname{Var}(f).
\end{equation}
We use two estimates for the second moment of the codegree $D_{ij}\coloneqq T(i,j,\Lambda)$, one at a fixed vertex and one averaged over all vertices. With $p_\Lambda\coloneqq \E[d]$ they are
\begin{equation}\label{q2:V2}
 \E_j[D_{ij}^2]\le\frac23d_i,\qquad \sigma_2\coloneqq \E_{i,j}[D_{ij}^2]\le\frac47p_\Lambda .
\end{equation}
First take $T=W_0$. Applying \eqref{eq:graphmoment} with $k=3$ in the link of $i$ gives the first inequality.

For four independent draws let $\theta$ be the probability that $123,124,134$ are edges and $\kappa$ the probability of all four edges. The pair $123,124$ occurs with probability $\sigma_2$. The triangle bound in the link of the first draw gives $\theta\le\sigma_2/2$. By inclusion-exclusion,
\[
 \Pr[123\text{ is the only edge}]=p_\Lambda-3\sigma_2+3\theta-\kappa\ge0.
\]
Now restrict the links of $1,2$ to their completion set $S\coloneqq \{z\colon W_0(1,2,z)=1\}$, with weights $\Lambda|_S$. Each link is triangle-free there, since the other root would extend a triangle to a $K_4$. After averaging over the roots, the two new draws both lie in $S$ with probability $\sigma_2$. Requiring in addition a specified one of the two link edges gives probability $\theta$, and requiring both gives $\kappa$. Thus \eqref{double}, including the diagonal, gives $\sigma_2-2\theta+\kappa-\theta/2\ge0$. Adding the last two inequalities yields
\[
 0\le p_\Lambda-2\sigma_2+\frac{\theta}2\le p_\Lambda-\frac{7\sigma_2}4,
\]
which proves \eqref{q2:V2} for $W_0$.

Adding the diagonal increases $\E_j[D_{ij}^2]$ by $P^2\Lambda_i^3$ and $d_i$ by $P\Lambda_i^2$, since $W_0(i,i,\Lambda)=0$. As $P\Lambda_i\le0.50071<4/7<2/3$, these increments preserve the first inequality and, after averaging over $i$, the second as well. In either case $d_i^2\le\E_j[D_{ij}^2]\le2d_i/3$, so $d_i\le2/3$.

To obtain strict inequality in the density bound for every sampling law, keep $T$ fixed and increase $P$ by $\epsilon>0$ in \eqref{q2:V1}. We continue to denote the enlarged bound by $P$ and take $\epsilon$ small enough that $P\le0.50072$. Then $p_\Lambda\le P-\epsilon$ for every $\Lambda$. Put $\beta\coloneqq 147/500$. For $b\ge\beta$ we have $P+b-d_i\ge1/2+\beta-2/3>0$. With $b$ in place of $\beta$, we can rewrite \eqref{q2:V1} as
\[
 b(\E[f])^2\le\E[(P+b-d)f^2]\quad\text{for all }f,
 \qquad\Longleftrightarrow\qquad b\,\E\left[\frac1{P+b-d}\right]\le1.
\]
Indeed Cauchy's inequality gives $(\E[f])^2\le\E[(P+b-d)f^2]\E[1/(P+b-d)]$ with equality for $f=1/(P+b-d)$.

Suppose the bound fails at $b=\beta$. The maximum of $b\,\E[1/(P+b-d)]$ over $\Lambda$ is continuous in $b$ by compactness. The uniform expansion
\[
 b\,\E\left[\frac1{P+b-d}\right]=1+\frac{p_\Lambda-P}{b}+O(b^{-2})
 \le1-\frac{\epsilon}{b}+O(b^{-2})
\]
puts this maximum below one for large $b$. By continuity there is a $b\ge\beta$ at which the maximum equals one. Fix a maximizing $\Lambda$ and restrict to its support. Set
\[
 f_i\coloneqq \frac b{P+b-d_i},\qquad \E[f]=1,\qquad
 V\coloneqq \operatorname{Var}(f),\qquad A\coloneqq \E[f^2]=1+V,\qquad g\coloneqq P-p_\Lambda.
\]
If $V=0$, then $f=1$ and $d=P$, contradicting $p_\Lambda<P$. Since $d_i=P+b-b/f_i$, we have
\[
 g=b\left(\E\left[\frac1f\right]-1\right),\qquad \E[df]=(P+b)\E[f]-b=P,\qquad
 \operatorname{Var}(d)\ge\frac{\operatorname{Cov}(d,f)^2}{V}=\frac{g^2}{V}.
\]

Now keep the values $f_i$ fixed and vary $\Lambda$ on this support. By the choice of $b$ and the equality condition in Cauchy's inequality, $b(\E[f])^2-\E[(P+b-d)f^2]$ is nonpositive for every such distribution and vanishes at the chosen one. Write $(Dq)_i\coloneqq \E_j[D_{ij}q_j]$. Differentiating in coordinate $i$ gives
\[
 2bf_i-(P+b-d_i)f_i^2+2(Df^2)_i=bf_i+2(Df^2)_i .
\]
The derivatives agree on the support, since we can transfer weight between any two of its vertices. Their mean is $b+2\E[df^2]=2(P+b)A-b$. Solving for $(Df^2)_i$ and subtracting $Ad_i$ gives
\begin{equation}\label{q2:V3}
 [D(f^2-A)]_i=b\left[\frac A{f_i}-\frac{1+f_i}2\right].
\end{equation}

\paragraph{Reduction to two variables.} We compare $f$ with a two-point random variable having the same mean, variance and maximum. Let $m\coloneqq \max_i f_i=1+x$ and $n\coloneqq 1-V/x=1-y$. As $V>0$ and $\E[f]=1$, we have $x,y>0$. Averaging $(m-f)(f-\min_i f_i)\ge0$ gives $V\le x(1-\min_i f_i)$, so $n\ge\min_i f_i$. From $0\le d_i\le2/3$ we obtain
\[
 x\le\frac{3b}{3(P+b)-2}-1\le\frac1{6b-1}<1.33,\qquad
 y\le1-\frac b{P+b}=\frac P{P+b}<0.64 .
\]
Put $u\coloneqq mn$, $s\coloneqq m+n$ and $w\coloneqq \operatorname{Var}(f^2)$. We need the bounds
\begin{equation}\label{q2:V4}
 g\ge \frac{bV}u,\qquad w\le Vs^2 .
\end{equation}
Take a random variable with values $n,m$ and respective probabilities $x/(x+y),y/(x+y)$. Its mean is one and its variance is $xy=V$, so it agrees with $f$ on expectations of all quadratics. For $0<t\le m$ we have
\[
 \frac1t-\frac{(m-t)(t-n)^2}{tmn^2}\le\frac1t,\qquad
 t^4+(m-t)(t-n)^2(t+m+2n)\ge t^4.
\]
The two left sides are quadratic polynomials and agree with the right sides at $n,m$. Thus replacing $f$ by the two-point variable can only decrease $\E[1/f]$ and increase $\E[f^4]$. At both values $t$ we have $t^2=st-u$ and $1/t=(s-t)/u$. The two-point mean of $1/t$ is $(s-1)/u=1+V/u$, and the variance of $t^2$ is $s^2V$. This proves \eqref{q2:V4}.

We apply \eqref{q2:V3} first to a row where $f$ is largest and then to all rows at once. Fix $i$ with $f_i=m$, so $d_i=d_m=P+bx/m$. Apply Cauchy's inequality to the centered row $D_{ij}-d_m$ and $f_j^2-A$. By~\eqref{q2:V2}~and~\eqref{q2:V3},
\[
 b^2\left[\frac Am-\frac{1+m}2\right]^2
 \le(\E_j[D_{ij}^2]-d_m^2)w\le d_m\left(\frac23-d_m\right)Vs^2 ,
\]
where the last bound uses \eqref{q2:V4}. Here $A/m-(1+m)/2=-x[(3+x)/2-y]/m$. Also $d_m\ge D_*\coloneqq 1/2+\beta x/m$, and $d(2/3-d)$ decreases for $d\ge1/2$. Multiplying by $m^2/x$ and using $V=xy$ yields
\begin{equation}\label{q2:V5}
 \beta^2x\left[\frac{3+x}{2}-y\right]^2
 \le D_*\left(\frac23-D_*\right)\,y s^2m^2 .
\end{equation}

For the second constraint, center all rows and columns by setting $D^0_{ij}\coloneqq D_{ij}-d_i-d_j+p_\Lambda$. Its row and column means vanish, so
\[
 \E_{i,j}\big[(D^0_{ij})^2\big]=\sigma_2-p_\Lambda^2-2\operatorname{Var}(d).
\]
Since $\E[f^2-A]=0$, applying $D^0$ to $f^2-A$ centers the right side of \eqref{q2:V3}. Substituting $b/f_i=P+b-d_i$~gives
\[
 [D^0(f^2-A)]_i=-A(d_i-p_\Lambda)-\frac b2(f_i-1).
\]
Square and average. Using $\operatorname{Cov}(d,f)=g$ on the left and Cauchy's inequality and \eqref{q2:V2} on the right gives
\[
 \frac{b^2V}4+bAg+A^2\operatorname{Var}(d)
 \le \E_{i,j}\big[(D^0_{ij})^2\big] w
 \le \left(\frac{4p_\Lambda}7-p_\Lambda^2-2\operatorname{Var}(d)\right)w .
\]
By $\operatorname{Var}(d)\ge g^2/V$ and \eqref{q2:V4}, the left side is at least $V(b/2+Ag/V)^2\ge b^2V(1/2+A/u)^2$. Use $w\le Vs^2$ on the right and divide by $Vs^2$ to get
\[
 0\le \frac{4(P-g)}7-(P-g)^2-\frac{2g^2}V
       -\frac{b^2}{s^2}\left(\frac12+\frac A u\right)^2 .
\]
As $1/2\le P\le0.50072$, the first three terms satisfy
\[
 \frac{4P}7-P^2+\left(2P-\frac47\right)g-\left(1+\frac2V\right)g^2
 \le\frac1{28}+0.431g-\left(1+\frac2V\right)g^2 .
\]
For $g\ge\beta V/u$ the derivative of the right side is at most $0.431-4\beta/u\le0.431-4\beta/2.33<0$. We can therefore use $g\ge bV/u\ge\beta V/u$ from \eqref{q2:V4} and $b\ge\beta$ to obtain
\begin{equation}\label{q2:V6}
 0\le\frac1{28}+\frac{0.431\beta V}u
        -\frac{\beta^2(V^2+2V)}{u^2}
        -\frac{\beta^2}{s^2}\left(\frac12+\frac{1+V}u\right)^2 .
\end{equation}

To see that the constraints are incompatible, subdivide $[0,1.33]\times[0,0.64]$ into rectangles. On each rectangle \field{check\_variance.py} uses rational endpoint bounds to rule out \eqref{q2:V5} or to show that the right side of \eqref{q2:V6} is negative. Bisecting a longest side when neither test succeeds gives a cover by $307+352$ rectangles, as detailed in Section~S5.2. Letting $\epsilon\downarrow0$ proves \eqref{q2:V1}.

\subsection{Variance and single replacements}\label{q2:s8}
We now let $f$ vary over frames. When we sum the seven variance bounds from \eqref{q2:V1}, a pair of replacements that cannot be made together incurs a loss in \eqref{q2:T3}. Counting changes of eligibility in both directions gives a compensating term in \eqref{q2:T7}.

We give the argument for both the exact degrees in \eqref{finite} and the nearly constant degrees needed in \cref{sec:stability}. Let $\mu$ be any positive probability vector on the vertices of a finite $J_4$-free $3$-graph admitting a frame. Use the conditional law $\sigma$ of \cref{q2:s6}. Take $1/2\le P\le0.50071$ and let $W$ be the edge indicator with full diagonal either $P$ or zero. Assume $W(\lambda,\lambda,\lambda)\le P$ for every probability vector $\lambda$, and write $\omega\coloneqq\max_x|W(x,\mu,\mu)-P|$.

Identify $I$ with $\{1,\ldots,7\}$ by binary expansion, so $+$ denotes addition in $\mathbb F_2^3$. A frame $T=(t_i)_{i\in I}$ has distinct entries and contains every triple of distinct indices with nonzero sum. These triples already give twelve edges in each link, so there can be no others. Thus $\sigma(T)$ is proportional to $\prod_i\mu(t_i)$ on the set of frames. Put $b\coloneqq 147/500$.

Write $U\coloneqq\bigcup_i X_i(T)$ and $B\coloneqq V\setminus U$, so $\mu(U)=s=\sum_i m_i$ and $\mu(B)=g$. To decide which entry a vertex $y$ can replace, consider its \emph{profile} $R_y(T)$, the graph on $I$ in which $ij$ is an edge if and only if $\{y,t_i,t_j\}\in H$.
In the link of $t_i$, the other six representatives form a complete tripartite graph with parts $\{t_j,t_{i+j}\}$. Hence $N_{R_y(T)}(i)$ misses both entries of some pair $\{j,i+j\}$. Otherwise $y$ and one neighbor from each part would form a $K_4$ in that link. This restriction also holds for a representative $y$, directly from the frame pattern.

Call a graph satisfying all seven restrictions \emph{admissible}. The program \field{trans\_check.py} chooses one missed pair at each position and takes every subset of the edges allowed at both ends. It finds $105\,368$ admissible graphs. All have at most $12$ edges, with equality exactly for
\[
P_k\coloneqq\{ij\colon k\notin\{i,j,i+j\}\}\quad(k\in I).
\]
Call these seven profiles \emph{full} and the others \emph{bad}. A vertex $y$ is eligible to replace $t_k$ precisely when $R_y(T)$ contains all twelve edges of $P_k$. The edge bound forces $R_y(T)=P_k$ in this case. Since $k$ is the unique isolated vertex of $P_k$, the profile determines the class of every eligible vertex. The remaining vertices, those in $B$, have bad profiles.

For $T'=T^{i\gets x}$ define a measure $\rho$ on replacements by
\[
\int F\dd\rho=\int\dd\sigma(T)\sum_i\int_{X_i(T)} F(T,T',i,x)\dd\mu(x).
\]
This measure gives equal weight to the two directions of a replacement, since interchanging $x$ and $t_i$ leaves the product of their weights unchanged. We include the choice $x=t_i$. Define
\[
\mathcal L_i f(T)\coloneqq \int_{X_i}(f(T)-f(T'))\dd\mu(x),\qquad
 \mathcal L\coloneqq \sum_i\mathcal L_i .
\]
The frames agreeing outside position $i$ form a fiber. One replacement takes us from any frame in this fiber to any other. Since $X_i$ depends only on those six entries, the conditional law of $t_i$ is $\lambda_i\coloneqq \mu|_{X_i}/m_i$. Writing $\E_i$ for this conditional expectation, we have $\mathcal L_i=m_i(\mathrm{Id}-\E_i)$. Thus $\mathcal L_i$ is self-adjoint and positive semidefinite on $L^2(\sigma)$. Two independent draws from $\lambda_i$ give
\[
\|\mathcal L_i f\|_2^2=\E_\sigma\big[m_i^2\operatorname{Var}_{\lambda_i}(f)\big]
 =\frac12\int_{\text{position }i}m_i(f(T)-f(T'))^2\dd\rho .
\]
Here and below, on a fiber $f(x)$ means $f(T^{i\gets x})$.

The mass lost in a replacement is $\ell(T,T')\coloneqq \mu(U(T)\setminus U(T'))$. A vertex that remains eligible must stay in its old class. Indeed, deleting position $i$ from the profile leaves a graph $P_j-i$ that determines $j$. It has twelve edges if $j=i$ and otherwise has eight edges with $j$ as its unique isolated vertex. The class $X_i$ itself is unchanged. It follows that
\[
 \ell(T,T')=\sum_{j\ne i}\mu\{y\in X_j(T)\colon T^{i\gets x,j\gets y}\text{ is not a frame}\}.
\]
\paragraph{Two replacements.} The mixed terms in $\|\mathcal L f\|_2^2$ need not be positive. We show that only incompatible replacements can give a negative contribution after averaging. More precisely,
\begin{equation}
\sum_i\|\mathcal L_i f\|_2^2\le
 \|\mathcal L f\|_2^2+
 \int \ell(T,T')(f(T)-f(T'))^2\dd\rho .\label{q2:T1}
\end{equation}
To prove \eqref{q2:T1}, fix $i<j$ and integrate over $x\in X_i(T)$ and $y\in X_j(T)$ using the unnormalized restrictions of $\mu$. Write $a\coloneqq f(T)$, $d\coloneqq f(T^{i\gets x})$ and $e\coloneqq f(T^{j\gets y})$.
The mixed term $2\langle\mathcal L_i f,\mathcal L_j f\rangle$ is the integral of $2(a-d)(a-e)$ over these choices and $T$. If the two changes together give a frame, put $z\coloneqq f(T^{i\gets x,j\gets y})$. See \cref{fig:corners} for the two possibilities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,pt/.style={circle,draw=accent,fill=white,inner sep=1pt,minimum size=5.3mm},edge/.style={line width=.8pt,accent}]
\foreach \x in {0,6.6}{
 \begin{scope}[xshift=\x cm]
 \draw[edge] (0,0)--(0,1.55) node[midway,left] {$j\gets y$} --(3.05,1.55) node[midway,above] {$i\gets x$};
 \node[pt] at (0,1.55) {$a$};
 \node[pt] at (3.05,1.55) {$d$};
 \node[pt] at (0,0) {$e$};
 \end{scope}
}
\draw[edge] (0.27,0)--(3.05,0)--(3.05,1.28);
\node[pt] at (3.05,0) {$z$};
\draw[dashed,ink!55,thick] (6.87,0)--(9.65,0)--(9.65,1.28);
\draw[red!55!black,very thick] (9.52,-.13)--(9.78,.13) (9.52,.13)--(9.78,-.13);
\node at (1.525,-.64) {Both changes are possible together};
\node at (8.125,-.64) {The fourth frame is missing};
\end{tikzpicture}
\caption{Two changes to a Fano frame. Each circle gives the value of $f$ on the resulting frame. Only the left configuration allows averaging over four starting corners.}\label{fig:corners}
\end{figure}

When the fourth corner exists, the product measure gives equal weight to each choice of starting corner, since it contains the factors $\mu(t_i)\mu(x)\mu(t_j)\mu(y)$. Averaging the mixed term over all four choices gives
\[
 \frac12\big[(a-d)(a-e)+(d-a)(d-z)+(e-a)(e-z)+(z-d)(z-e)\big]
 =\frac12(a-d-e+z)^2\ge0 .
\]
If the fourth corner is missing, use $2(a-d)(a-e)\ge-(a-d)^2-(a-e)^2$. For a fixed change $T\to T'$ at $i$, the total weight of failed changes at $j\ne i$ is exactly $\ell(T,T')$. Summing over unordered pairs of positions proves \eqref{q2:T1}. There is no correction for repeated draws, since a change that leaves $T$ fixed has zero increment.

Write $E_i(T)\coloneqq W(t_i,\mu|_{X_i},\mu|_{X_i})-Pm_i^2$ for the excess contribution of $X_i^2$ to the degree of $t_i$. Apply \eqref{q2:V1} to $W$ with the conditional law $\lambda_i$, even if $X_i$ is a singleton. Multiplying by $m_i^2$ and averaging gives $\E_\sigma[f^2E_i]\le b\E_\sigma[m_i^2\operatorname{Var}_{\lambda_i}(f)]=b\|\mathcal L_i f\|_2^2$. Summing and using \eqref{q2:T1} yields
\begin{equation}
\E_\sigma\Big[f^2\sum_i E_i\Big]
 \le b\|\mathcal L f\|_2^2+b\int\ell(T,T')(f(T)-f(T'))^2\dd\rho .\label{q2:T3}
\end{equation}

\paragraph{Changes of profile.} We now recover the loss term in \eqref{q2:T3}. Fix a replacement $T'=T^{i\gets x}$ and follow the profile of a vertex $y$. A change from a full profile to a bad one contributes to $\ell(T,T')$. To compare the two directions of such a change, we assign three kinds of weights to a bad profile $X$. The numbers $c_i(X)$ enter the degree identity in \cref{q2:s10}, $h_X$ weights the change in $f$, and $r_i(X)$ controls a link on a fiber. For full profiles put $h_X=0$. Write $\delta_X\coloneqq12-|X|$, where $|X|$ counts edges.

The table \field{trans\_top.json} assigns these weights to $744$ orbits of bad profiles under the linear automorphisms of $\mathbb F_2^3$. The weights respect the action on the seven coordinates. Put $X\coloneqq R_y(T)$, $Y\coloneqq R_y(T')$ and $A\coloneqq \one_{\{\{t_i,x,y\}\in H\}}$. Then $X-i=Y-i$. If $A=1$, the set $N_X(i)\cap N_Y(i)$ is independent in this common graph, since an edge there together with $t_i,x$ would form a $K_4$ in the link of $y$.

The contribution of $y$ to a directed replacement will be
\[
j_y(T,T')\coloneqq 
 \begin{cases}
  2(\delta_X-\delta_Y+A)-c_i(X),&X\text{ bad},\\
  -\delta_Y+A,&X\text{ full},\ Y\text{ bad},\\
  0,&X,Y\text{ full}.
 \end{cases}
\]
If $X$ is bad, $y$ cannot replace any entry of $T$, so the degree sum counts both orders of $x,y$ with the replacement by $x$. This accounts for the factor of two. We now pair the two directions of the replacement, writing $u\coloneqq f(T)$ and $v\coloneqq f(T')$ for $f\ge0$.

If $X$ is bad and $Y$ is full, the weights give
\begin{equation}
u^2j_y(T,T')+v^2j_y(T',T)+b(u-v)^2\le 2h_Xu(u-v).\label{q2:T4}
\end{equation}
If both profiles are bad, they give
\begin{equation}
u^2j_y(T,T')+v^2j_y(T',T)
 \le 2h_Xu(u-v)+2h_Yv(v-u)+(4A-r_i(X)-r_i(Y))uv .\label{q2:T5}
\end{equation}
For either inequality, fix a bad profile up to symmetry and vary the six incidences at $i$. It suffices to test the largest $A$ allowed by the independence condition, since decreasing $A$ by one increases the right side minus the left by $2u^2+v^2$ in \eqref{q2:T4} and by $2(u-v)^2$ in \eqref{q2:T5}. The remaining test is nonnegativity of a binary quadratic form for $u,v\ge0$. The program \field{trans\_check.py} verifies these tests and $0\le r_i(X)\le c_i(X)$.

It remains to average the last term in \eqref{q2:T5}. Fix $y$ and the six entries other than $i$. Retain the entries $a$ at $i$ for which $R_y(T^{i\gets a})$ is bad, and give each such $a$ weight $\mu(a)f(T^{i\gets a})$. If the total is zero the term vanishes. Otherwise normalize these weights to probabilities $p_a$. Put $A_{ad}\coloneqq \one_{\{\{y,a,d\}\in H\}}$. The table gives
\begin{equation}
2\sum_{a,d}p_ap_d A_{ad}\le\sum_a p_a r_a,\qquad
 r_a\coloneqq r_i(R_y(T^{i\gets a})).\label{q2:T6}
\end{equation}
Indeed, maximize the difference over all probability weights and choose a maximizer of minimum support. A transfer between nonadjacent entries changes the difference affinely. Thus the support is a clique in the link of $y$, of size at most three. On a clique an interior maximum requires $4p_a+r_a$ to be constant. The checker tests these weights for each possible clique. Two neighborhoods at $i$ must intersect in an independent set, and three must have empty intersection, since a common neighbor would complete a $K_4$. Section~S5.3 gives the finite comparisons.

On the fiber the two entries have joint weight proportional to $\mu(a)\mu(d)$. Thus \eqref{q2:T6} gives $\sum_{a,d}p_ap_d(4A_{ad}-r_a-r_d)\le0$, so the last term in \eqref{q2:T5} has nonpositive integral. Set
\[
 J(T,T')\coloneqq \int j_y(T,T')\dd\mu(y),\qquad
 H_*(T)\coloneqq \int_B h_{R_y(T)}\dd\mu(y).
\]
For each $y$, use \eqref{q2:T4} when exactly one profile is full and \eqref{q2:T5} when both are bad. Two full profiles contribute zero. Each inequality already includes both directions of the replacement, so we divide by two before integrating against $\dd\mu(y)\dd\rho$. The extra term on the left of \eqref{q2:T4} then contributes $\tfrac b2(\ell(T,T')+\ell(T',T))(u-v)^2$ after integration over $y$. By symmetry of $\rho$ the two losses have equal integrals. Recalling the definition of $\mathcal L$, we obtain
\begin{equation}
\int f(T)^2J(T,T')\dd\rho + b\int\ell(T,T')(f(T)-f(T'))^2\dd\rho
 \le 2\E_\sigma[H_* f\,\mathcal L f] .\label{q2:T7}
\end{equation}

\subsection{The degree sum and the equality case}\label{q2:s10}
We sum the degrees of the seven representatives, grouping each ordered pair by the classes of its endpoints. Pairs in one class give $E_i$ in \eqref{q2:T3}. Pairs in distinct classes and pairs with just one vertex in $B$ give $J(T,T')$ in \eqref{q2:T7}. The loss in the first estimate then cancels the gain in the second. Pairs in $B^2$ require a separate bound.

First separate the average contribution of a bad profile $X$ from its dependence on the position $i$. Set
\[
 b_i(X)\coloneqq 2\deg_X(i)+c_i(X),\qquad C_i(X)\coloneqq b_i(X)-\frac17\sum_j b_j(X),\qquad L_X\coloneqq 49-\sum_i b_i(X).
\]
Write $\mathbf C(X)\coloneqq(C_i(X))_{i\in I}$. Since $\sum_i\deg_X(i)=2(12-\delta_X)$, we have $L_X=1+4\delta_X-\sum_i c_i(X)$. The table verifies $20L_X\ge\min(9h_X,13)>0$. Integrate over $B$ and set
\[
\Lambda\coloneqq \int_B L_{R_y}\dd\mu(y),\qquad
 a_i\coloneqq \int_B C_i(R_y)\dd\mu(y),\qquad
 Q\coloneqq \frac72\sum_i\left(m_i-\frac{s+a_i}7\right)^2.
\]
The square $Q$ measures the imbalance of the classes after the correction $a_i$ for ineligible vertices. To count pairs of such vertices, average over independent draws $y,z$ from $B$ with its normalized law. Put
\[
 D_B\coloneqq \E_{y,z\mid B}\Big[\sum_i W(t_i,y,z)\Big],\qquad
 Z(B)\coloneqq 7\left(D_B-\frac72\right)+\frac12\|\E_{y\mid B}[\mathbf C(R_y)]\|^2,\qquad
 D\coloneqq \frac{s\Lambda-g^2 Z(B)}7 .
\]
At $g=0$ we interpret the conditional terms multiplied by $g^2$ as zero.

First take $x,y\in X_i$. In $T'=T^{i\gets x}$ the profile of $y$ is $P_i$, which isolates $i$. Thus no representative other than $t_i$ gives an edge with $x,y$. Integrating over $X_i^2$ gives $Pm_i^2+E_i$ by the definition of $E_i$, including the contribution at $x=y=t_i$.

Next take $x\in X_i$ and $y\notin X_i$. As before, put $X=R_y(T)$, $Y=R_y(T')$ and $A=\one_{\{\{t_i,x,y\}\in H\}}$. No full diagonal occurs. The six unchanged representatives contribute $\deg_Y(i)$, so
\[
 \sum_j W(t_j,x,y)=\deg_Y(i)+A,\qquad \deg_Y(i)-\deg_X(i)=\delta_X-\delta_Y .
\]
If $y\in X_k$ with $k\ne i$, then $X=P_k$ and $\deg_X(i)=4$. If $Y$ is full, it too equals $P_k$ and $A=0$, since the four common neighbors contain an edge of $P_k-i$. If $Y$ is bad, then $\deg_Y(i)=4-\delta_Y$. Thus in either case the sum is $4+j_y(T,T')$.

Finally, if $y\in B$, we count both orders of $x,y$ together. The definition of $j_y$ gives
\[
 2(\deg_Y(i)+A)=2\deg_X(i)+c_i(X)+j_y(T,T')=b_i(X)+j_y(T,T') .
\]
Pairs in $B^2$ contribute $g^2D_B$.

Since $\sum_{i\ne k}m_i m_k=s^2-\sum_i m_i^2$, adding all contributions gives
\[
\sum_i W(t_i,\mu,\mu)=4s^2-(4-P)\sum_i m_i^2
  +\sum_i m_i\int_B b_i(R_y)\dd\mu(y)+g^2 D_B
  +\sum_i E_i +\sum_i\int_{X_i}J(T,T^{i\gets x})\dd\mu(x).
\]
The definition of $C_i$ gives $\int_B b_i(R_y)\dd\mu(y)=7g-\Lambda/7+a_i$. Put $d_i\coloneqq m_i-s/7$. Since $\sum a_i=\sum d_i=0$, completing the square gives
\[
 -\frac72\sum_i m_i^2+\sum_i m_i a_i
 =-\frac{s^2}2-Q+\frac1{14}\sum_i a_i^2 .
\]
Now $\sum_i a_i^2=g^2\|\E_{y\mid B}[\mathbf C(R_y)]\|^2$ and $s^2+2sg=1-g^2$. In particular
\[
 \frac72s^2+7sg-\frac{s\Lambda}7+g^2D_B+\frac1{14}\sum_i a_i^2
 =\frac72-\frac{s\Lambda-g^2Z(B)}7=\frac72-D .
\]
Since the sum of the seven degrees is at least $7P-7\omega$, separating $4-P=7/2-(P-1/2)$ gives
\begin{equation}\label{q2:degrees}
 \left(P-\frac12\right)\left(7-\sum_i m_i^2\right)+D+Q
 \le\sum_i E_i+\sum_i\int_{X_i}J(T,T^{i\gets x})\dd\mu(x)+7\omega .
\end{equation}
Multiply \eqref{q2:degrees} by $f^2$ and average over $\sigma$. The term with $J$ becomes $\int f(T)^2J(T,T')\dd\rho$. Adding \eqref{q2:T3} and \eqref{q2:T7} cancels the two integrals involving $\ell(T,T')$. Since $\sum_i m_i^2\le1$ and $P\ge1/2$, every $f\ge0$ satisfies
\begin{equation}\label{q2:T8}
 \E_\sigma\!\left[f^2\big(6(P-1/2)+D+Q-7\omega\big)\right]
 \le 2\E_\sigma[H_* f\,\mathcal L f]+b\|\mathcal L f\|_2^2 .
\end{equation}

\paragraph{Pairs in $B$.} In \eqref{q2:T8} the square $Q$ is nonnegative, but $D$ may have either sign. To bound $D$ from below we need an upper bound on $Z(B)$, hence on the number of links containing a given pair from $B$. For two bad profiles $X,Y$, let $\alpha(X,Y)$ be the largest size of a set $J\subseteq I$ such that $X[J]$ and $Y[J]$ are triangle-free and $N_X(i)\cap N_Y(i)$ is independent in $P_i$ for every $i\in J$.

For $y,z\in B$ with profiles $X,Y$, take $J\coloneqq \{i\colon t_iyz\in H\}$. A triangle in $X[J]$ or $Y[J]$ would extend to a $K_4$ in the link of $y$ or $z$. An edge of $P_i$ in the common neighborhood would give a $K_4$ in the link of $t_i$. When $y=z$ the set is empty and $W(t_i,y,y)=0$, since $t_i\notin B$. Thus $\sum_iW(t_i,y,z)=|J|\le\alpha(X,Y)$.

We seek a bound in terms of $g/s$, whose average we control by \eqref{needed}. Fix $a=3/175$, $k=36$ and $t=9/10$. Put $R\coloneqq1+k(g/s-a)>0$. We will prove $H_*^2+bD\ge H_*^2/R$ by separating the contributions of $X$ and $Y$. For each bad profile put
\[
u_X\coloneqq \frac{7h_X^2}{b},\qquad v_X\coloneqq \frac{7(2th_X-t^2)}{b} .
\]
Both are positive by the table bound $h_X\ge 7/10$. For $u,\ell>0$ set
\[
F(u,\ell)\coloneqq u-\frac{(\sqrt u-\sqrt{k\ell})_+^2}{1-ka}.
\]
Define
\[
B_X\coloneqq \min\left\{F(v_X,L_X),\
 \begin{cases}
 \frac{L_X}a & \text{if }L_X\ge ka^2u_X,\\
 F(u_X,L_X)&\text{otherwise}.
 \end{cases}\right\} .
\]
The program \field{trans\_zcheck.py} establishes the following inequality for all labeled pairs of bad profiles.
\begin{equation}
\mathbf C(X)\cdot \mathbf C(Y)+14\alpha(X,Y)-49\le B_X+B_Y .\label{q2:T9}
\end{equation}
Average \eqref{q2:T9} over two independent draws from $B$. The mean of $\mathbf C(X)\cdot \mathbf C(Y)$ is $\|\E_{y\mid B}[\mathbf C(R_y)]\|^2$ and the mean of $\alpha(X,Y)$ is at least $D_B$. Hence
\[
 2Z(B)=\|\E_{y\mid B}[\mathbf C(R_y)]\|^2+14D_B-49\le2\E_{y\mid B}[B_{R_y(T)}],
\]
or equivalently
\begin{equation}
Z(B)\le\E_{y\mid B}[B_{R_y(T)}] .\label{q2:T10}
\end{equation}
For \eqref{q2:T9} the program rounds $\sqrt u$ up and $\sqrt{k\ell}$ down to obtain a lower bound for $F$. It bounds the scalar product by rearrangement and $\alpha$ by the smaller of the two maximum sizes of induced triangle-free subgraphs. When these bounds do not suffice, it fixes the first profile and tests the labelings of the second explicitly. Section~S5.4 gives the details.

Suppose $g>0$ and put $x\coloneqq g/s$, $\bar h\coloneqq H_*/g$ and $\bar L\coloneqq \Lambda/g$. To see why $F$ occurs in $B_X$, write $A\coloneqq 1-ka>0$. By Cauchy's inequality,
\[
 \frac{u}{A+kx}
 \le\frac{(\sqrt{k\ell}+(\sqrt u-\sqrt{k\ell})_+)^2}{A+kx}
 \le \frac{\ell}{x}+\frac{(\sqrt u-\sqrt{k\ell})_+^2}{A}.
\]
Thus $\ell/x+u(1-1/(A+kx))\ge F(u,\ell)$. If $0<x\le a$ and $\ell\ge ka^2u$, we also have
\[
 \frac{\ell}{x}+u\left(1-\frac1{A+kx}\right)-\frac{\ell}{a}
 =(a-x)\left(\frac{\ell}{ax}-\frac{ku}{A+kx}\right)\ge0 ,
\]
since $A+kx\ge x/a$.

The two bounds defining $B_X$ correspond to the two possible signs of the coefficient of $u$ in the function above. For $x\ge a$ the factor $1-1/(1+k(x-a))$ is nonnegative. We therefore use $B_X\le F(v_X,L_X)$ and $\E_{y\mid B}[v_X]=7(2t\bar h-t^2)/b\le7\bar h^2/b$. For $0<x<a$ the factor is negative. Here we use the second bound in the definition of $B_X$, which applies on $(0,a]$, and $\E_{y\mid B}[u_X]=7\E_{y\mid B}[h_X^2]/b\ge7\bar h^2/b$. In either~case~\eqref{q2:T10}~gives
\[
Z(B)\le\frac{\bar L}{x}
       +\frac{7\bar h^2}{b}\left(1-\frac1{1+k(x-a)}\right).
\]
Since $R=1+k(x-a)$, multiplying the bound on $Z(B)$ by $bg^2/7$ and using $g^2\bar L/x=s\Lambda$ gives
\[
 \frac{bg^2}7Z(B)\le\frac{bs\Lambda}7+H_*^2\left(1-\frac1R\right).
\]
Since $D=(s\Lambda-g^2Z(B))/7$, this is equivalent to
\begin{equation}\label{q2:T11}
 H_*^2+bD\ge\frac{H_*^2}{R}.
\end{equation}
At $g=0$ both sides vanish.

\paragraph{Choosing a frame.} Write $\E$ and $\|\cdot\|_r$ for expectation and norms under $\sigma$. Draw a vertex with law $\mu$ and make the corresponding replacement if it is eligible, keeping the frame otherwise. The transition operator $K=\mathrm{Id}-\mathcal L$ is reversible by \cref{q2:s8}. Thus $Kg$ and $K^2g$ are the expected weights of the ineligible vertices after one and two steps, respectively.

Set $A\coloneqq b\mathcal L+H_*$, where $H_*$ acts by multiplication. Multiplying \eqref{q2:T8} by $b$ and completing the square gives, for $0\le f\le1$,
\begin{equation}\label{q2:test}
 \frac{(\E[H_* f])^2}{\E[R]}+b\E\!\left[f^2\big(6(P-1/2)+Q\big)\right]
 \le \|Af\|_2^2+7b\omega .
\end{equation}
Indeed, \eqref{q2:T11} and Cauchy's inequality give
$\E[f^2(H_*^2+bD)]\ge\E[f^2H_*^2/R]\ge(\E[H_*f])^2/\E[R]$.

To exploit \eqref{q2:test}, we need $\|Af\|_2$ small while $\E[f]$ stays bounded away from zero. Suppose $\E[R]\le1-\chi$ for some $0<\chi<1$. For $u>0$ with $7b\omega\le\chi u^2/2$, solve
\[
 (A+u\,\mathrm{Id})f=u\one .
\]
The operator on the left is positive definite. At a minimum of $f$ we have $\mathcal L f\le0$ and at a maximum $\mathcal L f\ge0$, so $0<f\le1$. Averaging gives $\E[H_* f]=u(1-\E[f])$. Since $\|Af\|_2\le u$, \eqref{q2:test} yields
\[
 \frac{(1-\E[f])^2}{1-\chi}
 +\frac b{u^2}\E\!\left[f^2\big(6(P-1/2)+Q\big)\right]\le1+\chi/2 .
\]
Thus $\E[f]\ge1-\sqrt{(1-\chi)(1+\chi/2)}>0$. By Cauchy's inequality, $\sqrt{P-1/2}=O_\chi(u)$ and $\E[f\sqrt Q]=O(u)$. Since $H_*\ge0.7g$, we also have $\E[fg]=O(u)$. The equation gives $b(Kf-f)=H_*f-u(1-f)$, so $\|Kf-f\|_1\le2u/b$. By reversibility and contraction in $L^1$, for $j=1,2$,
\[
 \E[fK^jg]=\E[(K^jf)g]\le\E[fg]+2ju/b=O(u).
\]
Averaging with weights proportional to $f$ now gives a frame with
\begin{equation}\label{q2:frame}
 g+\sqrt Q+Kg+K^2g=O_\chi(u).
\end{equation}
As $a_i=O(g)$ in the definition of $Q$, each $m_i=1/7+O_\chi(u)$.

We can now test triples by the two replacements described at the start of the section. Draw three vertices independently from $\mu$. If all are eligible and at least two labels occur, order them as $x,y,z$ with the first two labels distinct. Insert $x$ and then $y$. If $y,z$ remain eligible after the first step and $z$ after the second, their labels are unchanged by \cref{q2:s8}. The profile of $z$ then decides the triple correctly, even if two labels agree. For each fixed order, without conditioning on labels, the chance that $y$ or $z$ is ineligible after the first step is at most $2Kg$, and that for $z$ after the second is $K^2g$. Summing over the six orders and assigning ineligible vertices arbitrarily, the probability of disagreement on triples meeting several classes is at most $3g+6(2Kg+K^2g)$.

In the original problem $\omega=0$ by \eqref{finite} and $\E[R]<1$ by \eqref{needed}. Fix $\chi=1-\E[R]$ and let $u\downarrow0$. Then $P=1/2$. There are only finitely many frames, so one has zero left side in \eqref{q2:frame}. Its classes have weight $1/7$, and every triple meeting several classes follows the Fano complement since each vertex has positive weight. This is the first partition needed in \cref{sec:equality}.

\section{Equality and the recovery of a projective plane}\label{sec:equality}

For \cref{thm:induced} it suffices to find one set of $m$ vertices spanning $M_q$ edges. Equality in \cref{thm:weighted} gives more. We will partition the positive support into $m$ classes so that every choice of representatives yields the same labeled plane.

\begin{proof}[Proof of \cref{thm:weighted}]
We may assume that $H$ has an edge and some weight is positive. For $q\ge7$, \cref{sec:links} proves \cref{prop:link}, so \eqref{eq:master} gives $P\le p_0$ in the range \eqref{eq:window}. Outside it $P<c-\eps<p_0$. For $2\le q\le6$ the bound follows from \cref{sec:q45,sec:q3,sec:q2}, with $P<9/11-10^{-6}$ at order six.

By homogeneity normalize the weights to sum to one and omit zero weights. Now \eqref{eq:ratio} gives \eqref{eq:weighted}, including the improved coefficient at order six. If equality holds with at least two positive weights, then $P=p_0$, the normalized weights attain the maximum, and $q\ne6$.

It suffices to find $m$ classes of weight $\rho=1/m$ with no edge meeting exactly two classes. Indeed, triples within classes contribute at most $mp_0\rho^3$ by \eqref{eq:opt}. Choose one representative independently from each class according to its conditional weights. For the induced $3$-graph $J$ on the labels, \eqref{eq:representatives} gives
\[
 p_0(1-m\rho^3)\le 6\rho^3\E[|J|]\le6\rho^3 M_q=p_0(1-m\rho^3).
\]
Hence \eqref{eq:fixedplane} with $\delta=0$ gives the same plane for every choice of representatives, since each choice has positive probability. This determines all triples meeting more than one class.

For $q\ge7$, equality in \eqref{eq:master} gives $Z=D=H=\zeta=0$ in the notation of \cref{sec:four}, where $H$ denotes the average weight of the mixed pairs. Since $f_{zx}\le R$, \eqref{q7:trans} implies
\[
 (h_*-4R)N\le 4\int R_{zx}f_{zx}\ell_{zx}\dd z\dd x+R\zeta\le4RH+R\zeta=0.
\]
As $h_*>4R$, we get $N=0$. Every point has positive weight, so closeness is transitive. It is also symmetric and reflexive. Its classes have weight $\rho$ by $Z=0$. The equality $H=0$ rules out edges meeting exactly two classes.

For $q=4,5$ we have $\theta=1$ and $Z=P_{\rm col}=0$ in \cref{sec:q45}, which gives both properties. For $q=2$ we obtained the partition directly in \cref{q2:s10}.

For $q=3$, \cref{sec:q3} gives the partition on words of length $k$. Indeed, at $P=p_0$ the strict bound \eqref{q3:first} still gives \eqref{q3:outside}, so $\Phi\ge\rho$ in \eqref{q3:conclusion} forces $Z=P_{\rm col}=D=0$. The representative argument above therefore gives a plane on the thirteen classes of $H_k$.

By \cref{lem:weights} every letter has weight at most $1/13$. Two words with the same first letter therefore have codegree at most $1/13$, whereas words in different classes have codegree $9/13$. Thus the first letter determines the class. This gives the required partition of the letters, since their weights are the first-coordinate probabilities and distinct first letters decide the triple.

In all cases triples from three distinct classes contribute $p_0(1-m\rho^3)$ to $\int W=p_0$. Each of the $m$ classes contributes at most $p_0\rho^3$ by \eqref{eq:opt}, so all attain this bound. After normalization, every nonsingleton class therefore gives equality in \eqref{eq:weighted} on a smaller support. Induction gives the claimed recursion. Conversely, the same calculation starting at the singletons proves equality for every such construction.
\end{proof}

\begin{proof}[Proof of \cref{thm:induced}]
Write $\mathcal H$ for the given $3$-graph. It has an edge by the density assumption. Taking uniform weights in \eqref{eq:ratio} and applying \cref{thm:weighted} to a maximizing distribution $\mu$, we obtain
\begin{equation}\label{eq:gap}
 0\le\Delta\coloneqq p_0-P\le\frac1{10^7m^4}.
\end{equation}
For $q=4,5$ the rounding argument in \cref{q6:round} gives the required copy. For $q=6$ the bound $P<9/11-10^{-6}$ contradicts \eqref{eq:gap}.

\emph{Orders two and three.} We first find the desired copy on infinite words and then recover it on the letters. Use $U$ from \cref{sec:words} without thinning. Every word has degree $P$, and \eqref{eq:set} holds with upper bound $p_0$ since $P\le p_0$. Thus only the terms using the degree identity at $p_0$ need an error estimate. Each such term, before multiplication by its coefficient, has absolute expectation at most $\Delta$.

For $q=2$, Section~S5.1 gives $\E[\Score(F)]\ge-8\Delta$. By \eqref{eq:gap}, $8\Delta<39\,069\,450/(105\cdot10^{12})$. The score bound preceding \eqref{eq:seven-score} therefore gives $f_7(U)>0$. By \cref{q2:s6} the seven words span the Fano complement.

For $q=3$ the first two certificates in \cref{q3:flag} apply unchanged. In the third, the total error in the unconditioned expectation is at most $475\Delta<2\cdot10^{-9}$, whereas the certified lower bound exceeds $8\cdot10^{-7}$ (Section~S4.2). Thus $\Pr[F]>0$ and \eqref{q3:weighted} still holds. The proof of \cref{q3:color} gives \eqref{q3:first} on infinite words with $M=M^{\rm rand}$, since $U$ takes values in $\{0,1\}$.

Here we need only one representative of each color, so we can stop before assigning final colors. By \eqref{q3:sizes} each color has active weight greater than $0.0748-0.0021=0.0727$. Draw one active word independently from each color and let $N$ count the missing template triples. Summing their missing probabilities gives $6(0.0727)^3\E[N]\le M$, since $M$ counts all six orders. Hence $\E[N]<0.023$. Some choice therefore contains all $234$ template triples, and \eqref{eq:representatives} excludes any further edges.

In either case consider the first coordinate at which the $m$ chosen words do not all agree. If two have the same letter there, all their $q^2$ completions have that letter. A pair with one such letter and one different letter then has at most $m-(q^2+2)-1<q^2$ completions, a contradiction. Thus the $m$ letters are distinct and induce the same $3$-graph in $\mathcal H$.

\emph{Orders at least seven.} Here $p_0-(c-\eps)$ is $10^{-7}$ for $q=7$ and $1/(10^4m)$ for $q\ge8$. Both exceed the upper bound on $\Delta$ in \eqref{eq:gap}, so \eqref{eq:window} holds. We will sample $m$ vertices whose links satisfy \cref{lem:plane}. The bound on $Z$ keeps us from running out of vertices and the bound on $D$ controls the errors in the sampled links.

For each $x$ take a partition of $S_x$ from \cref{lem:turan} applied to $G_x[S_x]$. Call an ordered triple $(x,y,z)$ \emph{bad} if $y,z\in S_x$ and $G_x(y,z)$ disagrees with the complete multipartite graph of this partition. The total weight of bad triples is at most $3D$.

Draw $X_1,\ldots,X_m$ successively from $\mu$, restricting each new choice to the vertices that are not close to any earlier choice. At step $j$, let
\[
 U_j\coloneqq \bigcap_{i<j}S_{X_i},\qquad U_1=\Omega,\qquad
 \kappa_j\coloneqq \frac{2m}{m-j+1}.
\]
If $\mu(U_j)<1/\kappa_j$, stop and declare failure. Otherwise draw $X_j$ from $\mu$ conditioned on $U_j$. These draws are distinct and every pair lies in $S$. For any history, the conditional probability that draw $j$ is made and gives $v$ is at most $\kappa_j\mu_v$. Consequently, for any $j_1<\cdots<j_a$ the probability of reaching all these positions and drawing prescribed vertices $v_1,\ldots,v_a$ there is at most $\prod_{i\in[a]}\kappa_{j_i}\mu_{v_i}$. This follows by conditioning first on the history up to draw $j_a-1$ and then working backwards.

If we stop at step $j$ before making the draw, the union bound gives
\[
 \frac{m-j+1}{2m}>\mu(U_j)
 \ge \frac{m-j+1}{m}-\sum_{i<j}|r_{X_i}-\rho|.
\]
Hence the sum of the errors over the draws made exceeds $1/(2m)$. Write $A_i$ for the event that draw $i$ is made, and count its error as zero off $A_i$. By Cauchy--Schwarz and the bound on the distribution at step $i$,
\[
  \E\big[\mathbf 1_{A_i}|r_{X_i}-\rho|\big]
   \le\Big(\E\big[\mathbf 1_{A_i}(r_{X_i}-\rho)^2\big]\Big)^{1/2}
   \le\sqrt{\kappa_i Z}.
\]
Using $\sum_{j\in[m]} j^{-1/2}\le2\sqrt m$ and then Markov's inequality, we get
\[
 \Pr[\text{failure}]\le2m\sum_{i\in[m]}\sqrt{\kappa_i Z}
 \le4\sqrt{2}\,m^2\sqrt Z\le\frac{4\sqrt{2}}{\sqrt{10^7}}<\frac1{100}.
\]
Here we used~\eqref{eq:near} and~\eqref{eq:gap}. Summing the joint probability bound over ordered triples of distinct positions shows that the probability of seeing any bad triple is at most
\[
  3D\left(\sum_{j\in[m]}\kappa_j\right)^3
   \le24Dm^3(1+\log m)^3\le96Dm^4\le\frac{96\cdot12000}{10^7}<\frac18 .
\]
Here we used $(1+\log x)^3/x\le27/\mathrm e^2<4$ for $x\ge1$.

To apply \cref{lem:plane} we also need an edge. Since $R<0.028$ by \cref{tab:parameters}, we have $\mu(U_j)\ge1-2R>1/2$ for $j\le3$. Hence the first three draws are always made. On triples with all pairs in $S$ their joint mass is at least the product mass under $\mu$, since each conditioning divides by a number at most one. The probability that they form an edge is therefore at least
\[
             \int W(x,y,z)S_{xy}S_{xz}S_{yz}\dd x\dd y\dd z
                      \ge P-3R\ge c-\eps-3R>\frac34 ,
\]
where we used $c\ge7/8$ and $\eps<0.031$. The probability of finishing with an edge and no bad triple is therefore at least $3/4-1/100-1/8>0$. On this event all sampled points distinct from $X_i$ lie in $S_{X_i}$, and the absence of bad triples makes the link of $X_i$ on the sample complete multipartite with at most $t$ parts. By \cref{lem:plane} the $m$ selected vertices induce $B(\mathcal P)$ for a plane $\mathcal P$ of order $q$.

Finally, if no plane exists, then $\ex(n,\JJ)<(p_0-1/(10^7m^4))(n^3-n)/6$ for $n\ge3$. Dividing by $\binom n3$ and letting $n\to\infty$ proves \eqref{eq:strict}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
For $n\ge3$, \eqref{eq:finite} gives $\ex(n,\JJ)/\binom n3\le p_0(n+1)/(n-2)$. Taking the limit and using \eqref{eq:elementary} proves \eqref{eq:main}. If a plane of order $q$ exists, \cref{sec:plane} gives $\pl(q+1)\ge p_0$. Otherwise \cref{thm:induced} gives $\pi(\JJ)<p_0$.
\end{proof}

\section{Qualitative stability}\label{sec:stability}

In the equality case every choice of representatives gave the same labeled plane. For stability we will find a partition for which this holds with probability $1-o(1)$. This will determine all but $o(n^3)$ triples meeting several classes. We can then repeat the argument inside each class.

Fix an order $q$ admitting a plane and write $p=p_0$. Let $\mathcal H$ range over $\JJ$-free $3$-graphs with $n=|V(\mathcal H)|\to\infty$ and $6|\mathcal H|/n^3\to p$.

We need classes of size $n/m+o(n)$ in the original $3$-graph. Since maximizing \eqref{eq:ratio} may discard many vertices, we use the uniform law $\mu$ on $V\coloneqq V(\mathcal H)$. For the ordinary edge indicator $W$, zero on repetitions, \cref{thm:weighted} gives
\begin{equation}\label{stab:variation}
 F(\nu)\coloneqq p\,\nu(V)^3-W(\nu,\nu,\nu)\ge0 \quad(\nu\ge0),
 \qquad F(\mu)=o(1).
\end{equation}
Put $d(x)\coloneqq W(x,\mu,\mu)$ and $a_x\coloneqq d(x)-p$. By \eqref{eq:degreeloss}, $\E[a_x^2]\le8F(\mu)/5$. Discard the vertices with $|a_x|>F(\mu)^{1/4}$. They number $o(n)$, so normalizing the uniform law on the remaining vertices changes each remaining degree by $o(1)$. Keeping the same notation, we have
\begin{equation}\label{stab:regular}
             \max_x|d(x)-p|=o(1).
\end{equation}

At a maximizing distribution, \cref{lem:weights} gives a pointwise bound on three codegrees. Here we can move weight to any two vertices, but we may need to draw it from a set of vertices to keep every weight nonnegative. This gives the following substitute for the second variation.

Put $h_{xy}\coloneqq W(x,y,\mu)$. For independent uniform $x,y,z$ write $a\coloneqq h_{xz}$, $b\coloneqq h_{yz}$ and $w\coloneqq h_{xy}$. For every fixed $\eps>0$, with probability $1-o(1)$ we have
\begin{equation}\label{stab:quadratic}
 p(\alpha+\beta-\gamma)^2-2\alpha\beta w+2\gamma(\alpha a+\beta b)\ge-\eps
 \qquad(0\le\alpha,\beta,\gamma\le1).
\end{equation}
To see this, fix the three coefficients and $x,y$. If the set $B$ of violating $z$ has weight at least a fixed $\tau>0$, put $\sigma\coloneqq \alpha\delta_x+\beta\delta_y-\gamma\mu(\,\cdot\mid B)$. For $0<s<\tau$ the measure $\mu+s\sigma$ is nonnegative. In the expansion of $F(\mu+s\sigma)$, the constant term is $o(1)$ and the linear coefficient $3\int(p-d(x))\dd\sigma(x)$ is uniformly $o(1)$ by \eqref{stab:regular}. The quadratic coefficient divided by $3$ is the average of the left side of \eqref{stab:quadratic} over $B$ minus the nonnegative term $\gamma^2W(\mu(\,\cdot\mid B),\mu(\,\cdot\mid B),\mu)$. The cubic coefficient is bounded absolutely since $\|\sigma\|_1\le3$. A sufficiently small fixed $s$ contradicts \eqref{stab:variation} for large $n$. The left side is uniformly Lipschitz in the coefficients. A finite grid in $[0,1]^3$ with tolerance $\eps/2$ gives the simultaneous assertion.

\subsection{The first partition for \texorpdfstring{$q\ge3$}{q at least 3}}

For $q\ge3$ we use three estimates from \cref{sec:four}, with $\rho=1/m$ and $c=q/(q+1)$. For a symmetric reflexive relation $R$ put $R_x\coloneqq \{y\colon R_{xy}=1\}$, $S_x\coloneqq V\setminus R_x$, $r_x\coloneqq \mu(R_x)$ and
\begin{equation}\label{stab:three}
 Z\coloneqq \E\big[(r_x-\rho)^2\big],\quad
 H\coloneqq \E_x\left[\int_{R_x\times S_x} W(x,y,z)\dd\mu^2\right],\quad
 D\coloneqq \E_x\left[c(1-r_x)^2-\int_{S_x^2}W(x,y,z)\dd\mu^2\right].
\end{equation}
Here $Z,H\ge0$ and $D\ge0$ by \cref{lem:turan}. When $R$ is a partition relation, $3H$ is the ordered weight of the edges meeting exactly two classes. We seek a partition with $Z+H+D=o(1)$.

\paragraph{Orders seven and above.} We first show that few triples violate transitivity of the relation $h_{xy}\le0.32$ from \cref{sec:four}. Taking $(\alpha,\beta,\gamma)=(1/2,1/2,1)$ in \eqref{stab:quadratic} and using boundedness gives
\[
 \E\big[(h_{xy}-2h_{xz}-2h_{yz})_+\big]=o(1).
\]
The proof of \eqref{q7:trans} uses \eqref{eq:hessian} only after multiplication by the indicator of $R_{zx}=R_{zy}=1$, $R_{xy}=0$, and integration. Write $N$ for the probability of this event and $U$ for the expectation of $h_{xy}$ times its indicator. With $\zeta$ and $f_{zx},\ell_{zx}$ as in \eqref{q7:trans}, and $R_0$ denoting the constant called $R$ in \cref{tab:parameters}, we obtain
\[
 h_*N-R_0\zeta\le U\le4R_0N+4\int R_{zx}f_{zx}\ell_{zx}\dd\mu^2+o(1).
\]

For every fixed $q\ge7$ we have $p>c-\eps$ by \eqref{eq:notation}. Thus \eqref{stab:regular} gives $d(x)\ge c-\eps$ for all $x$ once $n$ is sufficiently large. The proof of \cref{lem:cap} with $d(x)$ in place of $P$ gives \eqref{q7:mass} and \eqref{eq:cap}, and \eqref{q7:decomp} decomposes $d(x)$. These bounds, the clique restriction and the original codegrees suffice for \eqref{eq:link}.

Both counts \eqref{eq:lower} and \eqref{eq:upper} are unchanged. In \eqref{q7:inside} apply \eqref{stab:variation} on $R_z$ to get $I\le p\,\E[r_x^2]+(2+c)N-J/R_0$. The left side of \eqref{eq:before} becomes $\E[d(x)]-p=o(1)$. Carrying the error in \eqref{q7:trans} through \eqref{eq:transcost} and \eqref{eq:master} gives, for some $b_q>0$,
\[
 \E[d(x)]-p\le-b_q(Z+D+H+\zeta)+o(1).
\]
Indeed the coefficients of $Z,D,H$ are strictly negative. The coefficient of $\xi$ is also strictly negative at~orders~seven and eight, and $\zeta=0$ identically for larger orders. Thus $Z+D+H+\zeta=o(1)$. As $f_{zx}\le R_0$ and $\int R_{zx}\ell_{zx}\dd\mu^2=H$,
\[
 (h_*-4R_0)N\le 4R_0 H+R_0\zeta+o(1)=o(1).
\]
Here $h_*>4R_0$, so the proportion $N$ of failures of transitivity tends to zero.

To turn the relation into a partition, measure the error in taking $R_z$ as one class by
\[
 e_z\coloneqq \int_{R_z^2}(1-R_{xy})\dd\mu^2+\int_{R_z\times S_z}R_{xy}\dd\mu^2.
\]
By symmetry $\E[e_z]=2N$. Choose $m$ centers successively with $r_z=\rho+o(1)$ and $e_z=o(1)$. If $A$ is the union of earlier neighborhoods, then $\int_{V\setminus A}\mu(R_z\cap A)\dd\mu(z)$ is at most the sum of their $e$-values. Since $\mu(V\setminus A)\ge\rho-o(1)$ before each choice, we can also require $z\notin A$ and $\mu(R_z\cap A)=o(1)$. Take $R_z\setminus A$ as the next class. The uncovered weight at the end is $o(1)$, since each of the $m$ classes has weight $\rho+o(1)$. Within each new class the missing pairs cost at most $e_z$, and its related pairs to later classes cost at most $e_z$. Assigning leftover vertices arbitrarily thus changes $R$ on $o(1)$ of all pairs, which changes each quantity in \eqref{stab:three} by $o(1)$.

\paragraph{Orders four and five.} We adapt \cref{q45:group}, denoting its constants $b,R$ by $b_0,R_0$ and keeping $\tau=61/200$. As in \eqref{stab:quadratic}, write $a=h_{xz}$, $b=h_{yz}$ and $w=h_{xy}$.

Consider a limit of $(a,b,w)$ as the error in \eqref{stab:quadratic} tends to zero, with $a,b\le \tau$ and $w>\tau$ along the sequence. By homogeneity the limit satisfies \eqref{eq:tripleform} for all nonnegative coefficients. Thus $\tau\le w\le W_*(a,b)$, where $W_*$ denotes the upper bound $W$ in \cref{q45:group}. Since $W_*$ increases in each variable and $W_*(\tau,\tau)>\tau$, \eqref{q45:boxes} extends by continuity to $W_*(a,b)=\tau$. By compactness of $[0,\tau]^2\times[\tau,1]$ we obtain
\[
 \E\left[\one_{\{a,b\le \tau,\ w>\tau\}}
       \big(\lambda(w-b_0)_+-f(a)-f(b)\big)_+\right]=o(1).
\]
Otherwise \eqref{stab:quadratic} would give a sequence with vanishing error but a fixed positive violation. Its limit along a subsequence would contradict \eqref{q45:boxes} since $\tau\le w\le W_*(a,b)$.

We must prevent the errors from accumulating as classes are removed. For any remaining set $S$ use $C_z\coloneqq \{x\in S\colon h_{xz}\le \tau\}$ and the score $A_z$ of \cref{q45:group}. The bound $\mu(C_z)<R_0$ holds uniformly, since the two endpoint comparisons are strict and $d(z)=p+o(1)$. In the table of that lemma only the row with two short pairs can be negative. The preceding expectation therefore gives $\int_S A_z\dd\mu(z)\ge-\eta_n$ for every $S$, with the same $\eta_n=o(1)$, which we take positive. As long as $\int_S\mu(C_z)\dd\mu(z)\ge\sqrt{\eta_n}$, choose $z$ with $A_z\ge-\sqrt{\eta_n}\,\mu(C_z)$ and remove $C_z$. Otherwise make the remaining vertices singletons. The short pairs still to be decided have weight at most $\sqrt{\eta_n}$, and $f$ is nonnegative on long pairs. Summing the scores costs only $O(\sqrt{\eta_n})$, so \eqref{q45:groupineq} and hence \eqref{q45:soft} hold up to $o(1)$.

\paragraph{Order three.} Apply \cref{q3:start} directly to independent uniform draws from the remaining vertices. As in the proof of \cref{thm:induced}, \eqref{stab:variation} gives \eqref{q3:univ}, and the error in the unconditioned frame estimate is at most $475\max_x|d(x)-p|=o(1)$ by \eqref{stab:regular}. Thus $\Pr[F]>0$ and \eqref{q3:weighted} holds strictly.

The samples are exchangeable and the roots determine every mark, so the replacement count gives \eqref{q3:first} directly. Since $d(z)\ge p(1-10^{-8})$ for large $n$, \cref{q3:deleting} gives thirteen classes of weights below $0.113$ with external codegrees below $0.23$ on same-class pairs. Thus $\Phi\ge\sum_i\mu(C_i)^2\ge1/13$.

\paragraph{The marked inequalities.} For $q=3,4,5$ let $R$ in \eqref{stab:three} record class membership, so $H=P_{\rm col}$. Use $U=W$ and $s=p$ in \cref{sec:partition}, with $R_0=0.113$ for $q=3$. By \eqref{stab:variation}, \eqref{q45:optimal} holds and $O+F(\mu)=\sum_C r_C^3\Delta_C\ge0$. The uniform error in \eqref{stab:regular} changes the class degree identity by $o(1)$. Since $1-r_C\ge1-R_0$, averaging as in \eqref{q45:balance} gives $B\ge-o(1)$. For $q=3,4$ the degree after deletion is $p-r_C^2u_x+o(1)$ uniformly, so the proof of \eqref{q45:variance} gives $V\le\alpha Z+\eta(O+F(\mu))+o(1)=\alpha Z+\eta O+o(1)$.

The coefficients of $B$ and of the inequality in \eqref{q45:soft} are fixed, so the errors cost $o(1)$ in the certificates. Using $\Phi\ge\rho$ for $q=3$, we obtain from \eqref{q45:result} and \eqref{q3:markedcert}
\[
 (1-\kappa\eta)O+\delta(D+Z+H)\le o(1),
 \qquad \kappa=6,12,0\quad\text{for }q=3,4,5,\text{ respectively}.
\]
Since $\kappa\eta<0.12$, $\delta>0$ and $O\ge-o(1)$, we obtain $D+Z+H=o(1)$.

\paragraph{Recovering the plane.} Classes of weight below $\rho/2$ have total weight at most $4Z/\rho^2=o(1)$. Each remaining class has weight $\rho+o(1)$, so there are exactly $m$ of them for large $n$. Distribute the vertices of the small classes among these $m$ classes. This changes $D,Z,H$ by $o(1)$ each.

Choose one representative uniformly and independently in each class, inducing a $3$-graph $J$ on the labels. The exterior link count includes triples with the two nonroot vertices in the same class. Subtracting their weight $H$ and using the class weights $\rho+o(1)$ gives
\[
 6\rho^3\E[|J|]=c\,\E\big[(1-r_x)^2\big]-D-H+o(1)=c(1-\rho)^2+o(1)=6\rho^3 M_q+o(1).
\]
Thus the expected shortfall from $M_q$ is $o(1)$. By \eqref{eq:fixedplane} a single plane describes $J$ with probability $1-o(1)$. Each triple across three classes is sampled with probability $(1+o(1))(m/n)^3$, so only $o(n^3)$ such triples disagree with the plane. The edges meeting exactly two classes have total ordered weight $3H=o(1)$.

\subsection{The first partition at order two}

At order two we obtain the partition directly from a Fano frame. Let $f_r$ be the probability of attaining $e_r$ edges on $r$ independent draws for $r=6,7$. By \eqref{stab:variation} and Section~S5.1 the score in \cref{q2:s6} has mean at least $-8\omega$, where $\omega\coloneqq\max_x|d(x)-1/2|=o(1)$. Hence $3f_6/200-267f_7/2500\le-\eta$ for some fixed $\eta>0$ and all large $n$. In particular $f_7>0$, and \cref{q2:s6} gives
\[
 \E_\sigma[1/s]\le\frac{f_6}{7f_7}\le\frac{178}{175}-\frac{200\eta}{21} .
\]
Since $g/s=1/s-1$, this gives $\E_\sigma[R]\le1-\chi$ for $R=1+36(g/s-3/175)$ and some fixed $\chi\in(0,1)$.

Apply \cref{q2:s8,q2:s10} with $P=p=1/2$ and zero diagonal. The required bound on $W$ follows from \eqref{stab:variation}. Put $u\coloneqq(\omega+1/n)^{1/4}$. By \eqref{stab:regular}, $u=o(1)$ and $7b\omega\le\chi u^2/2$ for large $n$. The frame in \eqref{q2:frame} therefore gives seven classes of weight $1/7+o(1)$ with only $o(n^3)$ errors on triples meeting several classes.

\begin{proof}[Proof of \cref{thm:stability}]
We have found the first partition for every order admitting a plane. Restore the discarded vertices and move $o(n)$ vertices so that the $m$ class sizes differ by at most one. This affects only $o(n^3)$ triples. Write $r_i\coloneqq |C_i|/n$ and $p_i\coloneqq 6|\mathcal H[C_i]|/|C_i|^3$. Triples meeting several classes contribute $(1-\rho)q^2\rho+o(1)=p(1-m\rho^3)+o(1)$ to the ordered density. Thus $\sum_i r_i^3(p-p_i)=o(1)$. By \cref{thm:weighted}, each $p_i\le p$, so $r_i\to\rho>0$ implies $p_i\to p$ for every $i$.

Iterate for $k$ fixed levels, choosing a plane separately in each class. The triples decided at these levels require $o(n^3)$ edits. Completing the construction inside the $m^k$ remaining classes of size $n/m^k+O(1)$ costs at most $\sum_C |C|^3/6$ more. The limsup of the normalized edit distance in \cref{thm:stability} is therefore at most $m^{-2k}$. Letting $k\to\infty$ proves the theorem.
\end{proof}

\begingroup
\small
\setlength{\parskip}{0pt}
\raggedright
% Keep each short bibliographic link on a single line.
\let\biblink\href
\renewcommand{\href}[2]{\biblink{#1}{\mbox{#2}}}
\bibliographystyle{abbrv}
\bibliography{references}

@misc{akp,
  author = {Abiad, Aida and Kumar, Hitesh and Pragada, Shivaramakrishna},
  title = {Localization of the {C}aro--{W}ei bound and its applications to bipartiteness},
  year = {2026},
  note = {Preprint, \href{https://arxiv.org/abs/2609.00210}{arXiv:2609.00210}}
}

@incollection{bcl,
  author = {Balogh, J{\'o}zsef and Clemen, Felix Christian and Lidick{\'y}, Bernard},
  title = {Hypergraph {T}ur{\'a}n problems in {$\ell_2$}-norm},
  booktitle = {Surveys in combinatorics 2022},
  series = {London Math. Soc. Lecture Note Ser.},
  volume = {481},
  pages = {21--63},
  publisher = {Cambridge Univ. Press},
  address = {Cambridge},
  year = {2022},
  doi = {10.1017/9781009093927.003},
  note = {Revised version, \href{https://arxiv.org/abs/2108.10406v3}{arXiv:2108.10406v3} (2025)}
}

@misc{blpv,
  author = {Balogh, J{\'o}zsef and Lidick{\'y}, Bernard and Pfender, Florian and Volec, Jan},
  title = {The {T}ur{\'a}n density of {$K_4^-$} is {$2/7$}},
  year = {2026},
  note = {Preprint, \href{https://hexagonmath.org/pdf/2612.00285v2}{Hexagon 2612.00285v2}}
}

@article{blm,
  author = {Bollob{\'a}s, B{\'e}la and Leader, Imre and Malvenuto, Claudia},
  title = {Daisies and other {T}ur{\'a}n problems},
  journal = {Combin. Probab. Comput.},
  volume = {20},
  number = {5},
  pages = {743--747},
  year = {2011},
  doi = {10.1017/S0963548311000319}
}

@article{br,
  author = {Bruck, R. H. and Ryser, H. J.},
  title = {The nonexistence of certain finite projective planes},
  journal = {Canad. J. Math.},
  volume = {1},
  pages = {88--93},
  year = {1949},
  doi = {10.4153/CJM-1949-009-2}
}

@article{furedi,
  author = {F{\"u}redi, Zolt{\'a}n},
  title = {A proof of the stability of extremal graphs, {S}imonovits' stability from {S}zemer{\'e}di's regularity},
  journal = {J. Combin. Theory Ser. B},
  volume = {115},
  pages = {66--71},
  year = {2015},
  doi = {10.1016/j.jctb.2015.05.001}
}

@misc{hou,
  author = {Hou, Jianfeng and Hou, Xinmin and Liu, Xizhi and Zeng, Jiasheng and Zhang, Yixiao},
  title = {A note on the {$t$}-partite link problem of {F}{\"u}redi},
  year = {2026},
  note = {Preprint, \href{https://arxiv.org/abs/2605.11049}{arXiv:2605.11049}}
}

@misc{lv,
  author = {Lidick{\'y}, Bernard and Volec, Jan},
  title = {Solving large {SDP}s from flag algebra problems},
  year = {2026},
  note = {Preprint, \href{https://arxiv.org/abs/2610.33850}{arXiv:2610.33850}}
}

@article{ms,
  author = {Motzkin, T. S. and Straus, E. G.},
  title = {Maxima for graphs and a new proof of a theorem of {T}ur{\'a}n},
  journal = {Canad. J. Math.},
  volume = {17},
  pages = {533--540},
  year = {1965},
  doi = {10.4153/CJM-1965-053-6}
}

@misc{mps,
  author = {Mubayi, Dhruv and Pikhurko, Oleg and Sudakov, Benny},
  title = {Hypergraph {T}ur{\'a}n problem: some open questions},
  year = {2011},
  howpublished = {\href{https://pikhurko.github.io/E/MubayiPikhurkoSudakov11aim.pdf}{AIM workshop problem list}},
  note = {October 10, 2011}
}

@article{raz,
  author = {Razborov, Alexander A.},
  title = {Flag algebras},
  journal = {J. Symbolic Logic},
  volume = {72},
  number = {4},
  pages = {1239--1282},
  year = {2007},
  doi = {10.2178/jsl/1203350785}
}

@misc{cameron,
  author = {Cameron, Peter J.},
  title = {Projective and affine planes},
  howpublished = {\href{https://webspace.maths.qmul.ac.uk/l.h.soicher/designtheory.org/library/encyc/topics/pap.pdf}{The Encyclopaedia of Design Theory}},
  year = {2003}
}

@article{eil,
  author = {Ellis, David and Ivan, Maria-Romina and Leader, Imre},
  title = {{T}ur{\'a}n densities for daisies and hypercubes},
  journal = {Bull. Lond. Math. Soc.},
  volume = {56},
  number = {12},
  pages = {3838--3853},
  year = {2024},
  doi = {10.1112/blms.13171}
}

@article{fv,
  author = {Falgas-Ravry, Victor and Vaughan, Emil R.},
  title = {Applications of the semi-definite method to the {T}ur{\'a}n density problem for 3-graphs},
  journal = {Combin. Probab. Comput.},
  volume = {22},
  number = {1},
  pages = {21--54},
  year = {2013},
  doi = {10.1017/S0963548312000508}
}

@article{kns,
  author = {Katona, G. O. H. and Nemetz, T. and Simonovits, M.},
  title = {On a graph-problem of {T}ur{\'a}n},
  journal = {Mat. Lapok},
  volume = {15},
  pages = {228--238},
  year = {1964},
  note = {In Hungarian}
}

@article{lp,
  author = {Liu, Xizhi and Pikhurko, Oleg},
  title = {Finite hypergraph families with rich extremal {T}ur{\'a}n constructions via mixing patterns},
  journal = {Forum Math. Sigma},
  volume = {13},
  pages = {e53},
  year = {2025},
  doi = {10.1017/fms.2025.12}
}

@article{pik,
  author = {Pikhurko, Oleg},
  title = {On possible {T}ur{\'a}n densities},
  journal = {Israel J. Math.},
  volume = {201},
  number = {1},
  pages = {415--454},
  year = {2014},
  doi = {10.1007/s11856-014-0031-5}
}

@misc{teschke,
  author = {Teschke, Matthew},
  title = {Projective planes, partite links and generalized daisies},
  year = {2026},
  note = {Preprint, \href{https://hexagonmath.org/2612.09058v1}{Hexagon 2612.09058v1}}
}

@article{turan,
  author = {Tur{\'a}n, P{\'a}l},
  title = {Egy gr{\'a}felm{\'e}leti sz{\'e}ls{\H{o}}{\'e}rt{\'e}k feladatr{\'o}l},
  journal = {Mat. Fiz. Lapok},
  volume = {48},
  pages = {436--452},
  year = {1941},
  note = {In Hungarian}
}

@article{bhlp,
  author = {Balogh, J{\'o}zsef and Halfpap, Anastasia and Lidick{\'y}, Bernard and Palmer, Cory},
  title = {Positive co-degree densities and jumps},
  journal = {Innov. Graph Theory},
  volume = {3},
  pages = {1--36},
  year = {2026},
  doi = {10.5802/igt.16}
}

@article{cghz,
  author = {Cheng, Xin and Gerbner, D{\'a}niel and Hama Karim, Hilal and Zhou, Junpeng},
  title = {On {T}ur{\'a}n problems for suspension hypergraphs},
  journal = {Discrete Math.},
  volume = {349},
  number = {3},
  pages = {114887},
  year = {2026},
  doi = {10.1016/j.disc.2025.114887}
}

@misc{hlz,
  author = {Hou, Jianfeng and Liu, Xizhi and Zhang, Yixiao},
  title = {Improved upper bound for the {T}ur{\'a}n density of daisies},
  howpublished = {\href{https://xliu2022.github.io/ResearchNotes/Improved\%20upper\%20bound\%20for\%20the\%20Turan\%20density\%20of\%20daisies.pdf}{Research note}},
  year = {2026}
}

@misc{luo,
  author = {Luo, Haiwen},
  title = {Positive codegree density of suspensions of graphs},
  year = {2026},
  note = {Preprint, \href{https://arxiv.org/abs/2611.13380v2}{arXiv:2611.13380v2}}
}

@misc{teschkeuniform,
  author = {Teschke, Matthew},
  title = {Uniform {T}ur{\'a}n densities of stars},
  year = {2026},
  note = {Preprint, \href{https://hexagonmath.org/2612.09054v1}{Hexagon 2612.09054v1}}
}

@misc{vww,
  author = {van der Pol, Jorn and Walsh, Zach and Wigal, Michael C.},
  title = {{T}ur{\'a}n densities for matroid basis hypergraphs},
  year = {2025},
  note = {Preprint, \href{https://arxiv.org/abs/2502.03673}{arXiv:2502.03673}}
}

@misc{yang,
  author = {Yang, Tianchi},
  title = {A counterexample to the {E}rd{\H{o}}s--{S}{\'o}s bipartite-link conjecture},
  year = {2026},
  note = {Preprint, \href{https://arxiv.org/abs/2610.11642}{arXiv:2610.11642}}
}
\endgroup

\end{document}